\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\makeatletter\input{t1lmtt.fd}\makeatother
\DeclareFontShape{T1}{lmtt}{m}{n}{<->ec-lmtt10}{}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,graphicx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[a4paper,textwidth=153mm,top=25mm,bottom=27mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Wasted area in a square packed with unit squares},
  pdfsubject={A matching lower bound and square-root waste near integers},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\newenvironment{localtable}
  {\par\addvspace{\intextsep}\noindent\begin{minipage}{\linewidth}%
   \def\@captype{table}\centering}
  {\end{minipage}\par\addvspace{\intextsep}}
\makeatother
\numberwithin{equation}{section}
\newcommand{\TV}{\operatorname{TV}}            
\newcommand{\sm}[1]{\langle #1\rangle_r}       
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\occ}{\mathrm{occ}}
\newcommand{\Cloc}{C_{\mathrm{loc}}}
\newcommand{\Cmesh}{C_{\mathrm{mesh}}}
\newcommand{\V}{\mathcal V}                    
\newcommand{\Yr}{\mathcal Y}                   
\newcommand{\cD}{\mathcal D}                   
\newcommand{\bt}{\mathbf t}                    
\newcommand{\bn}{\mathbf n}
\newcommand{\mom}{\mathfrak m}                 
\newcommand{\hen}{\mathfrak h}                 
\newcommand{\Eax}{E_{\mathrm{ax}}}
\newcommand{\Edg}{E_{\mathrm{dg}}}
\newcommand{\Rdg}{R_{\mathrm{dg}}}
\newcommand{\cth}{c_\theta}                    
\newcommand{\sth}{s_\theta}
\newcommand{\jlo}[1]{j^{-}_{#1}}               
\newcommand{\jhi}[1]{j^{+}_{#1}}               
\newcommand{\lean}[1]{\path{#1}}

\begin{document}
\begin{center}
  {\fontsize{21}{25}\selectfont\bfseries Wasted area in a square\\
    packed with unit squares\par}
  \vspace{9pt}
  {\small Anonymous manuscript\par}
\end{center}
\vspace{3pt}

\begin{abstract}
\noindent
Let \(W(x)\) be the least area left uncovered when unit squares, translated
and rotated independently, are packed in a square of side \(x\). We prove
that every packing satisfies
\(W+\sqrt{x}+1\ge10^{-33}d(x)^{2/5}x^{3/5}\), where \(d(x)\) measures the
distance from \(x\) to the integers. Combined with the \(O(x^{3/5})\)
constructions of Bui and of McClenagan, which we reprove, this gives
\(W(n+\alpha)=\Theta_\alpha(n^{3/5})\) for each fixed \(0<\alpha<1\).
To our knowledge it is the first improvement in order of the lower bound of
Roth and Vaughan, and it shows that a uniform \(O(\sqrt{x})\) bound is
impossible. The proof transports the positions of the squares modulo one
from the walls by two exact conservation laws and couples the two
coordinate directions through a Fourier test at the diagonal frequency.
We also determine the order of \(W(x)\) near integers: it is
\(\min\{x\varepsilon,x^{3/5}\}\) at distance \(\varepsilon\) above an
integer and \(x^{3/5}\delta^{2/5}\) at distance
\(\delta\ge x^{-1/4}\) below one. Consequently \(W=O(\sqrt{x})\) along a
sequence of sides exactly when the sides stay within \(O(x^{-1/2})\) above
or \(O(x^{-1/4})\) below an integer. The main results are formalized in
Lean~4.
\end{abstract}

\section{Introduction}\label{sec:results}
Fix a real number \(x\ge1\). A packing \(\mathcal P\) consists of \(N\)
closed unit squares contained in \([0,x]^2\), with pairwise disjoint
interiors. Translations and rotations are independent, and boundary
contact is allowed. Write \(W_{\mathcal P}=x^2-N\) for the uncovered area
and \(W(x)=\min_{\mathcal P} W_{\mathcal P}\). This minimum exists because
the set of feasible counts is a nonempty subset of
\(\{0,\ldots,\lfloor x^2\rfloor\}\). An integer side admits a tiling, so
\(W(n)=0\). Moving a wall half a unit outward changes the problem:
the \(n\) by \(n\) grid at side \(n+1/2\) leaves an area of order \(n\),
and tilting some of the squares recovers part of it. How much?

\subsection{Earlier bounds}\label{sec:background}
Erd\H{o}s and Graham showed that tilting helps:
\(W(x)=O(x^{7/11})\) \cite{EG}. They could not exclude \(W(x)=O(1)\) and
suggested that the correct bound might be \(O(x^{1/2})\). The exponent was
lowered to \((3-\sqrt3)/2\) by Montgomery (unpublished, see \cite{CG20}),
to \((3+\sqrt2)/7\), with a logarithmic factor, by Chung and Graham
\cite{CG09}, and to \(5/8\) by Wang, Dong and Li \cite{WDL}. Chung and
Graham later claimed \(3/5\) \cite{CG20}. Arslanov and Bui found an error
in one of the area estimates of that paper \cite{AB}, and Bui \cite{Bui}
and McClenagan \cite{McC} gave independent constructions proving
\(W(x)=O(x^{3/5})\). Friedman's survey \cite{Friedman} describes the
related problem with a prescribed number of unit squares.

In the other direction Roth and Vaughan proved
\(W(x)\gg\sqrt{x\,\dist(x,\mathbb Z)}\) when
\(x(x-\lfloor x\rfloor)>1/6\) \cite[p.~170]{RV}; in particular
\(W(n+1/2)\gg\sqrt n\). To our knowledge the order of this bound had not
been improved. Chung and Graham remark that one might be tempted to guess
\(W(x)=O(x^{1/2})\), add that they do not believe this, and pose three
challenges \cite[Section~5]{CG20}: to show that \(W(x)=o(x^{3/5})\); to
show that \(W(x)=O(x^{3/5-c})\) for some \(c>0\); and to show that
\(W(N+1/2)\gg N^{1/2+c}\) for some \(c>0\).

\subsection{Results}\label{sec:statements}
Write \(e(t)=\exp(2\pi i t)\) and
\[
   d(x)=\min\{1,|e(x)-1|\},
\]
so that \(d(x)=\min\{1,2\sin(\pi\dist(x,\mathbb Z))\}\) is comparable
to the distance from \(x\) to the nearest integer.

\begin{theorem}[Finite lower bound]\label{thm:finite}
For every \(x\ge1\) and every packing \(\mathcal P\) in \([0,x]^2\),
\begin{equation}\label{eq:finite}
 W_{\mathcal P}+\sqrt{x}+1\ \ge\ 10^{-33}d(x)^{2/5}x^{3/5}.
\end{equation}
\end{theorem}

The inequality carries information only when its right side exceeds
\(\sqrt x+1\), which requires \(x>10^{330}d(x)^{-4}\). The constant has
not been optimized. Section~\ref{sec:lower} proves \eqref{eq:finite} with an
unspecified absolute constant, and Appendix~\ref{sec:constant} records
the bookkeeping behind the value \(10^{-33}\).

\begin{corollary}[The order at a fixed fractional part]\label{cor:theta}
There is an absolute constant \(C\) with \(W(x)\le Cx^{3/5}\) for all
\(x\ge1\). Let \(0<\alpha<1\) and
\(c_\alpha=10^{-33}\min\{1,2\sin(\pi\alpha)\}^{2/5}\). If \(x=n+\alpha\)
with \(n\in\mathbb N\) and \(x^{1/10}\ge4/c_\alpha\), then
\[
   \tfrac12c_\alpha\,x^{3/5}\ \le\ W(x)\ \le\ Cx^{3/5}.
\]
In particular \(W(n+\alpha)=\Theta_\alpha(n^{3/5})\).
\end{corollary}

The lower bound follows from \eqref{eq:finite} by subtracting
\(\sqrt x+1\le2\sqrt x\). The upper bound is
Proposition~\ref{prop:construct-rate}; it reproves the theorem of
\cite{Bui,McC} with a different treatment of the ends of the tilted
bands, so Corollary~\ref{cor:theta} does not depend on those preprints.
Taking \(\alpha=1/2\) answers the third challenge of \cite{CG20} with
\(c=1/10\). Since \(W(n+1/2)\) is not \(o(n^{3/5})\), the first two
challenges have negative answers. No bound \(W(x)=O(\sqrt x)\) holds
uniformly, contrary to the suggestion in \cite{EG}: for instance
\eqref{eq:finite} gives \(W(x)>8\sqrt{x}\) at \(x=10^{340}+1/2\).

Near an integer the waste is smaller, and the two sides of the integer
behave differently.

\begin{theorem}[The transition near an integer]\label{thm:profile}
There are absolute constants \(0<c\le C\) and \(X\) such that the
following hold for every \(x\ge X\).
\begin{enumerate}
\item[\textup{(a)}] If \(x=n+\varepsilon\) with \(n\in\mathbb N\) and
\(0<\varepsilon\le1/2\), then
\[
  c\min\{x\varepsilon,\,x^{3/5}\}\ \le\ W(x)\ \le\
  C\min\{x\varepsilon,\,x^{3/5}\}.
\]
\item[\textup{(b)}] If \(x=K-\delta\) with \(K\in\mathbb N\) and
\(0<\delta\le1/2\), then
\[
  c\max\bigl\{\sqrt{x\delta},\ \min\{\delta x^{3/4},\,
     \delta^{2/5}x^{3/5}\}\bigr\}\ \le\ W(x)\ \le\
  C\max\bigl\{\sqrt x,\ x^{3/5}\delta^{2/5}\bigr\}.
\]
In particular \(W(K-\delta)\asymp x^{3/5}\delta^{2/5}\) uniformly for
\(x^{-1/4}\le\delta\le1/2\).
\end{enumerate}
\end{theorem}

Part~(a) says that the \(n\) by \(n\) grid, which wastes
\(2x\varepsilon-\varepsilon^2\), is optimal up to a constant factor as
long as \(\varepsilon\le x^{-2/5}\). If \(\varepsilon\) lies between two
fixed positive multiples of \(x^{-2/5}\), then \(W(x)=\Theta(x^{3/5})\).
This answers Question~6.23 of Bui in the negative
\cite[Section~6.4]{Bui}. Just below an integer \(K\) the situation is
different: tilted bands shorten the horizontal projections of their
rows, and the waste falls to \(O(\sqrt x)\) once
\(\delta\le x^{-1/4}\). At the explicit sides
\(x_\pm=10^{400}\pm10^{-150}\), for example, \(W(x_-)<\sqrt{x_-}\) while
\(W(x_+)>1000\sqrt{x_+}\)
(Corollaries~\ref{cor:shallow-unit} and~\ref{cor:above-finite}).

Theorem~\ref{thm:profile} determines the order of \(W(x)\) for all large
\(x\) outside the windows \(K-x^{-1/4}<x<K\). Inside such a window the
lower bound in~(b) reads
\(W\gg\max\{\sqrt{x\delta},\delta x^{3/4}\}\), and the shallower
construction of Proposition~\ref{prop:shallow-rate} improves the upper
bound to \(W\ll\max\{x^{2/5},x^{4/7}\delta^{2/7}\}\)
(Section~\ref{sec:scope}). The order there remains
open; see Section~\ref{sec:open}.

\begin{theorem}[Square-root waste on prescribed sequences]\label{thm:windows}
For real \(x\ge1\) put
\[
 \cD(x)=\min\bigl\{\sqrt{x}\,(x-\lfloor x\rfloor),\;
        x^{1/4}(\lceil x\rceil-x)\bigr\}.
\]
Let \(x_j\to\infty\) be a sequence of real sides.
\begin{enumerate}
\item[\textup{(i)}] There exist \(C<\infty\) and \(j_0\) such that
\(W(x_j)\le C\sqrt{x_j}\) for all \(j\ge j_0\) if and only if
\(\cD(x_j)\) is eventually bounded.
\item[\textup{(ii)}] \(W(x_j)=o(\sqrt{x_j})\) if and only if
\(\cD(x_j)\to0\).
\end{enumerate}
\end{theorem}

Thus the sequence may change sides of an integer at every step. On terms
with \(0<x_j-\lfloor x_j\rfloor\le1/2\) boundedness of \(\cD\) means
\(x_j-\lfloor x_j\rfloor=O(x_j^{-1/2})\), and on terms with
\(0<\lceil x_j\rceil-x_j<1/2\) it means
\(\lceil x_j\rceil-x_j=O(x_j^{-1/4})\). Integer terms have zero waste.
Section~\ref{sec:consequences} gives a pointwise version,
\(W(x)\gg\min\{1,\cD(x)\}\sqrt x\).

\subsection{How the lower bound works}\label{sec:scales-intro}
The starting point is the geometric lemma of Roth and Vaughan: two
nearby unit squares of a packing, or a square and a nearby wall, can
differ in orientation only by a constant multiple of the uncovered area
near them. Summed over the packing, it bounds the total variation of
the orientation field by the waste. We combine this control of
\emph{orientations} with the \emph{positions} of the squares modulo one.

Attach to a tile with centre \(c_Q\) the two unimodular numbers
\[
   U=e(c_{Q,1}+\tfrac12),\qquad V=e(c_{Q,2}+\tfrac12).
\]
In a grid aligned with the walls \(U=V=1\). If two tiles of the same
small angle \(\varphi\) share a face, their centres differ by
\((\cos\varphi,\sin\varphi)\), so the second tile has tags
\[
   U'=U\,e(-(1-\cos\varphi)),\qquad V'=V\,e(\sin\varphi).
\]
Along a row of tiles the horizontal tag therefore turns slowly, by
about \(\varphi^2/2\) of a full turn per tile, and the vertical tag
turns quickly, by about \(\varphi\). Three consequences, stated here
heuristically, drive the argument.

\emph{Rows must turn.} A row of tiles from the left wall to the right
wall starts with \(U=1\) and ends with \(U=e(x)\). The total of
\(1-\cos\varphi\) along it is therefore close to \(\lceil x\rceil-x\)
modulo one, and when \(x\) is not near an integer the row carries a
definite amount of tilt energy \(\sum\varphi^2\). With the variation
bound this already yields a lower bound of order
\(\sqrt{x\,\dist(x,\mathbb Z)}\); Proposition~\ref{prop:one-mode} is a
three-line version.

\emph{Tilted regions are incoherent.} Where the tiles are tilted by
\(\varphi\), one of the two tags turns by \(\sin\varphi\) per tile, so
its average over a disc of radius much larger than \(1/|\varphi|\)
cancels.

\emph{The walls force coherence.} The tags obey two exact conservation
laws, one for each coordinate direction, in which the tilt appears as a
drift and a rotation and the void as a source
(Proposition~\ref{prop:axial-current}). Their local averages have
modulus one at the incoming wall, and the conservation laws preserve
the modulus up to errors controlled by the waste
(Proposition~\ref{prop:axial-moduli}).

The second point is made rigorous, without assuming any row structure,
by a Fourier test at the diagonal frequency \((1,1)\). The indicator of
a unit square tilted by \(\varphi\) has Fourier coefficient
\(-\varphi^2+O(\varphi^4)\) there, of a definite sign, whereas the whole
container has essentially none. Hence the sum of
\(\varphi_Q^2\,U_QV_Q\) over the tiles near any point must nearly
cancel. Where the product \(UV\) is locally coherent this is possible
only if the angles are small in mean square
(Propositions~\ref{prop:diag-id} and~\ref{prop:row-bound}). Coherence
thus suppresses the tilt energy that the rows need.

\paragraph{Why the exponent is three fifths.}
Write \(a=(W_{\mathcal P}+1)/\sqrt x\) and \(A=1+a\). Three scales enter:
the waste through \(A\), an angle cutoff \(D/\sqrt{x}\) that removes the
largest local tilts, and the averaging radius \(r\), measured after
rescaling the container to unit side. The comparison of the two wall
phases contains, amongst its errors, the cutoff term \(A^3/D\), the
smoothing term \(rA^3D\), and \(AD/(xr)\) from the gradient estimate.
Their product with multiplicities \(2,1,1\) is
\[
  \left(\frac{A^3}{D}\right)^2(rA^3D)\frac{AD}{xr}
       =\frac{A^{10}}{x}.
\]
At wall discrepancy \(d=d(x)>0\) the separating scale is therefore
\(A^{10}\asymp xd^4\), which is \(W\asymp x^{3/5}d^{2/5}\).
Section~\ref{sec:lower-scales} proves the required direction by choosing
\(D\) and \(r\) and controlling every other term. For fixed fractional
part at this scale, \(D/\sqrt x\asymp x^{-1/5}\) and
\(rx\asymp x^{2/5}\). These are also the orders of the end-column tilt
and of the cap width in the construction of
Section~\ref{sec:construction}, whose band parameter has order
\(x^{2/5}\); Remark~\ref{rem:saturation} compares the two in more
detail.

\subsection{Formal verification and organization}\label{sec:intro-formal}
Theorems~\ref{thm:finite}, \ref{thm:profile} and~\ref{thm:windows},
the constructions, and the exactly counted examples of
Appendix~\ref{sec:examples} have been formalized in Lean~4 with mathlib.
Appendix~\ref{sec:replay} gives the definitions, two tables matching
the main results with their formal declarations, and build
instructions. The tables say where a formal statement differs from the
printed one, for instance in a constant or in being stated for
rational sides, and what is \emph{not} formalized: the rectangular
containers of Section~\ref{sec:rectangles}, and the general case of
Corollary~\ref{cor:theta} as a separate statement. The proofs in this
paper are complete on their own and, apart from the differences noted
there, follow the route of the formal development. Two numerical
statements are exceptions: the value of the constant in
Theorem~\ref{thm:finite} and the explicit thresholds of
Corollary~\ref{cor:above-finite}. Their bookkeeping is recorded in
Appendix~\ref{sec:constant} from the formal proof, where every
multiplier is derived.

Section~\ref{sec:lower} proves Theorem~\ref{thm:finite} and two
companion estimates for small waste. Section~\ref{sec:above} treats
sides above an integer. Section~\ref{sec:construction} constructs the
packings below an integer. Section~\ref{sec:consequences} assembles
Theorems~\ref{thm:profile} and~\ref{thm:windows}, discusses the window
below an integer, rectangles, and open problems.
Appendix~\ref{sec:examples} contains further constructions and exactly
counted examples that are not needed for the theorems above.

\subsection{Notation}\label{sec:notation}
Physical coordinates \(p=(p_1,p_2)\) have unit-square side one, and
\(z=(z_1,z_2)=p/x\) are the coordinates after rescaling the container
to \([0,1]^2\). All variation norms and convolution lengths in the lower
bound use the rescaled coordinates unless a physical length is
specified. The letters below keep one meaning within each part of the
paper; a few are reused between the analytic part
(Sections~\ref{sec:lower}--\ref{sec:above}) and the constructions
(Section~\ref{sec:construction}), as indicated.

\begin{center}\small
\begin{tabular}{@{}p{.24\linewidth}p{.70\linewidth}@{}}
\toprule
Symbol & Meaning\\\midrule
\multicolumn{2}{@{}l}{\emph{Throughout}}\\
\(x,\ W,\ d(x),\ \cD(x)\) & Side, waste, wall mismatch \(\min\{1,|e(x)-1|\}\), scaled distance of Theorem~\ref{thm:windows}.\\
\(K,\delta;\ \varepsilon\) & \(K=\lceil x\rceil\), \(\delta=K-x\); \(\varepsilon=x-\lfloor x\rfloor\).\\
\(n;\ \alpha\) & In Sections~\ref{sec:results}, \ref{sec:above} and~\ref{sec:consequences}, \(n=\lfloor x\rfloor\) and \(\alpha\) is a fixed fractional part. Both letters have other meanings in the constructions, listed below.\\[2pt]
\multicolumn{2}{@{}l}{\emph{Lower bound \textup{(}Sections~\ref{sec:lower}--\ref{sec:above}, Appendix~\ref{sec:constant}\textup{)}}}\\
\(a,\ A\) & Normalized waste \(a=(W+1)/\sqrt x\), and \(A=1+a\).\\
\(\Omega,\ \V_0;\ S,\ \occ,\ \V\) & Container \([0,x]^2\) and the void of the packing in it; the rescaled container \([0,1]^2\), the occupied set of the auxiliary packing, and its void \(\V=S\setminus\occ\).\\
\(h,\ \Cloc,\ \Cmesh\) & Pixel side, and the constants \(262440\) and \(37538\,\Cloc\).\\
\(T_0,J_0;\ E;\ T,J\) & Unsigned inclinations times \(\sqrt x\) on pixels and on tiles; high-angle pixels; signed fields after the cutoff.\\
\(D,\ \TV\) & Angle cutoff; total variation of a field.\\
\(G,H;\ B,\mathcal L_i\) & Slope \(\tan(T/\sqrt x)\) and energy \(2x(\sec(T/\sqrt x)-1)\); diagonal mass and first moments.\\
\(U,V;\ u,v;\ f\) & Position tags of a tile; averaged horizontal and vertical currents; averaged product \(UV\).\\
\(r,\ \sm{q}\) & Averaging radius and the average \(q*\rho_r\).\\
\(\Eax,\Edg,\Delta\) & Axial and diagonal residual bounds; modulus deficit.\\
\(\Yr,\ \Pi,\ \Lambda\) & Retained rows, the region \([2r,1-2r]\times\Yr\), a bound for \(B\) and \(H\) on the full lines over \(\Yr\).\\[2pt]
\multicolumn{2}{@{}l}{\emph{Constructions \textup{(}Section~\ref{sec:construction}, Appendix~\ref{sec:examples}\textup{)}}}\\
\(b,\ n;\ \theta,\ \cth,\sth,\ \mu\) & Integer band parameter \(b\), with \(b=n^2\) in Sections~\ref{sec:band-body}--\ref{sec:construct-rate}; band angle with \(\tan(\theta/2)=1/b\), its cosine, sine and tangent.\\
\(m,\ G,\ w,\ S,\ Y\) & Units per row, side of the integer core, band width, inner side \(G+w\), band length.\\
\(L,\ B,\ M\) & Left roof height of an end or cap, its width, number of unit levels.\\
\(\alpha;\ c,s,\tau,\lambda,q\) & Column angle; its cosine, sine, tangent, secant \(\lambda=1/c\), and \(q=1-c\).\\
\(J_i,\ \jlo{r},\jhi{r}\) & Base level of column \(i\); first active and first high level of cap \(r\).\\
\bottomrule
\end{tabular}
\end{center}

\section{The lower bound}\label{sec:lower}

Throughout this section \(\mathcal P\) is a packing in the physical
container \(\Omega=[0,x]^2\) with \(N\) tiles and waste \(W=x^2-N\). We
write
\[
   a=\frac{W+1}{\sqrt x},\qquad A=1+a
\]
for its normalized waste and for the same quantity with one unit of
slack. Except where physical coordinates are specified, we work in
\(z=p/x\) on the rescaled plane, with \(S=[0,1]^2\). For a function
\(g\) of bounded variation on the plane, \(\TV(g)\) denotes the total
mass of its variation measure and \(\TV_i(g)\) the mass of its variation
in the direction \(z_i\). The fields to which this is applied are
constant on the pixels of a finite grid and vanish outside \(S\), so
\(\TV(g)\) is simply the sum over pixel edges of the jump of \(g\) times
the length of the edge. Absolute constants denoted by \(C\) may vary
from line to line.

\subsection{Outline}\label{sec:outline}
The proof has six steps. Figure~\ref{fig:roadmap} shows how they depend
on each other.

\begin{enumerate}
\item \emph{The orientation field} (Section~\ref{sec:preparation}).
A local lemma bounds the difference of orientation of nearby tiles by
the void near them. Sampling the orientations on a mesh gives a field
\(T\), the inclination multiplied by \(\sqrt x\), with \(\TV(T)\le Ca\).
Replacing the tiles of inclination above \(D/\sqrt x\) by grid cells
produces an auxiliary packing whose waste \(W'\) satisfies
\(W'/x\le C(a/\sqrt x+a/D)\).
\item \emph{Two exact currents} (Section~\ref{sec:axial-currents}).
For the auxiliary packing we write down a horizontal and a vertical
vector field whose divergence is known exactly: the position tags are
transported along the rows and the columns of tiles, rotated by the
tilt energy \(H\approx T^2\), with the void as the only source. The
walls prescribe the incoming value \(1\) and the outgoing value \(e(x)\).
\item \emph{Averaging} (Sections~\ref{sec:axial-smoothing}
and~\ref{sec:axial-moduli}). After convolution at scale \(r\) the
currents solve transport equations with a residual bounded by \(\Eax\).
Because the modulus is one on the incoming wall, the averaged fields
have modulus close to one everywhere, with total deficit
\(\Delta\le C(\Eax+r+W'/x^2)\).
\item \emph{The diagonal test} (Section~\ref{sec:diagonal-revision}).
Testing the union of the tiles against \(e(p_1+p_2)\) gives an identity
\(Bf=\text{(derivatives of }f)+\Rdg\) for the averaged product \(f\) of
the two tags, where \(B\approx T^2\).
\item \emph{Rows} (Section~\ref{sec:row-revision}). Multiplying the
identity by \(\bar f\) shows that the tilt energy on most rows is small
when \(f\) has modulus close to one. Integrating the horizontal
transport equation along those rows then bounds the wall mismatch
\(d(x)\).
\item \emph{Scales} (Section~\ref{sec:lower-scales}). Choosing \(D\)
and \(r\) gives \(A^{10}\ge c\,x\,d(x)^4\), which is
Theorem~\ref{thm:finite}.
\end{enumerate}
Steps 1--5 are stated in terms of the normalized waste \(a\). Step~6
uses them with the larger number \(A\ge1\). In
Section~\ref{sec:small-waste} we use them once more with \(a\le1\),
which gives the linear lower bound of Theorem~\ref{thm:profile}(b)
inside the window below an integer.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>={Stealth[length=2mm]},
   box/.style={draw,rounded corners=2pt,align=center,text width=41mm,
               inner sep=3.5pt,font=\small}]
 \node[box] (loc)  at (0,0)        {Local inclination\\ Lemma~\ref{lem:rv-local}};
 \node[box] (fld)  at (5.15,0)     {Angle field \(T\), cutoff \(D\)\\ Proposition~\ref{prop:mesh-preparation}};
 \node[box] (cur)  at (10.3,0)     {Two exact currents\\ Proposition~\ref{prop:axial-current}};
 \node[box] (dia)  at (0,-2.05)    {Diagonal identity, residual \(\Edg\)\\ Proposition~\ref{prop:diag-id}};
 \node[box] (tra)  at (5.15,-2.05) {Averaged transport, residual \(\Eax\)\\ Proposition~\ref{prop:axial-smoothing}};
 \node[box] (mod)  at (10.3,-2.05) {Coherence, deficit \(\Delta\)\\ Proposition~\ref{prop:axial-moduli}};
 \node[box] (sml)  at (0,-4.1)     {Small waste\\ Proposition~\ref{prop:small-wall}};
 \node[box] (row)  at (5.15,-4.1)  {Row energy and wall comparison\\ Proposition~\ref{prop:row-bound}};
 \node[box] (scl)  at (10.3,-4.1)  {Scales: Theorem~\ref{thm:finite}\\ Proposition~\ref{prop:lower-scales}};
 \draw[->] (loc) -- (fld);
 \draw[->] (fld) -- (tra);
 \draw[->] (fld.south west) -- (dia.north east);
 \draw[->] (cur.south west) -- (tra.north east);
 \draw[->] (tra) -- (mod);
 \draw[->] (tra) -- (row);
 \draw[->] (dia.south east) -- (row.north west);
 \draw[->] (mod.south west) -- (row.north east);
 \draw[->] (row) -- (scl);
 \draw[->] (row) -- (sml);
\end{tikzpicture}
\caption{Dependence of the steps in the proof of
Theorem~\ref{thm:finite}.}
\label{fig:roadmap}
\end{figure}

\subsection{Local inclination, the mesh and the auxiliary packing}\label{sec:preparation}

Let \(\V_0=\operatorname{int}\Omega\setminus\bigcup_{Q\in\mathcal P}Q\) be
the physical void of \(\mathcal P\). Lebesgue area is written
\(|\cdot|\), so \(|\V_0|=W\). An orientation is an element of
\(\mathbb R/(\pi/2)\mathbb Z\). Write
\(\iota(t)=\dist(t,(\pi/2)\mathbb Z)\). Thus the inclination of two
tiles of orientations \(\theta,\theta'\) is
\(\iota(\theta-\theta')\in[0,\pi/4]\). The wall has orientation zero.
The set distance between two closed tiles with disjoint interiors is the
minimum distance between their boundaries. Likewise, the distance of a
contained tile from the wall is attained on the tile boundary. We write
\(\mathbb B(p,\varrho)\) for the open disk of radius \(\varrho\)
about~\(p\).

\begin{lemma}[Local inclination estimate]\label{lem:rv-local}
Let \(Q\) be a packed unit square. Take \(Q'\) to be a different
packed unit square or the boundary \(\partial\Omega\), at Euclidean set
distance at most one from \(Q\). If \(\beta\) is their inclination,
there is an open disk \(\mathbb B\) of radius two containing all of
\(Q\) such that
\[
              \beta\le \Cloc|\V_0\cap \mathbb B|,
              \qquad \Cloc=262440 .
\]
\end{lemma}

Roth and Vaughan give this statement with
\(|\V_0\cap \mathbb B|\ge10^{-10}\beta\) in their Fundamental Lemma
\cite[pp.~171--173, especially (3) and the lemma on p.~172]{RV}.
For the boundary-distance and local-area conventions see also
\cite[Definitions 2--8 and Lemma 20, arXiv PDF]{BuiGood}. The following
calculation keeps the numerical factors in the strip proof.

\begin{proof}
Join the centres of \(Q,Q'\) by a segment of length \(\lambda\). In the
wall case take the shortest segment from the centre of \(Q\) to the
wall. The circumradius is \(\sqrt2/2<5/7\), whence
\(\lambda\le1+10/7=17/7\) in both cases. Use orthonormal coordinates
\((\xi,\eta)\) along and across the segment. Its endpoints are
\((0,0),(\lambda,0)\). Each end segment of length one,
\(\{0\}\times[-1/2,1/2]\) or \(\{\lambda\}\times[-1/2,1/2]\), lies in the
inscribed disk of its tile in the two-tile case, so convexity puts the
entire rectangle \([0,\lambda]\times[-1/2,1/2]\) in \(\Omega\). At a wall
the far end segment lies on the supporting side because the tile centre
is at least \(1/2\) from each perpendicular side. The open disk
\(\mathbb B\) of radius two about \((\lambda/2,0)\) contains the rectangle
and all of \(Q\), by \(\lambda/2+1/2<2\) and \(\lambda/2+5/7<2\),
respectively.

Every tile meeting the rectangle is inside its enlargement by \(10/7\)
on all four sides, since the tile diameter is less than \(10/7\).
That enlargement has area at most \((37/7)(27/7)<21\).
Consequently at most 20 tiles meet the rectangle. Divide the transverse
interval into 81 intervals of equal length \(\varpi=1/81\). The at most
80 vertices of these tiles leave the interior of some interval
\((\eta_0,\eta_0+\varpi)\) free of these vertex heights. For each tile
meeting the rectangle, take its full section on the line of height
\(\eta\), before restricting \(\xi\) to \([0,\lambda]\). As \(\eta\) ranges
over the chosen open interval, a section can appear, disappear, or
change a bounding edge only at a vertex height. Thus it is empty at
every such height or has positive length throughout, with endpoints
affine in \(\eta\). The full sections of positive length keep their
order, by continuity and disjoint interiors. Follow the ordered sections
from the one containing \(0\) to the one containing \(\lambda\). At a wall,
use the additional terminal section \([\lambda,\lambda+1]\), whose interior is
outside the container. In both cases all gaps along this part of the
chain lie in \([0,\lambda]\).

There are at most 20 consecutive gaps. A gap bounded by affine graphs
with slopes \(k,k'\) has width \(g(\eta)\ge0\) and area
\[
     \frac{\varpi}{2}\{g(\eta_0)+g(\eta_0+\varpi)\}
       \ \ge\ \frac{\varpi^2}{2}|k'-k|.
\]
The inclination of the bordering tiles is at most
\(\lvert\arctan k'-\arctan k\rvert\le |k'-k|\), since a tile edge
represents its orientation modulo \(\pi/2\). The same calculation
uses slope zero on the wall. Each open gap is contained in
\(\V_0\cap \mathbb B\) up to its edges. The triangle inequality for
orientations now gives
\(\beta\le20(2/\varpi^2)|\V_0\cap \mathbb B|\). (The gaps are disjoint,
so the factor \(20\) could be dropped; we keep the constant used in the
formal proof.)
\end{proof}

For \(x\ge1\) put \(h=x/\lceil10x\rceil\), so that
\(1/11\le h\le1/10\). Use the half-open physical pixels
\([k_1h,(k_1+1)h)\times[k_2h,(k_2+1)h)\), \(k_1,k_2\in\mathbb Z\), with
their centres as \emph{sites}. The walls are grid lines. At a site in
\(\Omega\) use the tile whose interior contains it if there is one,
otherwise choose any tile at distance at most \(h\). A site with such a
tile is \emph{represented}; exterior sites and the remaining interior
sites are not. For a represented site \(i\) write \(Q(i)\) for its
representative tile, and use that tile for both angular samples
\[
       \iota_0(\theta)=\iota(\theta),\qquad
       \iota_s(\theta)=\iota(\theta+\pi/8)-\pi/8 .
\]
Both functions vanish at zero and are 1-Lipschitz in orientation
distance. When the representative angle is chosen in
\([-\pi/4,\pi/4]\), \(\iota_s(\theta)=\theta\) for
\(|\theta|\le\pi/8\). The unsigned and signed \emph{labels} of a site
are
\[
   \ell_0(i)=\iota_0(\theta_{Q(i)}),\qquad
   \ell_s(i)=\iota_s(\theta_{Q(i)})
\]
if \(i\) is represented, and zero otherwise.

\begin{lemma}[Edge jumps and comparison with the tiles]\label{lem:mesh-jumps}
Write \(i(p)\) for the site of the pixel containing \(p\), and
\(\Cmesh=2\cdot137^2\,\Cloc=37538\,\Cloc\). For either label
\(\ell_\bullet\in\{\ell_0,\ell_s\}\), with the matching sample
\(\iota_\bullet\),
\begin{align}
 \sum_{i\sim j}|\ell_\bullet(i)-\ell_\bullet(j)|
     &\le \Cmesh W, \label{eq:mesh-jumps}\\
 \sum_Q\int_Q |\iota_\bullet(\theta_Q)-\ell_\bullet(i(p))|\,dp
     &\le 36\pi \Cloc W . \label{eq:mesh-compare}
\end{align}
The first sum counts each horizontal and vertical edge of the site
lattice once, including the edges crossing the walls.
\end{lemma}

\begin{proof}
Orient edges to the right and upwards, and write \(i\) for the first
endpoint of an edge and \(j\) for the second. We charge every jump to
the disk \(\mathbb B(i,6)\) about the first endpoint. Suppose that both
endpoints are represented. A path of length at most \(3h\) joins the
two tiles via the sites, using at most \(h\) at each end and \(h\)
along the edge. Equal representatives give zero jump. Otherwise
Lemma~\ref{lem:rv-local} and the Lipschitz bound charge the jump to
\(\Cloc|\V_0\cap \mathbb B(i,6)|\). Indeed the radius-two disk of the
lemma contains a point of the first representative within \(2h\) of
\(i\), so it lies in \(\mathbb B(i,6)\).

If just one endpoint is unrepresented, denote it by \(j_0\); it may be
either endpoint of the edge. Its represented neighbour supplies a tile
point within \(2h\) of both endpoints. If
\(\mathbb B(j_0,h)\subset\Omega\), the disk is void up to a null set
because any tile meeting it could represent \(j_0\). It lies in
\(\mathbb B(i,6)\) and has area \(\pi h^2\ge1/121\), whereas the jump
is at most one. In the remaining case a segment from the tile point to
a point outside \(\Omega\) meets \(\partial\Omega\) within \(3h\) of the
tile point. The wall case of Lemma~\ref{lem:rv-local} gives the same
charge: its radius-two disk contains the tile point and therefore lies
in \(\mathbb B(i,6)\). Two unrepresented sites give zero jump. For a
fixed \(p\), the sites \(i\) with \(p\in \mathbb B(i,6)\) project into
intervals of length 12 on each axis. With spacing \(h\ge1/11\), at most
137 choices on either axis suffice. Each site is the first endpoint of
two edges. Integrating this multiplicity bound over \(\V_0\)
proves~\eqref{eq:mesh-jumps}.

For \(p\in Q\), its site \(i(p)\) is within \(h\) of \(p\). If it is
inside the container it has a representative, since \(Q\) is eligible.
A point of that representative lies within \(2h\) of \(p\).
Apply the local lemma when the two tiles differ. If the site is outside,
use the boundary point between it and \(p\). In each case the pointwise
discrepancy is bounded by \(\Cloc|\V_0\cap \mathbb B(p,6)|\).
Summing over disjoint interiors and using Fubini gives
\(\int_{\mathbb R^2}|\V_0\cap \mathbb B(p,6)|\,dp=36\pi W\). This
proves~\eqref{eq:mesh-compare}.
\end{proof}

In the rescaled coordinates \(z=p/x\) let \(T_0(z)\) and \(T_s(z)\)
be \(\sqrt{x}\) times the unsigned and signed labels of the site of the
pixel of \(p\), respectively. Write \(J_0(z)=\sqrt{x}\,\iota(\theta_Q)\)
on the interiors of the rescaled tiles of \(\mathcal P\) and \(J_0=0\)
in the void or outside \(S\). Values on boundaries do not affect the
integrals below.

\begin{proposition}[Original fields and angular cutoff]\label{prop:mesh-preparation}
The original fields satisfy
\begin{equation}\label{eq:original-mesh}
\begin{gathered}
 \TV(T_0),\ \TV(T_s),\ \|T_0\|_2\ \le\ h\,\Cmesh\frac{W}{\sqrt x},
 \qquad \|J_0\|_2\le \Cmesh\frac{W}{\sqrt x},\\
 \|J_0-T_0\|_{L^1(S)}\le C\frac{W}{x^{3/2}},\qquad
 \|J_0-T_0\|_{L^2(S)}^2\le C\frac{W}{x}.
\end{gathered}
\end{equation}
In particular the four quantities in the first line are at most
\(\Cmesh\,a\). For every \(1<D<(\pi/8)\sqrt{x}\), one can choose
\(t_0\in[D/2,D]\), a closed pixel union \(E\) agreeing almost
everywhere with \(\{T_0>t_0\}\), and a new packing \(\mathcal P'\) in
the same container, with waste \(W'\). There is a signed field \(T\),
zero on \(E\) and off \(S\), such that \(|T|=T_0\) almost everywhere on
\(S\setminus E\), and \(\Per(E)\le Ca/D\). Write \(\occ\) for the union
of the rescaled tiles of \(\mathcal P'\), and \(J=\sqrt{x}\,\varphi_Q\)
on their interiors, zero elsewhere, where
\(\varphi_Q\in[-\pi/4,\pi/4]\) is the signed angle. Then
\begin{equation}\label{eq:prepared}
\begin{aligned}
\frac{W'}{x}&\le C\left(\frac{a}{\sqrt{x}}+\frac{a}{D}\right),
& |J|,|T|&\le D,\\
\|J\|_2+\|T\|_2+\TV(T)&\le Ca,
& \int_{\occ}|J-T|&\le \frac{Ca}{x}.
\end{aligned}
\end{equation}
All norms in~\eqref{eq:prepared} refer to the rescaled plane.
\end{proposition}

\begin{proof}
Each physical jump contributes \((h/x)\sqrt{x}\) times its magnitude
to the rescaled variation. Hence \eqref{eq:mesh-jumps} gives
\(\TV(T_\bullet)\le h\,\Cmesh W/\sqrt{x}\) for both fields. This
includes the jumps across the walls, since the fields are extended by
zero. For a compactly supported pixel field \(g\), bound
\(|g(z_1,z_2)|\) both by the variation along its complete horizontal
line and by the variation along its complete vertical line. Multiplying
and integrating gives
\begin{equation}\label{eq:complete-line}
   \|g\|_2^2\le \TV_1(g)\,\TV_2(g)\le\TV(g)^2 .
\end{equation}

For each original tile, call the pixel containing its centre its
\emph{witness pixel}. The distance between any two points of that pixel
is at most \(\sqrt2 h<1/2\). The entire pixel therefore lies inside the
tile's inscribed open disk, and its site represents that particular tile.
Distinct tiles have distinct witnesses. Comparing the area \(1/x^2\)
of a rescaled tile with the area \(h^2/x^2\) of its witness gives
\[
 \|J_0\|_2\le h^{-1}\|T_0\|_2
      \le h^{-1}\TV(T_0)\le \Cmesh W/\sqrt{x}.
\]
After the change of variables in~\eqref{eq:mesh-compare}, the
occupied-area error for either sample is at most
\(36\pi \Cloc W/x^{3/2}\).
On the original void the unsigned comparison adds at most
\((\pi/4)\sqrt{x}\,W/x^2\). Since both unsigned fields belong to
\([0,(\pi/4)\sqrt{x}]\), the square of their difference is at most
\((\pi/4)\sqrt{x}\) times its absolute value. These facts give
\eqref{eq:original-mesh}, and \(W/\sqrt x\le a\), \(h<1\) give the
bound \(\Cmesh\,a\).

For \(t>0\) let \(E_t\) be the union of the closures of all rescaled
pixels with \(T_0>t\). Along an edge separating two values of \(T_0\),
its length contributes to \(\Per(E_t)\) for a set of \(t\)'s
of length equal to the jump. Integrating over \([D/2,D]\) thus selects
\(t_0\) with \(\Per(E_{t_0})\le 2\TV(T_0)/D\). The closed union
\(E=E_{t_0}\) lies in \(S\), because the physical walls are grid lines.
Remove all original tiles meeting \(xE\). Insert every complete
axis-parallel unit cell of the integer grid contained in \(xE\).
The survivors and the inserted cells have disjoint interiors. They form
the packing \(\mathcal P'\).

Any newly uncovered point outside \(xE\) belongs to a deleted tile
meeting \(xE\), hence is within \(\sqrt2\) of \(\partial(xE)\).
A point inside \(xE\) farther than \(\sqrt2\) from that boundary
belongs to an integer-grid cell wholly inside \(xE\). The boundary,
including its wall segments, is covered by the exposed pixel edges.
The \(\sqrt2\)-neighbourhood of each such edge is inside a square
of side \(h+2\sqrt2\), and every edge has physical length \(h\ge1/11\).
The area of their neighbourhoods is therefore at most
\((h+2\sqrt2)^2 x\Per(E)/h\).
It follows that \(W'\le W+Cx\Per(E)\), as claimed.

Every tile of unsigned scaled angle exceeding \(D\) has its witness
in \(xE\), hence every survivor satisfies \(|\sqrt{x}\,\varphi_Q|\le D\).
Inserted tiles have angle zero. Off \(E\) the unsigned samples are at
most \(t_0\le D\), so \(D/\sqrt{x}<\pi/8\) implies
\(|T_s|=T_0\) there. Set \(T=T_s\) off \(E\) and \(T=0\) on \(E\).
The jump sum on edges outside \(E\) is bounded by the original sum.
Each edge of \(\partial E\) contributes at most \(D\) times its length
to the new variation. Hence \(\TV(T)\le \TV(T_s)+D\Per(E)\).
Its \(L^2\) bound follows from \(|T|\le T_0\).
The energy of \(J\) is at most that of \(J_0\), since only survivors
contribute. On an original survivor \(J\) is its original signed sample
spread throughout the tile, and \(T=T_s\) almost everywhere there.
Use the signed instance of~\eqref{eq:mesh-compare} on this subset of
original tiles. On inserted tiles both fields vanish almost everywhere.
This gives the last estimate of~\eqref{eq:prepared}.
\end{proof}

\begin{remark}[Which packing is which]\label{rem:two-packings}
From here on two packings are in play. The fields \(T_0,T_s,J_0\) and
the set \(E\) come from the original packing \(\mathcal P\). The tile
field \(J\), the occupied set \(\occ\) and the void
\(\V=S\setminus\occ\) used below belong to the auxiliary packing
\(\mathcal P'\). The mesh field \(T\) is a hybrid: it is built from the
labels of \(\mathcal P\) and serves only as a field of bounded variation
that is close to \(J\) on \(\occ\). Sections~\ref{sec:axial-currents}
to~\ref{sec:row-revision} use nothing about \(T\) beyond the four
estimates \eqref{eq:prepared}, the bound \(|T|\le D<(\pi/8)\sqrt x\),
and the fact that \(T\) is constant on pixels and vanishes off \(S\).
Since \(\mathcal P'\) lies in the same container, the wall mismatch
\(d(x)\) is the same for both packings, and the conclusion is a lower
bound for \(a\), that is, for the waste of \(\mathcal P\). The finer
relation between \(T\) and the original angles is needed only in
Section~\ref{sec:above} (Lemma~\ref{lem:above-comparison}).
\end{remark}

\subsection{The two axial currents}\label{sec:axial-currents}

Write \(p=xz\) for a physical point. In what follows
\(\V=S\setminus\occ\) is the rescaled void of the auxiliary packing
\(\mathcal P'\) from Proposition~\ref{prop:mesh-preparation}, up to
tile boundaries of area zero. Thus \(|\V|=W'/x^2\).
The signed angle on an occupied tile is \(\varphi=J/\sqrt{x}\).
With the energy function \(\hen(\varphi)=2(\sec\varphi-1)\) we use two
tile coefficients, both zero off the occupied union,
\[
  G_*=\tan(J/\sqrt{x}),\qquad
  H_*=x\,\hen(J/\sqrt{x})=2x\bigl(\sec(J/\sqrt{x})-1\bigr).
\]
The corresponding mesh coefficients on the whole plane are
\[
  G=\tan(T/\sqrt{x}),\qquad H=x\,\hen(T/\sqrt{x}).
\]
They vanish off \(S\). For \(|\varphi|\le\pi/8\),
\(\hen(\varphi)\asymp \varphi^2\) and
\(\tan^2\varphi=(\sec\varphi-1)(\sec\varphi+1)\).
As functions of \(T\in[-D,D]\), the Lipschitz constants of \(G,H\)
are at most \(C/\sqrt{x},CD\), respectively. Composition on each
mesh edge and \eqref{eq:prepared} give
\begin{equation}\label{eq:coeff-bv}
\begin{gathered}
 H\asymp T^2,\qquad xG^2\le C H,\qquad \|H\|_1\le Ca^2,\\
 \TV(G)\le Ca/\sqrt{x},\qquad \TV(H)\le CaD,\\
 \int_{\occ}|G_*-G|\le Ca/x^{3/2},\qquad
 \int_{\occ}|H_*-H|\le CaD/x .
\end{gathered}
\end{equation}

For a tile \(Q\) of physical centre \(c_Q\) and signed angle
\(\varphi\), let \(\bt=(\cos\varphi,\sin\varphi)\) and
\(\bn=(-\sin\varphi,\cos\varphi)\) be its axes.
Its coordinates \(t_1=(p-c_Q)\cdot\bt,\ t_2=(p-c_Q)\cdot\bn\)
range independently over \([-1/2,1/2]\). Define the two carriers
and the corrected tile phases by
\[
 F_h=e(p_1),\quad P_h=e(p_1-t_1-\tfrac12),\qquad
 F_v=e(p_2),\quad P_v=e(p_2-t_2-\tfrac12).
\]
The shifts by \(1/2\) make \(P_h=F_h\) on both end faces
\(t_1=\pm1/2\), and \(P_v=F_v\) on both faces \(t_2=\pm1/2\).

\begin{proposition}[Exact currents and wall traces]\label{prop:axial-current}
On each physical tile take the two complex vector fields
\begin{equation}\label{eq:tile-currents}
  j_h=(F_h,0)+\bt\,(P_h-F_h),\qquad
  j_v=(0,F_v)+\bn\,(P_v-F_v).
\end{equation}
Use just their carrier terms in the void. In rescaled coordinates let
\(u_0=(j_h)_1\), \(v_0=(j_v)_2\).
Continue the horizontal current into \(z_1<0,\ 0<z_2<1\) by \((1,0)\)
and into \(z_1>1,\ 0<z_2<1\) by \((e(x),0)\). Continue the vertical
current into \(z_2<0,\ 0<z_1<1\) by \((0,1)\) and into
\(z_2>1,\ 0<z_1<1\) by \((0,e(x))\). Each continuation is zero in the
other exterior regions. Regard \(F_h=e(xz_1)\), \(F_v=e(xz_2)\) as
smooth carriers on the full plane. Then \(|u_0|,|v_0|\le1\) and, in
distributions on \(\mathbb R^2\),
\begin{equation}\label{eq:weak-axial}
\begin{aligned}
 \partial_1 u_0+\partial_2\!\left[G_*(u_0-F_h)\right]
   &=-\pi i\, H_*(u_0-F_h)+2\pi i x F_h\,\mathbf 1_{\V},\\
 \partial_2 v_0-\partial_1\!\left[G_*(v_0-F_v)\right]
   &=-\pi i\, H_*(v_0-F_v)+2\pi i x F_v\,\mathbf 1_{\V}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
On a tile the two primary components are the convex combinations
\(u_0=\cos\varphi\,P_h+(1-\cos\varphi)F_h\) and
\(v_0=\cos\varphi\,P_v+(1-\cos\varphi)F_v\).
The transverse components there are
\(\tan\varphi\,(u_0-F_h)\) and \(-\tan\varphi\,(v_0-F_v)\).
Differentiating in physical coordinates gives
\((\bt\cdot\nabla_p) P_h=2\pi i(\cos\varphi-1)P_h\) and
\((\bt\cdot\nabla_p) F_h=2\pi i\cos\varphi\,F_h\). Adding
\(\partial_{p_1}F_h=2\pi iF_h\), one obtains on the tile
\[
 \operatorname{div}_p j_h
 =2\pi i(\cos\varphi-1)(P_h-F_h)
 =-2\pi i(\sec\varphi-1)(u_0-F_h).
\]
The calculation for \(j_v\) uses \((\bn\cdot\nabla_p) t_2=1\) and
\((\bn\cdot\nabla_p) p_2=\cos\varphi\), giving the same factor multiplying
\(v_0-F_v\). Rescaling the divergence multiplies it by \(x\).

For the weak identity, integrate each tile correction against the
gradient of a smooth compactly supported test function. In the
horizontal case this is integration in \(t_1\) on every fixed \(t_2\)
slice. Both endpoint terms vanish because \(P_h=F_h\) there.
On the other two faces the correction is tangent. Integration in
\(t_2\) gives the vertical identity. These calculations apply to each
complete tile, including tiles sharing a face or touching a container
wall. It remains to differentiate the background current. For
\(0<z_2<1\) its horizontal component, as a function of \(z_1\), has
successive values \(1,e(xz_1),e(x)\). It is continuous at both joins.
Its derivative is \(2\pi ixF_h\) inside the box, and its transverse
component is zero. The vertical background obeys the same formula with
the coordinates exchanged. Adding the tile corrections leaves the
carrier source in \(\V\), which proves \eqref{eq:weak-axial}.
\end{proof}

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(194,145)(0,0)
  \linethickness{0.55pt}
  \qbezier(66,11)(111,26)(156,41)
  \qbezier(36,101)(81,116)(126,131)
  \linethickness{1.35pt}
  \qbezier(66,11)(51,56)(36,101)
  \qbezier(156,41)(141,86)(126,131)
  \linethickness{0.75pt}
  \qbezier(108,29)(111,28)(114,27)
  \qbezier(110,22)(112,24.5)(114,27)
  \qbezier(78,119)(81,118)(84,117)
  \qbezier(80,112)(82,114.5)(84,117)
  \put(96,71){\makebox(0,0){\scriptsize $\bullet$}}
  \qbezier(96,71)(111,76)(126,81)
  \qbezier(120,83)(123,82)(126,81)
  \qbezier(122,76)(124,78.5)(126,81)
  \qbezier(96,71)(91,86)(86,101)
  \qbezier(84,95)(85,98)(86,101)
  \qbezier(91,97)(88.5,99)(86,101)
  \put(95,65){\makebox(0,0)[t]{\small $c_Q$}}
  \put(129,76){\makebox(0,0)[t]{\small $t_1$}}
  \put(80,103){\makebox(0,0)[r]{\small $t_2$}}
  \put(46,55){\makebox(0,0)[r]{\small $t_1=-\tfrac12$}}
  \put(148,87){\makebox(0,0)[l]{\small $t_1=\tfrac12$}}
  \put(112,14){\makebox(0,0)[t]{\small $t_2=-\tfrac12$}}
  \put(80,123){\makebox(0,0)[b]{\small $t_2=\tfrac12$}}
\end{picture}
\caption{The horizontal current on a physical tile. At the two bold edges
$t_1=\pm\tfrac12$, the phases satisfy $P_h=F_h$ and the correction
vanishes. On each of the other two edges the correction is a complex
multiple of the tangent indicated by the edge arrow. Its normal
component therefore vanishes on all four edges.}
\label{fig:axial-current}
\end{figure}

\begin{remark}[Reading the identities]\label{rem:reading}
For a tile of angle zero, \(P_h=e(c_{Q,1}-\tfrac12)\) is constant: the
tile stores the carrier phase of its left face and delivers it to its
right face. For a tilted tile the phase \(P_h\) changes by
\(\cos\varphi-1\) of a turn between the two end faces, instead of the
\(\cos\varphi\) of the carrier, and this defect is the origin of the
rotation term \(H_*\). In \eqref{eq:weak-axial} the transverse term is
in divergence form and the correction has no normal component on the
faces (Figure~\ref{fig:axial-current}), so nothing is created at tile
faces: the only source is the void. The walls fix the value \(1\) on
the incoming side and \(e(x)\) on the outgoing side, and this is how
the fractional part of \(x\) enters the argument.
\end{remark}

\subsection{Smoothing the currents}\label{sec:axial-smoothing}

Fix once and for all a smooth probability density \(\rho=\eta^2\) on
the plane, where \(\eta\) is the \(L^2\)-normalized product of two
copies of a real smooth bump equal to one on \([-1/4,1/4]\) and zero
off \([-1/2,1/2]\). (Appendix~\ref{sec:constant} specifies the bump
when numerical constants are wanted.) Thus \(\rho\) is supported in the
unit disk, and its Fisher information satisfies
\(I(\rho)=\int_{\{\rho>0\}}|\nabla\rho|^2/\rho\le4\int|\nabla\eta|^2
<\infty\). For \(r>0\) write
\[
   \rho_r(z)=r^{-2}\rho(z/r),\qquad \sm{q}=q*\rho_r .
\]
All kernel constants below refer to this one density.

\begin{proposition}[Averaged transport]\label{prop:axial-smoothing}
Let \(u=\sm{u_0},\ v=\sm{v_0}\), with \(0<r<1/16\). On the whole plane,
\begin{equation}\label{eq:transport}
\begin{aligned}
 \partial_1 u+G\,\partial_2 u&=-\pi i Hu+R_h,\\
 \partial_2 v-G\,\partial_1 v&=-\pi i Hv+R_v,
\end{aligned}
\qquad \|R_h\|_1+\|R_v\|_1\le \Eax ,
\end{equation}
where the residuals are \(L^1(\mathbb R^2)\) functions and
\begin{equation}\label{eq:axial-error}
 \Eax=C\left(\frac a D+\frac a{\sqrt{x}}+raD+\frac{aD}{x}
              +\frac{a^2}{xr}+\frac{a}{rx^{3/2}}\right).
\end{equation}
The equations hold almost everywhere, with smooth \(u,v\) and the
mesh representatives \(G,H\).
\end{proposition}

\begin{proof}
To display all contributions with their signs, write
\[
 (\partial_\parallel,\partial_\perp,q,F,g_*,g)=
 \begin{cases}
  (\partial_1,\partial_2,u_0,F_h,G_*,G)&\text{for the first current,}\\
  (\partial_2,\partial_1,v_0,F_v,-G_*,-G)&\text{for the second.}
 \end{cases}
\]
Both lines of \eqref{eq:weak-axial} then read
\(\partial_\parallel q+\partial_\perp[g_*(q-F)]
 =-\pi iH_*(q-F)+Z_\V\), with the void source
\(Z_\V=2\pi i xF\mathbf1_{\V}\).
After convolving, the residual
\(\partial_\parallel\sm q+g\,\partial_\perp\sm q+\pi iH\sm q\)
is the sum of the following seven functions. The right column bounds
their whole-plane \(L^1\) norms up to an absolute factor.
\begin{equation}\label{eq:axial-seven}
\begin{array}{r@{\quad}l@{\qquad}l}
 1 & \sm{Z_\V}                                      & W'/x\\
 2 & -\pi i\,\sm{(H_*-H)(q-F)}                      & aD/x\\
 3 & -\pi i\,[\sm{Hq}-H\sm q]                       & raD\\
 4 & \pi i\,\sm{HF}                                 & aD/x+a^2/(xr)\\
 5 & -\partial_\perp \sm{(g_*-g)(q-F)}              & a/(rx^{3/2})\\
 6 & g\,\partial_\perp \sm q-\partial_\perp \sm{gq} & a/\sqrt{x}\\
 7 & \partial_\perp \sm{gF}                         & a/\sqrt{x}.
\end{array}
\end{equation}
The first line uses \(\|Z_\V\|_1=2\pi W'/x\). In lines 2 and 5 the
product vanishes in the void because \(q=F\) there and outside the
container because both coefficients vanish there. On occupied tiles
\(|q-F|\le2\). Thus \eqref{eq:coeff-bv} and
\(\|\partial_\perp\rho_r\|_1\le C/r\) give the two replacement errors.

For lines 3 and 6 observe that, for \(|q|\le1\),
\[
 |\sm{Hq}(z)-H(z)\sm q(z)|
 \le\int\rho_r(w)|H(z-w)-H(z)|\,dw .
\]
Integrate in \(z\) and use
\(\int|H(z-w)-H(z)|\,dz\le |w|\,\TV(H)\).
The resulting factor is \(r\int|w|\rho(w)\,dw\).
For line 6 the integrand is
\([g(z)-g(z-w)]q(z-w)\partial_\perp\rho_r(w)\). Its integrated
absolute value is at most
\(\TV(g)\int |w|\,|\partial_\perp\rho_r(w)|\,dw\), and the
kernel moment is independent of \(r\).

For line 4 translate the convolution integrand by \(1/(2x)\) in the
direction of \(\partial_\parallel\). The translated carrier has the
opposite sign. Adding the two expressions and taking \(L^1\) norms
therefore gives
\[
 2\|\sm{HF}\|_1
 \le \frac1{2x}\bigl(\TV(H)
                   +\|H\|_1\|\partial_\parallel\rho_r\|_1\bigr).
\]
Here the two summands come from translating \(H\) and \(\rho_r\),
respectively. Finally, \(F\) is constant in the direction of
\(\partial_\perp\), so the distributional derivative of \(gF\) in
line 7 is \(F\) times the variation measure of \(g\) in that direction.
Its convolution has \(L^1\) norm at most \(\TV(g)\).
Substitution of the first bound in \eqref{eq:prepared} into line 1,
and summation of the seven estimates for both choices of coordinates,
give \eqref{eq:axial-error}.
\end{proof}

\subsection{Moduli and gradients of the averaged fields}\label{sec:axial-moduli}

On occupied tiles let \(U=e(c_{Q,1}+1/2)\), \(V=e(c_{Q,2}+1/2)\),
and set both tags to zero elsewhere. Put \(f=\sm{UV}\) and
\(S_r=[2r,1-2r]^2\). We need an interior estimate for \(f\) and an
estimate reaching both walls for the axial fields. Define
\[
 S^h=[-2r,1+2r]\times[0,1],\qquad
 S^v=[0,1]\times[-2r,1+2r].
\]

\begin{proposition}[Modulus from the incoming wall]\label{prop:axial-moduli}
The fields \(u,v,f\) have modulus at most one. Their integrated
deficits satisfy
\begin{equation}\label{eq:deficit}
 \int_{S^h}(1-|u|^2)+\int_{S^v}(1-|v|^2)
       +\int_{S_r}(1-|f|^2)
 \le \Delta,\qquad \Delta=C(\Eax+r+W'/x^2).
\end{equation}
\end{proposition}

\begin{proof}
The modulus bound follows from \(\rho_r\ge0,\ \int\rho_r=1\).
Multiply the first equation of \eqref{eq:transport} by \(2\bar u\)
and take real parts. Since \(H\) is real, this gives
\[
 \partial_1|u|^2+G\,\partial_2|u|^2=2\operatorname{Re}(\bar uR_h).
\]
Write \(\mathfrak n(z_1)=\int_{\mathbb R}|u(z_1,z_2)|^2\,dz_2\). Each
integrand is supported in \(-r\le z_2\le1+r\). At \(z_1=-2r\) the
kernel lies in the constant incoming strip for \(r\le z_2\le1-r\), so
\(\mathfrak n(-2r)\ge1-2r\). Integrate the last identity in \(z_2\) and
then in \(z_1\) from \(-2r\) to any \(\zeta\in[-2r,1+2r]\). Integration
by parts across the transverse mesh jumps bounds the drift contribution
by the variation of \(G\) in the direction \(z_2\), which is at most
\(\TV(G)\). Hence
\[
 \mathfrak n(\zeta)\ge 1-2r-\TV(G)-2\|R_h\|_1 .
\]
At most \(2r\) of this mass is outside \([0,1]\). Integrating in
\(\zeta\), whose range has length \(1+4r\), gives the horizontal
deficit \(C(r+\Eax)\) by \eqref{eq:coeff-bv} and
\eqref{eq:axial-error}. The incoming strip below \(S\) supplies the
identical vertical estimate with \(R_v\). The same support argument
gives the outgoing values \(u(1+2r,z_2)=e(x)\) for \(r\le z_2\le1-r\),
and the corresponding value of \(v\) on its outgoing line.

To pass from primary components to centre tags, note that on a tile
\(p_1-t_1=c_{Q,1}+(\cos\varphi-1)t_1-\sin\varphi\,t_2\).
It follows that \(|P_h-U|\le C|\varphi|\), and the convex combination
in Proposition~\ref{prop:axial-current} gives
\(|u_0-U|\le C|\varphi|\). The vertical calculation uses
\(p_2-t_2=c_{Q,2}+\sin\varphi\,t_1+(\cos\varphi-1)t_2\).
On the void the two primary components have modulus one. Since
\(\int_{\occ}|\varphi|\le\|J\|_2/\sqrt{x}\), we obtain
\[
 \int_S (|U-u_0|+|V-v_0|)\le C(a/\sqrt{x}+W'/x^2).
\]
Every kernel centred in \(S_r\) samples only \(S\). Applying Fubini
therefore bounds the integrals of \(|\sm U-u|+|\sm V-v|\) on \(S_r\)
by the same quantity. For numbers in the closed unit disk the map
\(w\mapsto |w|^2\) is \(2\)-Lipschitz, so the axial estimates
also bound the integrated deficits of \(\sm U,\sm V\) on \(S_r\).

Fix a kernel centre and write \(\mathbb E\) for its probability average,
so that \(\mathbb EU=\sm U\) and \(\mathbb EV=\sm V\) at that centre.
Centring gives
\[
 \left|\mathbb E(UV)-\mathbb EU\,\mathbb EV\right|
 =\left|\mathbb E[(U-\mathbb EU)(V-\mathbb EV)]\right|
 \le\sqrt{(1-|\mathbb EU|^2)(1-|\mathbb EV|^2)} .
\]
Use the arithmetic mean to bound the square root, and
\(1-|\mathbb EU\,\mathbb EV|\le(1-|\mathbb EU|^2)+(1-|\mathbb EV|^2)\).
It follows that
\(1-|\mathbb E(UV)|^2\le3[(1-|\mathbb EU|^2)+(1-|\mathbb EV|^2)]\).
Integration over \(S_r\) proves \eqref{eq:deficit}, since the
\(a/\sqrt{x}\) term already occurs in \(\Eax\).
\end{proof}

\begin{lemma}[Gradient and modulus deficit]\label{lem:axial-gradient}
For every \(|q|\le1\) on the plane and \(g=\sm q\),
\begin{equation}\label{eq:gradient}
 |\nabla g(z)|^2\le \frac{I(\rho)}{r^2}\bigl(1-|g(z)|^2\bigr),
 \qquad |\nabla g(z)|\le \|\nabla\rho\|_1/r .
\end{equation}
Moreover \(|\partial_i g|^2\le I_i\,(1-|g|^2)\) for \(i=1,2\), where
\(I_i=r^{-2}\int_{\{\rho>0\}}|\partial_i\rho|^2/\rho\le I(\rho)/r^2\).
\end{lemma}
\begin{proof}
The integral of \(\nabla\rho_r\) vanishes. Subtract \(g(z)\) from
\(q(z-w)\) in the derivative integral. Weighted Cauchy--Schwarz gives
\[
 |\nabla g(z)|^2
 \le \int \rho_r(w)|q(z-w)-g(z)|^2\,dw
       \int_{\{\rho_r>0\}}\frac{|\nabla\rho_r|^2}{\rho_r}.
\]
The first factor is \(\sm{|q|^2}(z)-|g(z)|^2\le1-|g(z)|^2\). The
second equals \(I(\rho)/r^2\) by change of variables. The same argument
with a coordinate derivative gives the directional statement. On the
zero set of a smooth nonnegative density its first derivative vanishes,
so the integrals over \(\{\rho>0\}\) lose nothing. The uniform bound
follows by differentiating the kernel and using \(|q|\le1\).
\end{proof}

\subsection{The diagonal test on complete tiles}\label{sec:diagonal-revision}

Write \(q=UV\) and \(f=\sm q\) as above. The product of the two centre
tags on a tile of physical centre \(c_Q\) is
\(q_Q=e(c_{Q,1}+c_{Q,2})\), since the two half-unit shifts add to one.
Let \(C_\varphi\) be the centred physical unit square at angle
\(\varphi\). Define its diagonal Fourier moments by
\[
 (\mom_0,\mom_i,\mom_{ij})(\varphi)
 =\int_{C_\varphi}(1,w_i,w_iw_j)\,e(w_1+w_2)\,dw .
\]

\begin{lemma}[The three diagonal moments]\label{lem:diag-moments}
Put \(\kappa_\pm=\cos\varphi\pm\sin\varphi\) and
\(\sinc(t)=\sin(\pi t)/(\pi t)\), with \(\sinc(0)=1\). Then
\[
 \mom_0(\varphi)=\sinc(\kappa_+)\sinc(\kappa_-),\qquad
 2\pi i \binom{\mom_1}{\mom_2}
 =R_\varphi\binom{\sinc'(\kappa_+)\sinc(\kappa_-)}
                    {\sinc(\kappa_+)\sinc'(\kappa_-)} ,
\]
where \(R_\varphi\) is the rotation by \(\varphi\).
On \(|\varphi|\le\pi/8\), \(\mom_0=-\varphi^2+O(\varphi^4)\) and
\(|\mom_i|\le9|\varphi|\). More precisely, with
\(\hen(\varphi)=2(\sec\varphi-1)\),
\[
  \tfrac14\hen(\varphi)\le-\mom_0(\varphi)\le2\,\hen(\varphi),\qquad
  \tfrac14\varphi^2\le\hen(\varphi)\le2\varphi^2 .
\]
At zero angle,
\[
 \mom_{11}(0)=\mom_{22}(0)=0,\qquad
 \mom_{12}(0)=\mom_{21}(0)=-1/(4\pi^2).
\]
Each second moment varies by at most \(10|\varphi|\) from this value.
\end{lemma}

\begin{proof}
In the tile coordinates \(w=t_1\bt+t_2\bn\) the phase is
\(e(\kappa_+t_1)e(\kappa_-t_2)\). The integral of \(e(\kappa t)\) on the
centred unit interval is \(\sinc(\kappa)\). Differentiating it in
\(\kappa\) gives the asserted first moments. In particular
\(\sinc(1)=0,\ \sinc'(1)=-1\); the evenness of \(\mom_0\) gives the
stated fourth-order error. For the bound throughout the interval, the
identity \(\sinc(1+t)=-t\sinc(t)/(1+t)\) gives, with the ratio continued
at zero,
\[
 \frac{-\mom_0(\varphi)}{\hen(\varphi)}
 =\frac{\cos^2\varphi}{\cos^2\varphi-\sin^2\varphi}\,
  \sinc(\kappa_+-1)\sinc(\kappa_--1)\ \in [1/4,2].
\]
Indeed \(|\kappa_\pm-1|\le1/2\), so the two sinc factors are in
\([1/2,1]\) and the rational factor is in \([1,2]\). Also
\(\varphi^2/4\le \hen(\varphi)\le2\varphi^2\), by the cosine estimates
on this interval. At \(\varphi=0\), the pure second moments contain one
factor \(\sinc(1)\); the mixed moment is the square of
\(\int_{-1/2}^{1/2}t\,e(t)\,dt=-1/(2\pi i)\).
For any fixed \((t_1,t_2)\) in the centred square,
\(|w_i|,|\partial_\varphi w_i|\le1\) and
\(|\partial_\varphi(w_1+w_2)|\le1\), the last by Cauchy--Schwarz and
\(|(t_1,t_2)|\le1/\sqrt2\). Differentiating the defining integrands for
\(\mom_i\) and \(\mom_{ij}\) thus costs at most \(1+2\pi\) and
\(2+2\pi\), respectively. Integration establishes the two Lipschitz
estimates.
\end{proof}

Use the mesh coefficients
\[
   B=-x\,\mom_0(T/\sqrt{x}),\qquad \mathcal L_i=\mom_i(T/\sqrt{x}).
\]
By Lemma~\ref{lem:diag-moments}, \(H/4\le B\le2H\), and
\(|\mathcal L_i|^2\le81T^2/x\le324H/x\le 1296 B/x\). To bound
their variation, observe that \(\sinc(\kappa_\pm)\) vanish at
\(\varphi=0\) and are \(4\)-Lipschitz in \(\varphi\): the defining
integral gives \(|\sinc'|\le\pi/2\) and
\(|\partial_\varphi \kappa_\pm|\le2\). The product rule bounds
\(|\mom_0'(\varphi)|\) by \(32|\varphi|\). The coefficients as functions
of \(T\in[-D,D]\) are consequently \(32D\)- and
\(9/\sqrt{x}\)-Lipschitz. Composition on each mesh edge gives
\[
 \TV(B)\le CaD,\qquad
 \TV(\mathcal L_i)\le Ca/\sqrt{x}.
\]

\begin{proposition}[Diagonal identity with its error]\label{prop:diag-id}
There is an integrable residual \(\Rdg\) on \(S_r\) for which
\begin{equation}\label{eq:diagonal}
 Bf=-\sum_{i=1}^2\mathcal L_i\,\partial_i f
         -\frac{1}{4\pi^2x}\,\partial_{12}f+\Rdg,\qquad
 \int_{S_r}|\Rdg|\le \Edg ,
\end{equation}
where one may take
\begin{equation}\label{eq:mixed-error}
 \Edg=C\left(\frac{a}{D}+\frac{a}{\sqrt{x}}+raD+\frac{aD}{x}
       +\frac{a^2}{xr}+\frac{a}{rx^{3/2}}
       +\frac{a}{x^{3/2}r^2}+\frac{1}{x^2r^3}\right).
\end{equation}
\end{proposition}

\begin{proof}
For fixed \(z\in S_r\), multiply \(e(p_1+p_2)\) by
\(\rho_r(z-p/x)\) and integrate over the physical container with
measure \(dp/x\). On a tile set \(z_Q=c_Q/x,\ p=c_Q+w\). In the next
display the derivatives of \(\rho_r\) are evaluated at \(z-z_Q\) and the
moments at \(\varphi_Q\). The contribution of this entire tile is
\begin{multline}
 \frac{q_Q}{x}\int_{C_{\varphi_Q}}e(w_1+w_2)\,\rho_r(z-z_Q-w/x)\,dw\\
 =\frac{q_Q}{x^2}\left[x\,\mom_0\,\rho_r-\sum_i \mom_i\,\partial_i \rho_r
     +\frac{1}{2x}\sum_{i,j}\mom_{ij}\,\partial_{ij}\rho_r\right]
       +\epsilon_Q(z). \label{eq:tile-taylor}
\end{multline}
Write \(\rho_{(j)}=\int\|\nabla^j\rho\|\), so that
\(\|\nabla^j\rho_r\|_1=\rho_{(j)} r^{-j}\).
Taylor's integral remainder and translation invariance in \(z\) give
\(\|\epsilon_Q\|_1\le \rho_{(3)}/(6x^4r^3)\), since \(|w|\le1\).
Next replace every \(\mom_{ij}(\varphi_Q)\) by \(\mom_{ij}(0)\).
The two equal off-diagonal contributions cancel the factor \(1/2\)
in the quadratic term and leave coefficient \(-1/(4\pi^2 x)\)
inside the brackets.

To turn the centre sums into convolutions, replace every centre sample
\(\nabla^j\rho_r(z-z_Q)\) by its average over the scaled tile \(Q/x\).
Taking first differences under translation bounds the \(L^1(dz)\)
cost per sample by \(\rho_{(j+1)}/(x r^{j+1})\).
The prefactor \(x^{-2}\) in \eqref{eq:tile-taylor} is the area of
this scaled tile. The resulting mass and first-moment coefficients
are piecewise constant functions times \(q\). The quadratic term
has constant coefficient and equals
\(-\partial_{12}f/(4\pi^2x)\). The angular estimates
needed to sum these changes follow directly from \eqref{eq:prepared}:
\begin{equation}\label{eq:tile-moment-sums}
 N'\le x^2,\qquad
 \sum_{Q}\varphi_Q^2=x\|J\|_2^2\le Ca^2x,\qquad
 \sum_Q|\varphi_Q|\le Cax^{3/2},
\end{equation}
where \(N'\) counts the tiles of the auxiliary packing. The last
bound is Cauchy--Schwarz.

There are two further operations on each variable coefficient.
First replace its value on tiles by its value at \(T\). In \(L^1\)
of the occupied region these changes cost \(CaD/x\) for the mass and
\(Ca/x^{3/2}\) for either first moment, by the Lipschitz bounds and
\(\int_{\occ}|J-T|\le Ca/x\). The first moment multiplies
\(\partial_i \rho_r\), whose \(L^1\) norm costs \(C/r\).
Next move each mesh coefficient \(g\) outside its convolution. For
\(|q|\le1\) and a kernel \(k\) this difference has \(L^1\) norm at most
\[
 \int |k(s)|\,\|g(\,\cdot-s)-g\|_1\,ds
 \le \TV(g)\int |s|\,|k(s)|\,ds.
\]
The last integral is \(O(r)\) for \(k=\rho_r\) and \(O(1)\) for
\(k=\partial_i \rho_r\).

Finally the void contributes at most \(W'/x\) in \(L^1(dz)\). On the
full container the integral in scaled variables is
\(x\int_S e(x(\zeta_1+\zeta_2))\rho_r(z-\zeta)\,d\zeta\). For
\(z\in S_r\) the integrand's envelope vanishes in a neighbourhood of
every wall. Three integrations by parts in \(\zeta_1\) bound its
modulus by \(\rho_{(3)}/((2\pi)^3 x^2r^3)\), also an \(L^1(S_r)\)
bound. Moving the negative mass term to the other side gives
\eqref{eq:diagonal}. For clarity, the separate errors just obtained are
displayed in Table~\ref{tab:diagonal-costs}. Their sum is
\eqref{eq:mixed-error}.
\end{proof}

\begin{localtable}
\caption{Contributions to \(\|\Rdg\|_{L^1(S_r)}\), up to absolute
factors. A first-moment row includes both coordinate directions.}
\label{tab:diagonal-costs}
\smallskip
\begin{tabular}{@{}ll@{}}
\toprule Operation & Contribution\\\midrule
Void integral & \(W'/x\le C(a/D+a/\sqrt{x})\)\\
Full-container oscillation & \(1/(x^2r^3)\)\\
Cubic Taylor remainder & \(1/(x^2r^3)\)\\
Replace quadratic moments by their zero-angle values & \(a/(x^{3/2}r^2)\)\\
Average the mass term over each tile & \(a^2/(xr)\)\\
Average the first derivatives over each tile & \(a/(x^{3/2}r^2)\)\\
Average the constant mixed derivative over each tile & \(1/(x^2r^3)\)\\
Replace tile mass by mesh mass & \(aD/x\)\\
Commute mesh mass with \(\rho_r\) & \(raD\)\\
Replace tile first moments by mesh first moments & \(a/(rx^{3/2})\)\\
Commute mesh first moments with \(\partial_i \rho_r\) & \(a/\sqrt{x}\)\\
\bottomrule
\end{tabular}
\end{localtable}

\begin{remark}[What the identity says]\label{rem:tilted-row}
Consider tiles of a common angle \(\varphi\) arranged in a row, with
consecutive tiles sharing a face. Their centres differ by
\(\bt=(\cos\varphi,\sin\varphi)\), so at each step along the row
\[
  U\mapsto U\,e(\cos\varphi),\qquad V\mapsto V\,e(\sin\varphi),\qquad
  q\mapsto q\,e(\kappa_+),\quad \kappa_+-1=\varphi+O(\varphi^2).
\]
The product tag makes about \(|\varphi|\) turns per tile. If \(f\) had
modulus one near such a row, \(q\) would be nearly constant on disks of
physical radius \(xr\), which forces \(xr|\varphi|\ll1\).
In \eqref{eq:diagonal} this appears as follows. On a region filled by
such rows, stacked with a constant offset, \(q\) is the restriction to
the centres of a plane wave \(e(\xi\cdot p)\) with
\(\xi\cdot\bt=\kappa_+-1\), and \(f\) is then essentially a multiple of
the same wave, so that \(\partial_if\approx2\pi i x\xi_if\).
Inserting this in \eqref{eq:diagonal} and dividing by \(xf\) gives the
relation
\(\mom_0-2\pi i(\mom_1\xi_1+\mom_2\xi_2)+\xi_1\xi_2\approx0\). With the
second moments frozen at their values for \(\varphi=0\), as in the
proof above, it is the second-order expansion in \(\xi\) of
\[
   \int_{C_\varphi}e\bigl((1,1)\cdot w-\xi\cdot w\bigr)\,dw
   =\sinc(\kappa_+-\xi\cdot\bt)\,\sinc(\kappa_--\xi\cdot\bn),
\]
which vanishes exactly because \(\sinc(1)=0\). The mass term \(Bf\) is
thus balanced by the first-order terms, with
\(|\nabla f|\approx2\pi x|\xi|\,|f|\ge 2\pi x|\kappa_+-1|\,|f|\):
neither can be large without the other. Lemma~\ref{lem:axial-gradient}
bounds \(|\nabla f|^2\) by \(Cr^{-2}(1-|f|^2)\), and this is how tilt
energy is confined to the set where \(f\) fails to have modulus one.
\end{remark}

\subsection{Energy on rows joining the walls}\label{sec:row-revision}

Choose a threshold \(C_0>0\). Slicing the variation of \(T\) along
horizontal lines gives a measurable function \(\vartheta(z_2)\), the
variation of \(z_1\mapsto T(z_1,z_2)\) on the entire line, with
\(\int\vartheta\le C_{\rm V}\, a\). On almost every line
\(\operatorname*{ess\,sup}_{z_1}|T(z_1,z_2)|\le \vartheta(z_2)\), since
\(T\) vanishes outside \(S\). Let \(\Yr\) consist of those
\(z_2\in[2r,1-2r]\) for which \(\vartheta(z_2)\le C_0a\), omitting the
null exceptional set. Then \(|\Yr|\ge1-4r-C_{\rm V}/C_0\); the choice
\(C_0=4C_{\rm V}\) gives \(|\Yr|\ge1/2\) for every \(r\le1/16\). On the
full lines over \(\Yr\), \(B,H\le C C_0^2 a^2\). We keep \(C_0\) explicit
since the argument above an integer will retain a larger proportion of
rows.

\begin{proposition}[Energy and wall comparison]\label{prop:row-bound}
Let \(\Pi=[2r,1-2r]\times \Yr\) and
\(\Pi^+=[-2r,1+2r]\times \Yr\). For any such \(\Yr\),
\begin{equation}\label{eq:mixed-test}
 \int_{\Pi}H\le C_{C_0}
 \left[\Edg+a^2\Delta+\frac{\Delta}{xr^2}+\frac1{xr}\right].
\end{equation}
If \(|\Yr|\ge1/2\), then
\begin{equation}\label{eq:wall-test}
 \frac{d(x)}2\le C_{C_0}
 \left[\Edg+\Eax+a^2(\Delta+r)+\frac{\Delta}{xr^2}+\frac1{xr}\right].
\end{equation}
\end{proposition}

\begin{proof}
We give the coefficient form of both estimates for use below. Let
\(\Lambda\) bound \(B\) and \(H\) on the retained lines, so that
\(\Lambda\le CC_0^2a^2\). Let \(\varkappa=1296/x\), so that
\(|\mathcal L_i|^2\le \varkappa B\), as noted after
Lemma~\ref{lem:diag-moments}.
Also \(G^2\le \varkappa H\), because
\(\tan^2\varphi=\tfrac12\hen(\varphi)(\sec\varphi+1)\le2\hen(\varphi)\)
for \(|\varphi|\le\pi/8\). Recall \(H\le 4B\).
Let \(I_1,I_2\le C/r^2\) be the two directional constants of
Lemma~\ref{lem:axial-gradient}. In particular
\(|\partial_2 f|\le\sqrt{I_2}\).

Multiply \eqref{eq:diagonal} by \(\bar f\), take real parts, and
integrate over \(\Pi\). The mass term is \(\int B|f|^2\).
Its difference from \(\int B\) is at most \(\Lambda\Delta\). Each
first-order term satisfies
\[
 |\mathcal L_i\,\partial_i f\,\bar f|
       \le\sqrt{\varkappa B}\,|\partial_i f|
       \le B/4+\varkappa|\partial_i f|^2 .
\]
There are two such terms. For fixed \(z_2\), integrate in \(z_1\) over
\([2r,1-2r]\):
\[
 \int_{2r}^{1-2r}\bar f\,\partial_{12}f\,dz_1
 =\bigl[\bar f\,\partial_2 f\bigr]_{2r}^{1-2r}-\int_{2r}^{1-2r}
             (\partial_1\bar f)(\partial_2 f)\,dz_1 .
\]
The boundary term is at most \(2\sqrt{I_2}\). After integration in
\(z_2\) the product costs at most
\(\tfrac12(I_1+I_2)\Delta\) by \eqref{eq:deficit}. This argument
uses only that \(\Yr\) is measurable, since only the longitudinal
variable is differentiated. Absorbing \(\tfrac12\int B\) gives
\begin{equation}\label{eq:row-budget}
 \int_{\Pi}B\ \le\ \Xi
 :=2\left[\Edg+\Lambda\Delta+
       \Bigl(\varkappa+\frac{1}{8\pi^2x}\Bigr)(I_1+I_2)\Delta
       +\frac{\sqrt{I_2}}{2\pi^2x}\right].
\end{equation}
Multiplication by \(4\) proves \eqref{eq:mixed-test}.

For \(z_2\in \Yr\), \(u(-2r,z_2)=1\) and \(u(1+2r,z_2)=e(x)\).
Integrate the horizontal transport equation over that entire interval.
The source costs \(\pi\int H\) and the drift satisfies
\(|G\,\partial_2 u|\le H/4+\varkappa|\partial_2 u|^2\). The two
additional intervals have combined width \(8r\), so
\(\int_{\Pi^+}H\le 4\,\Xi+8r\Lambda\).
The deficit of \(u\) is bounded on this wider strip by
\eqref{eq:deficit}. Integrating the endpoint difference over \(\Yr\)
therefore gives
\begin{equation}\label{eq:row-wall-budget}
 |\Yr|\,d(x)\le \Eax+\varkappa I_2\Delta+(\pi+\tfrac14)(4\,\Xi+8r\Lambda).
\end{equation}
Inserting \(\Lambda\le C C_0^2 a^2\) gives \eqref{eq:wall-test}.
\end{proof}

\subsection{Choice of scales and proof of Theorem~\ref{thm:finite}}\label{sec:lower-scales}

Every bound in
Sections~\ref{sec:preparation}--\ref{sec:row-revision} is nondecreasing
in the normalized waste \(a\). Since \(a\le A\), all of them remain valid
with \(A\) in place of \(a\), provided the rows \(\Yr\) are also
selected with the threshold \(C_0A\). For the rows this follows from
the proof rather than from monotonicity: the set where
\(\vartheta>C_0A\) has measure at most
\(C_{\rm V}a/(C_0A)\le C_{\rm V}/C_0\), on the remaining lines
\(B,H\le CC_0^2A^2\), and the proof of
Proposition~\ref{prop:row-bound} applies to any such set of rows. In
this subsection, in Section~\ref{sec:above} and in
Appendix~\ref{sec:constant} we use the estimates in that form. The
advantage is that \(A\ge1\).

\begin{proposition}\label{prop:lower-scales}
There is an absolute \(c_1>0\) such that
\(A^{10}\ge c_1\, x\, d(x)^4\) for every packing and every \(x\ge1\).
\end{proposition}

\begin{proof}
Fix \(C_0=4C_{\rm V}\). Write \(d=d(x)\), assume \(d>0\), and put
\[
 D=kA^3/d,\qquad r=td^2/A^6,\qquad \omega = A^{10}/(xd^4).
\]
Here \(k>1\) and \(0<t<1/64\) will be absolute constants. If
\(\omega<(8k)^{-2}\), then \(D/\sqrt{x}
 =k\sqrt{\omega}\,d/A^2<1/8\), whereas \(D>1\) and \(0<r<1/64\).
Thus the angle cutoff of Proposition~\ref{prop:mesh-preparation} is
available whenever \(\omega\) is this small, which is the only case in
which we use it. In particular no assumption on the size of \(x\) is
needed.

Use \(W'/x^2\le W'/x\) in \eqref{eq:deficit}. Substituting
\(x^{-1}=\omega d^4/A^{10}\) in \eqref{eq:axial-error},
\eqref{eq:deficit} and \eqref{eq:mixed-error} gives
\begin{equation}\label{eq:ledger}
 A^2(\Delta+r)+\Edg+\Eax
 \le Cd\{k^{-1}+kt+t+
  C_{k,t}(\sqrt{\omega}+\omega+\omega^{3/2}+\omega^2)\}.
\end{equation}
Table~\ref{tab:lower-scales} gives all substitutions before dropping
powers of \(d\le1\) and \(A^{-1}\le1\).

\begin{localtable}
\caption{Substitutions in the wall and diagonal estimates.}
\label{tab:lower-scales}
\smallskip
\begin{tabular}{@{}ll@{\hspace{1.4em}}ll@{}}
\toprule Term & Value & Term & Value\\ \midrule
\(A^3/D\)&\(d/k\)
 & \(A^3/(rx^{3/2})\)&\(\omega^{3/2}d^4/(tA^6)\)\\
\(A^3/\sqrt{x}\)&\(\sqrt{\omega}\,d^2/A^2\)
 & \(A^2r\)&\(td^2/A^4\)\\
\(rA^3D\)&\(ktd\)
 & \(A/(x^{3/2}r^2)\)&\(\omega^{3/2}d^2/(t^2A^2)\)\\
\(A^3D/x\)&\(k\omega d^3/A^4\)
 & \(1/(x^2r^3)\)&\(\omega^2d^2/(t^3A^2)\)\\
\(A^4/(xr)\)&\(\omega d^2/t\) &&\\
\bottomrule
\end{tabular}
\end{localtable}

The two remaining terms in \eqref{eq:wall-test} are
\[
 \frac{\Delta}{x r^2}=(A^2\Delta)\frac{\omega}{t^2},\qquad
 \frac1{xr}=\frac{\omega d^2}{t A^4}.
\]
Choose \(k\) sufficiently large that the total constant times
\(k^{-1}\) contributes less than \(1/16\) after division of
\eqref{eq:wall-test} by \(d\). Then choose \(t\) sufficiently small
that the \(kt+t\) contribution is less than \(1/16\). With these
two numbers fixed the remaining terms tend to zero with \(\omega\).
For all sufficiently small \(\omega\) the right side of
\eqref{eq:wall-test} is less than \(d/2\), a contradiction. Hence
\(\omega\ge c_1\) for an absolute \(c_1>0\). The case \(d=0\) is
trivial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite} with an absolute constant]
Since \(A\sqrt{x}=W+\sqrt{x}+1\),
Proposition~\ref{prop:lower-scales} gives
\(W+\sqrt x+1\ge c_1^{1/10}d(x)^{2/5}x^{3/5}\).
Appendix~\ref{sec:constant} follows the numerical multipliers through
the same argument and shows that one may take \(c_1^{1/10}=10^{-33}\).
\end{proof}

Three terms decide the exponent, as announced in
Section~\ref{sec:scales-intro}. Angular clipping costs \(A^3/D\),
commuting the mesh mass with the kernel costs \(rA^3D\), and the
corresponding \(rAD\) term in \(\Delta/(xr^2)\) costs \(AD/(xr)\).
Balancing them against a wall discrepancy \(d\) selects \(A^{10}\) of
order \(xd^4\).

\begin{remark}[The construction attains the leading estimates]\label{rem:saturation}
At a half-integer side the packing of Section~\ref{sec:construction}
has \(W\asymp x^{3/5}\), hence \(A\asymp x^{1/10}\). Its two bands have
width of order \(x^{4/5}\) and tilt of order \(x^{-2/5}\). So
\(|T|\asymp x^{1/10}\asymp A\) on a region of rescaled area of order
\(x^{-1/5}\) whose boundary has length of order one. This gives
\(\TV(T)\asymp A\), and row energy \(\int T^2\,dz_1\asymp1\) on the
rows crossing a band, as the comparison of the wall phases requires.
The end columns have tilt of order \(x^{-1/5}\), that is
\(|T|\asymp x^{3/10}\asymp A^3\), the order of the cutoff \(D\) chosen
above, on a region of perimeter of order \(x^{-1/5}\). This gives
\(\TV(H)\asymp AD\). Finally one of the two tags turns by about the
band tilt per tile across a band, so with \(xr\asymp x^{2/5}\) the
deficit is of order \(x^{-1/5}\asymp A/D\asymp rAD\). Thus the bounds on
\(\TV(T)\), \(\TV(H)\) and \(\Delta\) that produce the three leading
terms are attained up to constants, and the scales \(D\) and \(r\) are
those of the construction. This consistency check is not used in the
proofs.
\end{remark}

\subsection{Small normalized waste}\label{sec:small-waste}

Theorem~\ref{thm:finite} is informative when \(A\) is large. When the
waste is at most of order \(\sqrt x\), two further estimates take over.
The first uses a single carrier and no smoothing. The second repeats
the argument of Sections~\ref{sec:preparation}--\ref{sec:row-revision}
with scales adapted to \(a\le1\). They are combined in
Section~\ref{sec:below-profile}.

\begin{proposition}[Single-carrier estimate]\label{prop:one-mode}
For every \(x\ge1\) and every packing in \([0,x]^2\),
\begin{equation}\label{eq:one-mode}
   x\,|e(x)-1|\ \le\ 2\pi\bigl(W+\Cmesh^2W^2\bigr).
\end{equation}
In particular \(x\,d(x)\le2\pi\,\Cmesh^2(W+1)^2\).
\end{proposition}

\begin{proof}
Integrate the carrier \(e(p_1)\) over the container:
\[
   \int_\Omega e(p_1)\,dp=x\int_0^x e(t)\,dt=\frac{x\,(e(x)-1)}{2\pi i}.
\]
The void contributes at most \(W\) in modulus. Let \(Q\) be a tile with
centre \(c_Q\) whose edges have directions
\((\cos\varphi,\sin\varphi)\) and \((-\sin\varphi,\cos\varphi)\).
In the tile coordinates of Section~\ref{sec:axial-currents},
\[
 \int_Q e(p_1)\,dp
 =e(c_{Q,1})\int_{-1/2}^{1/2}\!\!\int_{-1/2}^{1/2}
      e(t_1\cos\varphi-t_2\sin\varphi)\,dt_1\,dt_2
 =e(c_{Q,1})\,\sinc(\cos\varphi)\,\sinc(\sin\varphi).
\]
Let \(\beta_Q=\iota(\varphi)\in[0,\pi/4]\) be the unsigned inclination
of \(Q\). Since \(\varphi\equiv\pm\beta_Q\) modulo \(\pi/2\) and
\(\sinc\) is even with \(|\sinc|\le1\), the modulus of the last
expression is at most
\[
  |\sinc(\cos\beta_Q)|
  =\frac{\sin\bigl(\pi(1-\cos\beta_Q)\bigr)}{\pi\cos\beta_Q}
  \le\frac{1-\cos\beta_Q}{\cos\beta_Q}\le\beta_Q^2 ,
\]
because \(1-\cos\beta\le\beta^2/2\) and \(\cos\beta\ge1/\sqrt2\) on
\([0,\pi/4]\). Hence
\(x|e(x)-1|/(2\pi)\le W+\sum_Q\beta_Q^2\). Finally
\(\sum_Q\beta_Q^2=x\|J_0\|_2^2\le\Cmesh^2W^2\) by
\eqref{eq:original-mesh}. The last assertion uses \(d(x)\le|e(x)-1|\)
and \(W+\Cmesh^2W^2\le\Cmesh^2(W+1)^2\).
\end{proof}

Proposition~\ref{prop:one-mode} is a bound of Roth--Vaughan type,
\(W+1\ge(2\pi)^{-1/2}\Cmesh^{-1}\sqrt{x\,d(x)}\), valid for every
\(x\ge1\). It uses the local inclination lemma only through the edge
sum \eqref{eq:mesh-jumps}.

\begin{lemma}[A floor for the waste below an integer]\label{lem:below-floor}
Let \(K\ge2\) be an integer and \(0<\delta\le1/2\). Every packing in the
square of side \(x=K-\delta\) has
\[
    W\ \ge\ w_0:=\frac{3}{8\pi(1+\Cmesh^2)} .
\]
Consequently \(W+1\le(1+1/w_0)\,W\) for such packings.
\end{lemma}

\begin{proof}
Suppose first that \(K\delta\le1/4\). Then
\(x^2=K^2-2K\delta+\delta^2\) lies strictly between \(K^2-1\) and
\(K^2\), so the number of tiles is at most \(K^2-1\) and
\(W\ge1-2K\delta+\delta^2\ge1/2\).

Suppose now that \(K\delta>1/4\). Then
\(x\delta\ge(K-\tfrac12)\delta\ge\tfrac34K\delta>3/16\), and
\(|e(x)-1|=2\sin(\pi\delta)\ge4\delta\) by concavity of the sine. Thus
\eqref{eq:one-mode} gives \(3/4<2\pi(W+\Cmesh^2W^2)\). If \(W\le1\)
this is at most \(2\pi(1+\Cmesh^2)W\), which gives the claim. If
\(W>1\) there is nothing to prove.
\end{proof}

\begin{proposition}[Wall estimate at small amplitude]\label{prop:small-wall}
There is an absolute constant \(C\) such that every packing with
\(x\ge10^4\) and \(a\le1\) satisfies
\begin{equation}\label{eq:small-wall}
   d(x)\ \le\ C\bigl(a\,x^{-1/4}+x^{-1/2}\bigr).
\end{equation}
Equivalently, if \(W+1\le\sqrt x\) then
\(d(x)\,x^{3/4}\le C\,(W+1+x^{1/4})\).
\end{proposition}

\begin{proof}
Apply the estimates of
Sections~\ref{sec:preparation}--\ref{sec:row-revision} in their
original form, with the normalized waste \(a\), and take
\[
   D=x^{1/4},\qquad r=x^{-1/2},\qquad C_0=4C_{\rm V}.
\]
Then \(10\le D\le\sqrt x/10<(\pi/8)\sqrt x\) and \(r\le1/100\), so
Propositions~\ref{prop:mesh-preparation}, \ref{prop:axial-smoothing},
\ref{prop:axial-moduli}, \ref{prop:diag-id} and~\ref{prop:row-bound}
apply, and \(|\Yr|\ge1/2\). Since \(a\le1\le x\), the six terms of
\(\Eax\) in \eqref{eq:axial-error} are
\[
  ax^{-1/4},\quad ax^{-1/2},\quad ax^{-1/4},\quad ax^{-3/4},\quad
  a^2x^{-1/2},\quad ax^{-1},
\]
so \(\Eax\le Cax^{-1/4}\). The two further terms of \(\Edg\) in
\eqref{eq:mixed-error} are \(ax^{-1/2}\) and \(x^{-1/2}\).
By \eqref{eq:prepared}, \(W'/x^2\le W'/x\le Cax^{-1/4}\). Hence
\(\Delta\le C(ax^{-1/4}+x^{-1/2})\) by \eqref{eq:deficit}.
In \eqref{eq:wall-test} we have \(a^2(\Delta+r)\le\Delta+r\),
\(\Delta/(xr^2)=\Delta\) and \(1/(xr)=x^{-1/2}\). Therefore the right
side of \eqref{eq:wall-test} is at most \(C(ax^{-1/4}+x^{-1/2})\).
Multiplying \eqref{eq:small-wall} by \(x^{3/4}\) gives the second form.
\end{proof}

For \(x^{-1/4}\le a\le1\) the estimate \eqref{eq:small-wall} reads
\(W+1\gg d(x)\,x^{3/4}\). This is linear in the mismatch, whereas
\eqref{eq:one-mode} gives the square root. The two agree in order when
\(d(x)\asymp x^{-1/2}\), and \eqref{eq:small-wall} agrees with
Theorem~\ref{thm:finite} when \(d(x)\asymp x^{-1/4}\).

\section{Waste above an integer}\label{sec:above}

Write \(x=n+\varepsilon\), \(n=\lfloor x\rfloor\). The grid loses a
strip of width \(\varepsilon\) along each of two sides. We test one
of these directions with a period-one function whose last positive
stripe fills the excess interval \([n,x]\). The cost of applying this
test to a tilted unit depends quadratically on its inclination, and the
diagonal energy bound \eqref{eq:mixed-test} shows that on most rows the
inclinations are small in mean square when \(W=o(x^{3/5})\).

\begin{proposition}[Positive excess]\label{prop:above-profile}
There exist absolute constants \(c_-,c_+>0\) and \(X_0\ge1\) such that,
for every integer \(n\ge0\) and every \(0\le\varepsilon\le1/2\) with
\(x=n+\varepsilon\ge X_0\),
\begin{equation}\label{eq:above-profile}
 c_-\min\{x\varepsilon,x^{3/5}\}\le W(x)
 \le c_+\min\{x\varepsilon,x^{3/5}\}.
\end{equation}
For any sequence \(x_j=n_j+\varepsilon_j\to\infty\) with
\(n_j\in\mathbb N\), \(0<\varepsilon_j\le1/2\), and any packings
\(\mathcal P_j\) in these squares,
\begin{equation}\label{eq:above-ratio}
 W_{\mathcal P_j}=o(x_j^{3/5})
 \quad\Longrightarrow\quad
 \liminf_{j\to\infty}\frac{W_{\mathcal P_j}}{x_j\varepsilon_j}\ge1 .
\end{equation}
The lower limit is understood in \([0,+\infty]\).
\end{proposition}

This is part~(a) of Theorem~\ref{thm:profile}. We prove a finite
estimate uniform over the individual packings. Throughout the section
\(W=W_{\mathcal P}\) is the waste of the \emph{original} packing, and we
write
\[
  y=\sqrt{x},\qquad A=1+\frac{W+1}{y},\qquad \bar A=\Cmesh\,A ,
\]
with \(\Cmesh=37538\cdot262440\) as in Lemma~\ref{lem:mesh-jumps}. The
estimates of Section~\ref{sec:lower} are used with \(A\) in place of
\(a\), as explained in Section~\ref{sec:lower-scales}.

\subsection{A stripe on each original square}

\begin{lemma}[Weighted stripe inequality]\label{lem:above-stripe}
Let \(0<\varepsilon\le1/2\), \(x=n+\varepsilon\ge1\), and let
\(\psi:\mathbb R\to[0,1]\) have Lipschitz constant \(\Gamma\).
On the rescaled interior of each original unit \(Q\) put
\(J_0=y\beta_Q\), where \(\beta_Q\in[0,\pi/4]\) is its unsigned
inclination, and put \(J_0=0\) elsewhere. Then
\begin{equation}\label{eq:stripe}
\begin{aligned}
 (1-\varepsilon)\int_0^1\psi(z_2)\,dz_2
 \le {}&(1-\varepsilon)\frac{W}{x\varepsilon}
       +2\int_S\psi(z_2)\, J_0(z)^2\,dz\\
       &+\frac{4\Gamma\bar A^2+2\Gamma\bar A}{\sqrt{x}} .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
On the physical horizontal coordinate use
\(\Phi_\varepsilon(t)=\varepsilon^{-1}
 \mathbf 1_{[0,\varepsilon)}(\{t\})-1\), where \(\{t\}\) is the
fractional part. Each full period has mean zero and absolute integral
\(\varepsilon(\varepsilon^{-1}-1)+(1-\varepsilon)=2(1-\varepsilon)\).
Since \(\Phi_\varepsilon\ge-1\), for any interval \(I\) of length
\(|I|\le1\) a containing unit interval gives
\begin{equation}\label{eq:stripe-period}
 \int_I \Phi_\varepsilon\le1-|I|,\qquad
 \int_I|\Phi_\varepsilon|\le 2(1-\varepsilon).
\end{equation}
The terminal interval \([n,x]\) contributes \(1-\varepsilon\), hence
the integral over the whole container of
\(\psi(p_2/x)\, \Phi_\varepsilon(p_1)\), divided by \(x\), is the left
side of \eqref{eq:stripe}.

Choose the near-horizontal unit edge direction of \(Q\), with signed
angle \(\varphi\), so \(|\varphi|=\beta_Q\). With centre \(c_Q\),
parametrize the square by
\[
 p=c_Q+t_1(\cos\varphi,\sin\varphi)+t_2(-\sin\varphi,\cos\varphi),
 \qquad |t_1|,|t_2|\le\tfrac12 .
\]
Fix \(t_2\). In the \(t_1\)-integral, \(dp_1=\cos\varphi\,dt_1\) and the
image interval has length \(\cos\varphi\). Replacing the weight by
\(\psi((c_{Q,2}+t_2\cos\varphi)/x)\) costs at most
\(\Gamma|\sin\varphi|/(x\cos\varphi)\) by \eqref{eq:stripe-period}. The
remaining integral is bounded above by the frozen weight times
\((1-\cos\varphi)/\cos\varphi\). Here \(\cos\varphi\ge1/2\),
\(1-\cos\varphi\le\varphi^2/2\), and \(|\sin\varphi|\le|\varphi|\).
Moving the frozen weight to the centre in this last bound costs at
most \(\Gamma\beta_Q^2/(2x)\). Integrating over \(t_2\), each tile
therefore contributes at most
\[
 2\psi(c_{Q,2}/x)\,\beta_Q^2+
 \frac{2\Gamma}{x}(\beta_Q+\beta_Q^2).
\]
The void contributes at most \((\varepsilon^{-1}-1)W\), since its
physical area is \(W\). By \eqref{eq:original-mesh},
\(\|J_0\|_2\le\Cmesh W/y\le\bar A\). Consequently
\[
  \frac1x\sum_Q\beta_Q^2=\int_S J_0^2\le\bar A^2,\qquad
  \frac1{x^2}\sum_Q\beta_Q\le\frac{\bar A}{\sqrt{x}} .
\]
The second inequality uses Cauchy--Schwarz and \(N\le x^2\).
Within each rescaled tile the height differs from \(c_{Q,2}/x\) by at
most \(1/x\). Thus replacing
\(x^{-1}\sum_Q\psi(c_{Q,2}/x)\beta_Q^2\)
by \(\int_S\psi J_0^2\) costs at most \(\Gamma\bar A^2/x\). Adding the
tile errors, dividing the original integral by \(x\), and using
\(x^{-1}\le x^{-1/2}\) yields \eqref{eq:stripe}. The peak
\(\varepsilon^{-1}-1\) occurs only in the original void term.
\end{proof}

\subsection{Recovering the original angles}

\begin{lemma}[Original and retained mesh values]\label{lem:above-comparison}
Let \(g=T_0\) be the original scaled unsigned pixel field and
\(T\) the signed field after the superlevel cut at height
\(t_0\in[D/2,D]\) of Proposition~\ref{prop:mesh-preparation}. If
\(D<y\pi/8\), then \(g^2=T^2\) wherever \(g\le D/2\), up to
pixel boundaries. With \(C_{\rm cmp}=36\pi\,\Cloc+1\),
\begin{equation}\label{eq:original-angle-error}
 \|J_0^2-g^2\|_{L^1(\mathbb R^2)}
     \le 2C_{\rm cmp}\frac{W}{x}.
\end{equation}
The total variation of \(g\), including the wall jumps to its
zero extension, is at most \(\bar A\).
\end{lemma}

\begin{proof}
All labels use the same representative tile of a site. If \(g\le D/2\)
the pixel interior is outside the selected set \(E\). Its representative
has inclination at most \(D/y<\pi/8\), so the absolute signed label
equals the unsigned label. By Proposition~\ref{prop:mesh-preparation},
\(T=T_s\) off \(E\). Both labels at an unrepresented site are zero. The
variation estimate is the first bound of \eqref{eq:original-mesh}.

For the discrepancy on the occupied region, use the unsigned instance
of \eqref{eq:mesh-compare} for the original packing. Rescaling its
values by \(y\) and areas by \(x^{-2}\) gives an \(L^1\) error of at
most \(36\pi\,\Cloc W/(xy)\). On the original void, of rescaled
area \(W/x^2\), we have \(J_0=0\) and \(0\le g\le y\), so this
region adds at most \(W/(xy)\). Both fields vanish outside \(S\).
Multiplication by \(|J_0+g|\le2y\) gives
\eqref{eq:original-angle-error}.
\end{proof}

\begin{lemma}[Small signed energy on most rows]\label{lem:above-rows}
Fix \(0<\sigma\le1\). There exists \(0<\ell<1/64\), as small as
required in terms of \(\sigma\), with the following property.
If \(A^{10}\le\ell^8 x\), set \(D=A^3/\ell\) and
\(r=\ell^2/A^6\). There is a measurable set \(\Yr\subset[2r,1-2r]\)
of heights such that
\begin{equation}\label{eq:above-mixed}
 |[0,1]\setminus \Yr|\le\sigma/16,\qquad
 \int_{[0,1]\times \Yr}T^2\le\sigma/32.
\end{equation}
\end{lemma}

\begin{proof}
Recall from Section~\ref{sec:row-revision} that the row variations
\(\vartheta\) of \(T\) satisfy \(\int\vartheta\le C_{\rm V}A\).
Take \(C_0=32 C_{\rm V}/\sigma\). Exclude the two collars of total width
\(4r\) and all lines of variation greater than \(C_0A\).
Their total measure is at most \(4r+\sigma/32\). Choose
\(\ell\) small enough to have \(4\ell^2\le\sigma/32\).
On every remaining line \(|T|\le C_0A\) almost everywhere, by
extension from value zero at its left end.

Use the diagonal energy bound \eqref{eq:mixed-test} on these rows,
before comparing the two wall phases. The omitted left and right
collars contribute at most \(4r C_0^2 A^2\) to the \(T^2\) integral.
Here \(T^2\le C H\) and \(A^{10}/x\le\ell^8\). In particular
\(D/y\le\ell^3/A^2<1/8\). To see uniform smallness in
\eqref{eq:ledger}, make the parameter substitution there with
\(d=1,\ k=1/\ell,\ t=\ell^2\), irrespective of the actual phase
of the outer wall. The only uses of \(d\) in this substitution are
the choices of \(D,r\). The three terms independent of \(x\) are
\(\ell,\ell,\ell^2\). Writing \(\omega_1=A^{10}/x\le\ell^8\), the other
six entries in Table~\ref{tab:lower-scales} are bounded, respectively,
by \(\sqrt{\omega_1}\), \(\omega_1/\ell\), \(\omega_1/\ell^2\),
\(\omega_1^{3/2}/\ell^2\), \(\omega_1^{3/2}/\ell^4\), and
\(\omega_1^2/\ell^6\), after dropping inverse powers of \(A\).
Thus the table bounds the energy and deficit terms by \(C\ell\).
Also
\[
 \frac{\Delta}{xr^2}\le(A^2\Delta)\frac{\ell^8}{\ell^4},
 \qquad \frac{1}{xr}\le \frac{\ell^8}{\ell^2},
 \qquad rA^2\le\ell^2 .
\]
The row estimate including the collars is therefore at most
\(C_{C_0}\ell\), where the constant is fixed once \(\sigma\)
has been chosen. Taking \(\ell\) small enough gives
\eqref{eq:above-mixed}.
\end{proof}

\subsection{A transverse weight on coarse strips}

\begin{lemma}[Transfer from signed to original angles]\label{lem:above-mask}
Let \(\Yr\) satisfy \eqref{eq:above-mixed}. The pixel side in rescaled
coordinates is \(h/x=1/\lceil10x\rceil\). Define
\[
 \tau=\frac{\sigma^2}{4096\bar A^2},\qquad
 \Theta=\frac{16\bar A}{\sigma},\qquad
 \nu_0=\frac{\sigma}{100\bar A},\qquad
 \Gamma_\sigma=\frac{524288\,\Cmesh^2}{\sigma^3}.
\]
Suppose \(h/x\le\tau/2\) and \(4\Theta\le D<y\pi/8\).
Then there is a weight \(0\le\psi\le1\) of Lipschitz constant at most
\(\Gamma_\sigma A^2\) such that \(\int_0^1\psi\ge1-\sigma\) and
\begin{equation}\label{eq:above-smooth}
 \int_S\psi J_0^2
 \le 8\int_{[0,1]\times \Yr}T^2+\frac{\sigma}{5}
     +2C_{\rm cmp}\frac{W}{x}.
\end{equation}
\end{lemma}

\begin{proof}
Group the zero-extended fine mesh into disjoint coarse square blocks of
side \(\tau'=(h/x)\lfloor\tau x/h\rfloor\), so
\(\tau/2\le \tau'\le\tau\). Take all full horizontal strips of
this height starting at zero and lying in \([0,1]\), and all columns
meeting \([0,1)\). The unfinished top strip has height at most
\(\tau'\). For a block \(\mathfrak B\) let \(\nu_{\mathfrak B}\) be \(h/x\)
times the sum of the absolute jumps of \(g\) on internal pixel edges of
\(\mathfrak B\). The variation bound gives
\(\sum_{\mathfrak B} \nu_{\mathfrak B}\le2\bar A\), allowing each edge in
the sum at most twice. Let \(\vartheta_0(z_2)\) be the variation of
\(z_1\mapsto g(z_1,z_2)\) on the entire horizontal line. Then
\(g(z_1,z_2)\le \vartheta_0(z_2)\) almost everywhere and
\(\int_{\mathbb R}\vartheta_0\le \bar A\).

Discard each full strip \(\mathfrak S\) that fails any of
\[
 \sum_{\mathfrak B\text{ in the strip}} \nu_{\mathfrak B}\le\nu_0,\qquad
 \int_{\mathfrak S} \vartheta_0\le \tau'\Theta,\qquad
 |\mathfrak S\cap \Yr|\ge \tau'/2 .
\]
The widths lost to the three tests are bounded by
\(2\tau'\bar A/\nu_0\), \(\bar A/\Theta\), and
\(2|[0,1]\setminus \Yr|\), respectively, by summation
over the disjoint strips. In each retained strip put \(\psi=0\) on
the two edge intervals of length \(\sigma\tau'/64\), make linear ramps
of length \(\sigma\tau'/64\) next to those intervals, and set
\(\psi=1\) on the middle interval of length \((1-\sigma/16)\tau'\).
Put \(\psi=0\) off these strips. Its Lipschitz constant is at most
\(64/(\sigma\tau')\le128/(\sigma\tau)=\Gamma_\sigma A^2\).
Its integral is at least
\[
 \Bigl(1-\frac\sigma{16}\Bigr)
 \bigl(1-\tau'-2\tau'\bar A/\nu_0-\bar A/\Theta
       -2|[0,1]\setminus \Yr|\bigr)
 \ge 1-\sigma .
\]
Indeed \(\tau'\le\sigma/16\),
\(2\tau'\bar A/\nu_0\le200\sigma/4096\),
\(\bar A/\Theta=\sigma/16\), and the last loss is at most \(\sigma/8\).

For a retained block, its mean
\(\bar g=|\mathfrak B|^{-1}\int_{\mathfrak B}g\) satisfies
\(0\le \bar g\le \Theta\). Put
\(\mathfrak B_{\Yr}=\mathfrak B\cap(\mathbb R\times \Yr)\), so
\(|\mathfrak B_{\Yr}|\ge |\mathfrak B|/2\). Where \(g\le D/2\),
Lemma~\ref{lem:above-comparison} gives \(g^2=T^2\) and hence
\(\bar g^2\le2T^2+2(g-\bar g)^2\).
Where \(g>D/2\ge2\bar g\), the same inequality follows from
\(\bar g^2\le(g-\bar g)^2\). Integrate it on \(\mathfrak B_{\Yr}\), then
use \(g^2\le2\bar g^2+2(g-\bar g)^2\) on \(\mathfrak B\), obtaining
\[
 \int_{\mathfrak B} g^2\le8\int_{\mathfrak B_{\Yr}} T^2
      +10\int_{\mathfrak B}(g-\bar g)^2 .
\]

Let \(N_{\mathfrak B}=\tau'x/h\) be the number of pixels along a side of
a block. In the \(N_{\mathfrak B}\times N_{\mathfrak B}\) array of pixel
values \(g_{kl}\), let \(\mathfrak r_l\) and \(\mathfrak c_k\) be the sums
of absolute internal jumps along row \(l\) and along column \(k\), and
set \(\mathfrak r=\sum_l\mathfrak r_l,\ \mathfrak c=\sum_k \mathfrak c_k\).
Connect \((k,l)\) to each pixel \((k',l')\) along the original row and
the target column and average. This gives
\(|g_{kl}-\bar g|\le \mathfrak r_l+\mathfrak c/N_{\mathfrak B}\). Reversing
the directions gives
\(|g_{kl}-\bar g|\le \mathfrak c_k+\mathfrak r/N_{\mathfrak B}\). Multiply
these two estimates, sum over all \(k,l\), and multiply by \((h/x)^2\).
The result is
\(\int_{\mathfrak B}(g-\bar g)^2\le (h/x)^2(\mathfrak r+\mathfrak c)^2
 =\nu_{\mathfrak B}^2\).
Each retained \(\nu_{\mathfrak B}\le\nu_0\), so their squared sum is
at most \(2\nu_0\bar A\). Summing the block estimates, using
\(0\le\psi\le1\) and the zero extension outside the square, bounds
\(\int_S\psi g^2\) by
\(8\int_{[0,1]\times \Yr}T^2+20\nu_0\bar A\).
Equation~\eqref{eq:original-angle-error} changes \(g\) to \(J_0\)
at the stated cost, and \(20\nu_0\bar A=\sigma/5\).
\end{proof}

\subsection{The coefficient of the positive excess}

\begin{proposition}[A uniform slope below the three-fifths scale]\label{prop:above-slope}
For every \(0<\gamma<1\) there exist \(c_\gamma>0\) and
\(X_\gamma\ge1\) such that every packing with
\(x=n+\varepsilon\ge X_\gamma\), \(0<\varepsilon\le1/2\), and
\(W\le c_\gamma x^{3/5}\) satisfies \(W\ge(1-\gamma)x\varepsilon\).
\end{proposition}

\begin{proof}
Choose the constants in the following order. First fix
\(\sigma=\gamma/32\). Next choose \(C_0\) and then \(\ell\) as in
Lemma~\ref{lem:above-rows}, making \(1/\ell\ge64\,\Cmesh/\sigma\).
This gives \(D=A^3/\ell\ge4\Theta\). Finally choose \(U_\gamma\ge1\)
larger than each of
\[
 \ell^{-4},\quad 8192\,\Cmesh^2/\sigma^2,\quad
 2C_{\rm cmp}/\sigma,\quad
 (4\Gamma_\sigma \Cmesh^2+2\Gamma_\sigma \Cmesh)/(2\sigma).
\]
All these choices precede the choice of \(x\) and of the packing.
The block width and taper now follow the explicit formulas in
Lemma~\ref{lem:above-mask}. Assume for the moment that
\(U_\gamma A^5\le y\). Then \(A^{10}\le\ell^8x\) and
\(h/x\le\tau/2\). Since \(W/x\le A/y\), the original-void comparison
term in \eqref{eq:above-smooth} is at most \(\sigma\). Equations
\eqref{eq:above-mixed} and \eqref{eq:above-smooth} give
\(\int_S\psi J_0^2\le(8/32+1/5+1)\sigma\le2\sigma\).
With \(\Gamma=\Gamma_\sigma A^2\) the last term of \eqref{eq:stripe} is
at most
\((4\Gamma_\sigma \Cmesh^2+2\Gamma_\sigma \Cmesh)A^4/y\le2\sigma\).
Consequently
\[
 (1-\varepsilon)(1-\sigma)
 \le(1-\varepsilon)\frac{W}{x\varepsilon}+6\sigma .
\]
Since \(1-\varepsilon\ge1/2\), this gives
\(W/(x\varepsilon)\ge1-13\sigma\ge1-\gamma\).

Take \(c_\gamma=1/(4U_\gamma)\) and
\(X_\gamma=(8U_\gamma)^{10}\). For \(x\ge X_\gamma\) and
\(W\le c_\gamma x^{3/5}\) one has
\(A\le2+c_\gamma x^{1/10}\le x^{1/10}/U_\gamma\).
As \(U_\gamma\ge1\), this implies \(U_\gamma A^5\le y\), as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:above-profile}]
For any sequence in \eqref{eq:above-ratio} and any fixed
\(0<\gamma<1\), the small-waste assumption eventually gives
\(W_{\mathcal P_j}\le c_\gamma x_j^{3/5}\). The preceding proposition
implies the lower limit is at least \(1-\gamma\). Taking
\(\gamma\downarrow0\) proves \eqref{eq:above-ratio}.

For the uniform lower bound in \eqref{eq:above-profile}, fix
\(\gamma=1/2\). At every \(x\ge X_{1/2}\) with positive excess,
each packing has \(W>c_{1/2}x^{3/5}\) or \(W\ge x\varepsilon/2\).
Thus \(c_-=\min(c_{1/2},1/2)\) works for the minimum. For the upper
bound the \(n\times n\) grid leaves \(2x\varepsilon-\varepsilon^2\).
For \(\varepsilon>0\), take \(K=n+1\) and \(\delta=1-\varepsilon\)
in Proposition~\ref{prop:construct-rate}. Since \(K\le x+1\) and
\(\delta<1\), its construction gives the uniform \(O(x^{3/5})\)
bound (also proved in \cite{Bui,McC}). At \(\varepsilon=0\) the exact
grid proves both inequalities.
\end{proof}

\begin{remark}[The constant in the excess regime]\label{rem:excess-constant}
In the range \(x^{-1}\ll\varepsilon\ll x^{-2/5}\) the grid wastes
\(2x\varepsilon(1+o(1))\), while \eqref{eq:above-ratio} gives
\(W(x)\ge(1-o(1))x\varepsilon\). The stripe test sees only one of the
two coordinate directions. We do not know whether
\(W(x)/(x\varepsilon)\) has a limit in this range; its limit points lie
between \(1\) and \(2\).
\end{remark}

\begin{corollary}[Finite positive-excess estimate]\label{cor:above-finite}
For \(0<\varepsilon\le1/2\) and \(10^{180}A^5\le\sqrt{x}\), every
packing has \(W\ge(51/64)x\varepsilon\). If
\(0\le\varepsilon\le1/2\), \(\chi\ge0\),
\(x\ge10^{360}(\chi+2)^{10}\) and \(W\le \chi\sqrt{x}\), then
\(\varepsilon\le64\chi/(51\sqrt{x})\).
\end{corollary}
\begin{proof}
This uses the numerical constants of Appendix~\ref{sec:constant} and
its notation \(\mathfrak P_1,\mathfrak P_2,\mathfrak F\).
Use \(\sigma=1/64\), \(\ell=10^{-90}\), \(D=A^3/\ell\) and
\(r=\ell^2/A^6\). Put \(\varsigma=A^5/(y\ell^2)\), so the hypothesis is
\(0<\varsigma\le1\). Then \(D/y=\varsigma\ell/A^2<1/8\). These are the
substitutions in the proof of Proposition~\ref{prop:effective-scale}
with \(d=1\) and with the present value of \(\ell\). The seven terms of
\(A^2\mathfrak P_1/\ell\) and the two terms of \(\mathfrak P_2/\ell\)
listed there are each at most one, also when \(\varsigma=1\). Thus
\(A^2\mathfrak P_1\le7\ell\), \(\mathfrak P_2\le2\ell\),
\(\mathfrak P_1/(y^2r^2)=\varsigma^2 A^2\mathfrak P_1\le7\ell\), and
\(1/(y^2r)\le\ell\). In particular \(\mathfrak F\le17\ell\).

Use the row cutoff \(C_0=2048\, C_{\rm prep}\), with
\(C_{\rm prep}=20000000\cdot262440\). Markov's inequality excludes at
most \(1/2048\) of the heights, and the two transverse collars have
total width \(4r\le1/2048\). In \eqref{eq:row-budget} take
\(\Lambda=3200(C_0 A)^2\) and \(\Delta=10^{45}\mathfrak P_1\), using the
deficit bound of Appendix~\ref{sec:constant} on this retained set of
rows. The gradient and endpoint terms inside the brackets are at most
\(3202\cdot10^{56}\mathfrak F\) and \(2\cdot10^6\mathfrak F\),
respectively. On the core, Lemma~\ref{lem:diag-moments} gives
\(T^2\le4H\le16B\le6400B\). On the two omitted side collars
\(|T|\le C_0 A\). Since \(rA^2\le \mathfrak F\), the integral of \(T^2\)
on all the retained rows is bounded by \(\mathfrak F\) times
\[
 12800\bigl(10^{41}+3200 C_0^2\,10^{45}
                    +3202\cdot10^{56}+2\cdot10^6\bigr)+8 C_0^2
 <10^{85}.
\]
Thus the squared-angle integral on these rows is at most
\(17\cdot10^{85}\ell\le\sigma/32\), and their complement has measure
at most \(1/1024=\sigma/16\). These are both bounds in
\eqref{eq:above-mixed}. The remaining constants satisfy
\(8192\, \Cmesh^2/\sigma^2<10^{180}\),
\(2C_{\rm cmp}\le10^{180}\sigma\), and
\(4\Gamma_\sigma \Cmesh^2+2\Gamma_\sigma \Cmesh\le2\sigma\,10^{180}\).
Also \(64\,\Cmesh/\sigma\le 1/\ell\). Lemmas~\ref{lem:above-mask}
and~\ref{lem:above-stripe} now give the ratio \(1-13\sigma=51/64\)
by the same arithmetic as in Proposition~\ref{prop:above-slope}.
Under the hypotheses involving \(\chi\), one has \(A\le \chi+2\) and
hence \(10^{180}A^5\le\sqrt{x}\). The conclusion also holds at
\(\varepsilon=0\).
\end{proof}

\section{Packing a square just below an integer}\label{sec:construction}

Fix a prescribed side \(x=K-\delta\), where \(K=\lceil x\rceil\)
and \(0\le\delta<1\). For a particular packing \(\mathcal P\), write
\(W_{\mathcal P}=x^2-\#\mathcal P\). At an integer side the grid has
zero waste. For positive shortfall,
Proposition~\ref{prop:construct-rate} constructs a packing with waste at
most \(C\max\{\sqrt K,K^{3/5}\delta^{2/5}\}\).

The layout has three kinds of regions (Figure~\ref{fig:layout}). An
integer grid of side \(G\) fills one corner. Two bands of width \(w\),
along the right and the top, are filled by rows of \(m\) units tilted
by a small angle \(\theta\), so that a row of \(m\) units spans the
width \(w=m\cos\theta+\sin\theta\), which is less than \(m\). This is
how the side \(K\) is shortened to \(K-\delta\). Each row wastes only
\(\tan\theta\). Where the rows stop, at the two ends of each band, a
trapezoid remains whose roof has the small slope \(\tan\theta\).
Filling such an end with columns of axis-parallel units loses about
half a unit per unit of width, hence of order \(w\). For wide ends this
is too much, and the rest of the construction concerns the ends.
Section~\ref{sec:joined-ends} fills a piece of an end, a \emph{cap},
with columns of units tilted by a larger angle, whose heights can be
adjusted in small steps, and with horizontal rows beside them.
Section~\ref{sec:chain} places the cuts between consecutive caps so
that the horizontal rows can be joined across the cuts with almost no
rounding loss. Section~\ref{sec:construct-rate} sums the losses, and
Section~\ref{sec:shallow} gives a shallower variant for very small
shortfalls. The tilt and end constructions use ideas of Ryu and the
geometry formalized by Daniel~\cite{Ryu,Daniel}. Karimi analyzes a
packing with cropped rows in such bands~\cite{Karimi}. In this section
the letters \(c,s\) without subscript are reserved for the cosine and
sine of the column angle of a cap; those of the band angle are
\(\cth,\sth\).

\subsection{The integer core and the two tilted bands}\label{sec:band-body}

Write \(\cth=\cos\theta,\ \sth=\sin\theta,\ \mu=\sth/\cth\) for the
band angle. In this subsection and in the joined-chain construction,
choose an integer \(n\ge64\), set \(b=n^2\), and take
\[
 \tan(\theta/2)=1/b,\qquad \cth=\frac{b^2-1}{b^2+1},\quad
 \sth=\frac{2b}{b^2+1},\quad \mu=\frac{2b}{b^2-1}.
\]
The square choice gives the end construction the integer \(n=\sqrt b\),
both for its initial half-angle tangent \(1/(2n)\) and for the maximum
number of consecutive angle adjustments.

\begin{lemma}[Band geometry and count]\label{lem:band-body}
Suppose \(b^2\le K,\ \delta n^5\le K,\ 0<\delta<1\).
Set
\begin{equation}\label{eq:body-parameters}
 m=\left\lceil b+\delta(b^2+1)/2\right\rceil,\quad
 G=K-m,\quad w=m\cth+\sth,\quad S=G+w.
\end{equation}
The grid has side \(G\). The two bands have width \(w\); the band along
the right side has length \(Y=S\) and the band along the top has length
\(Y=G\). In a band of length \(Y\) place \(R_Y\) rows of
\(m\) units, where
\[
 y_0=32b+\sth\mu,\qquad u=m\sth+\cth,\qquad
 R_Y=1+\lfloor (Y-u-2y_0)\cth\rfloor .
\]
They leave two end trapezoids. In the local coordinates \((X,Z)\) of
each end the roof is \(Z=L+\mu X\), \(0\le X\le w\). At the lower end
\(L=32b\); at the upper end \(32b\le L<32b+1/\cth\). The area between
these trapezoids exceeds \(mR_Y\) by \(R_Y\mu\le Y\sth\). The grid,
rows, and four trapezoids are inside \([0,x]^2\); the outer strip has
area at most \(4K/(b^2+1)\).
\end{lemma}

\begin{proof}
The identities \(\sth=b(1-\cth)\) and \(w=m-(m-b)(1-\cth)\) give
\(S=K-(m-b)(1-\cth)\). The ceiling in \eqref{eq:body-parameters}
therefore gives \(0\le x-S<1-\cth\), so
\(x^2-S^2\le2K(1-\cth)=4K/(b^2+1)\).
Since \(n\ge64\), we have
\(\delta b^2\le K/n\), \(b\le K/4096\), and
\(m\le b+K/128+2<K/4\).
Thus \(G>3K/4\), and \(u+2y_0\le m+64b+5<G\), so \(R_Y\ge1\).
Partition the square of side \(S\) at the lines along the top and
right edges of its \(G\)-square core. Translate the right band by
\((G,0)\) and place the top band by \((X,Z)\mapsto(Z,G+X)\).
Their interiors are disjoint.

In local band coordinates row \(j\) starts at
\((\sth,y_0+j/\cth)\), with \(0\le j<R_Y\). From this point lay \(m\)
unit squares in direction \((\cth,\sth)\), using \((-\sth,\cth)\) as
their second axis. The abscissae range from \(0\) to \(w\).
On row \(j\) the linear form \(Z-\mu X\) ranges from
\(32b+j/\cth\) to \(32b+(j+1)/\cth\), since its increment along the
second axis is \(\cth+\mu \sth=1/\cth\). This proves disjointness of the
row interiors. The common strip occupied by the rows has area
\(R_Yw/\cth=R_Y(m+\mu)\); the unused area within it is \(R_Y\mu\).
The inequality \(R_Y\le \cth Y\) follows from
\(\cth(u+2y_0)\ge1\).

The first supporting line gives the lower trapezoid. Turn the upper
trapezoid through a half-turn \((X,Z)\mapsto(w-X,Y-Z)\). Its left
roof height is \(Y-\mu w-32b-R_Y/\cth\). If
\(\nu=(Y-u-2y_0)\cth-(R_Y-1)\in[0,1)\), this height equals
\(32b+\nu/\cth\), using \(\cth+\sth\mu=1/\cth\). Thus the upper end
count uses the actual remainder in the row floor for its own length
\(Y\).
\end{proof}

The lift \(32b\) provides room for the end columns. In the notation
of Section~\ref{sec:chain}, their tilt has
\(1-\cos\alpha\ge1/(4b)\), while the intended integer height exceeds
the left roof by less than \(3\). At height \(32b\) the product
\(32b(1-\cos\alpha)\) is at least \(8\), leaving room for the
unit-square corner as well. The remaining estimates below use the same
lift.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[scale=0.62,>={Stealth[length=1.8mm]}]
 \fill[gray!12] (0,0) rectangle (7,7);
 \foreach \i in {0.5,1,...,6.5} {\draw[gray!55,line width=0.2pt] (\i,0)--(\i,7);
                                 \draw[gray!55,line width=0.2pt] (0,\i)--(7,\i);}
 \fill[gray!45] (7,0)--(9.6,0)--(9.6,1.55)--(7,1.2)--cycle;
 \fill[gray!45] (7,8.05)--(9.6,8.4)--(9.6,9.6)--(7,9.6)--cycle;
 \foreach \k in {0,...,15} \draw[line width=0.3pt] (7,1.2+0.45667*\k)--(9.6,1.55+0.45667*\k);
 \fill[gray!45] (0,7)--(1.2,7)--(1.55,9.6)--(0,9.6)--cycle;
 \fill[gray!45] (5.45,7)--(7,7)--(7,9.6)--(5.8,9.6)--cycle;
 \foreach \k in {0,...,9} \draw[line width=0.3pt] (1.2+0.47222*\k,7)--(1.55+0.47222*\k,9.6);
 \draw[line width=0.6pt] (0,0) rectangle (7,7);
 \draw[line width=0.6pt] (7,0) rectangle (9.6,9.6);
 \draw[line width=0.6pt] (0,7) rectangle (7,9.6);
 \draw[line width=0.9pt] (0,0) rectangle (10,10);
 \node at (3.5,3.5) {integer grid \(G\times G\)};
 \node[font=\small] at (8.3,0.55) {end};
 \node[font=\small] at (8.3,9.0) {end};
 \node[font=\small] at (0.6,8.3) {end};
 \node[font=\small] at (6.45,8.3) {end};
 \node[font=\small,fill=white,inner sep=1.5pt] at (8.3,4.8) {rows};
 \node[font=\small,fill=white,inner sep=1.5pt] at (3.5,8.3) {rows};
 \draw[<->] (0,-0.5)--(7,-0.5) node[midway,below] {\(G\)};
 \draw[<->] (7,-0.5)--(9.6,-0.5) node[midway,below] {\(w\)};
 \draw[<->] (0,-1.45)--(10,-1.45) node[midway,below] {\(x=K-\delta\)};
 \draw[<->] (-0.5,0)--(-0.5,9.6) node[midway,left] {\(S\)};
 \draw[<->] (10.5,0)--(10.5,9.6) node[midway,right] {\(Y=S\)};
 \draw[<->] (0,10.5)--(7,10.5) node[midway,above] {\(Y=G\)};
\end{tikzpicture}
\caption{The layout of Lemma~\ref{lem:band-body}, not to scale. The
core is an integer grid. In each band the rows of \(m\) tilted units
cross the band; the four shaded ends are the trapezoids filled in
Sections~\ref{sec:joined-ends} and~\ref{sec:chain}. The outer strip
between the inner square of side \(S\) and the container has width
less than \(1-\cos\theta\).}
\label{fig:layout}
\end{figure}

\subsection{One cap}\label{sec:joined-ends}

Use \(X\) along the wall and \(Z\) perpendicular to it. In these
coordinates one end is \(0\le X\le w,\ 0\le Z\le L+\mu X\).
A \emph{chain} is the part of an end between two prescribed vertical
lines. Its abscissa starts at zero, and \(L\) then denotes the actual
roof height at that starting line. Inside a chain, a \emph{cap} is a
central trapezoid between two successive vertical \emph{cuts}, with its
own abscissa \(v\) starting at its left cut and its own left roof
height, again denoted \(L\) when a single cap is considered. The two
portions of a chain outside all central caps are its \emph{terminals};
they will be filled with vertical stacks of horizontal units.
Figure~\ref{fig:cap} shows one cap.

\begin{lemma}[One cap and its available intervals]\label{lem:cut-cap}
In a cap of width \(B\) and left roof height \(L\) write
\(g(v)=L+\mu v\), \(\bar L=g(B)\), and
\(M=\lfloor\bar L\rfloor+1\). Let \(0<\alpha<\pi/2\),
\(c=\cos\alpha,\ s=\sin\alpha,\ \tau=s/c,\ \lambda=1/c,\ q=1-c\).
Assume \(\mu\ge0,\ Mc+s\le L,\ B-M\tau\ge \lambda\). Set
\begin{gather}
 I=\lfloor(B-M\tau)/\lambda\rfloor,\qquad \xi_i=M\tau+i\lambda,\qquad
 J_i=\left\lfloor\frac{g(i\lambda)-Mc-s}{q}\right\rfloor ,
 \label{eq:chain-columns}\\
 R=\lfloor L\rfloor,\qquad
 J=\max\{J_{I-1},\lfloor g(\xi_I-\bar L\tau)\rfloor\},\qquad
 p(j)=\#\{i<I:J_i\le j\}. \notag
\end{gather}
The \(i\)-th column contains \(M-J_i\) unit squares. Its bottom vertex
is \((\xi_i-J_i\tau,J_i)\), the width vector is \((c,s)\), and the
successive stacking vector is \((-s,c)\). In addition, the following
intervals each support a full rectangle over \(j\le Z\le j+1\).
\begin{equation}\label{eq:chain-intervals}
 [0,(M-j-1)\tau]\quad(0\le j<R),\qquad
 [\xi_{p(j)}-j\tau,B]\quad(0\le j<J).
\end{equation}
The interiors of these rectangles and of the tilted units are pairwise
disjoint. For \(j<J_0\), the entire width supports a horizontal row.
\end{lemma}
\begin{proof}
The \(J_i\) are nondecreasing. They lie in \([0,M)\) since
\(Mc+s\le L\) and \(g(i\lambda)\le\bar L<M\). In column \(i\) the
minimum abscissa is \(i\lambda+(M-J_i)(\tau-s)\ge i\lambda\), the
maximum is at most \(\xi_i+c\le\xi_{i+1}\le B\), and the maximum
ordinate is \(Mc+s+qJ_i\le g(i\lambda)\). The affine coordinate
\(v+\tau Z\) increases by \(\lambda\) along \((c,s)\) and is constant
along \((-s,c)\). Hence the columns have disjoint interiors in
successive slabs \([\xi_i,\xi_{i+1}]\) of that coordinate.

The left rectangle ends at slab coordinate at most \(\xi_0\), and
\(j+1\le L\) puts it under the roof. The right rectangle starts
at slab coordinate at least \(\xi_{p(j)}\). Every column \(i\ge p(j)\)
starts at height \(J_i\ge j+1\). To check its roof, put
\(v_j=\xi_{p(j)}-j\tau\). Both \(R,J<M\), by the definitions and
\(\xi_I\le B,\ \xi_I-\bar L\tau\le B\). If \(p(j)<I\), then
\[
 j+1\le J_{p(j)}\le Mc+s+qJ_{p(j)}
       \le g(p(j)\lambda)\le g(v_j).
\]
If \(p(j)=I\), then \(j\ge J_{I-1}\). The other term in the maximum
defining \(J\) gives \(j+1\le g(\xi_I-\bar L\tau)\le g(v_j)\),
since \(j<\lfloor\bar L\rfloor+1\) and hence \(j\le\bar L\).
The gap between the left and right intervals is
\(p(j)\lambda+\tau>0\). For the whole-width assertion use
\(j+1\le J_0\le Mc+s+qJ_0\le L\) and the fact that all tilted columns
start at or above \(J_0\).
\end{proof}

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[scale=0.42,>={Stealth[length=1.8mm]}]
 \input{fig-cap-data}
 \draw[<->] (0,-0.9)--(\capB,-0.9) node[midway,below] {\(B\)};
 \draw[<->] (-0.9,0)--(-0.9,\capL) node[midway,left] {\(L\)};
 \draw[<->] (\capB+0.9,0)--(\capB+0.9,\capLbar) node[midway,right] {\(\bar L\)};
 \node[font=\small,fill=white,inner sep=1.5pt] at (3.6,3.5) {left intervals};
 \node[font=\small,fill=white,inner sep=1.5pt] at (21.5,3.5) {right intervals};
 \node[font=\small,fill=white,inner sep=1.5pt] at (14.2,15.6) {tilted columns};
 \node[font=\small,above] at (15,20.5) {roof \(Z=L+\mu v\)};
\end{tikzpicture}
\caption{A cap as in Lemma~\ref{lem:cut-cap}, drawn from the formulas
with \(L=20\), \(B=30\), \(\mu=1/50\) and \(\tan(\alpha/2)=1/4\), so that
\(M=21\) and there are \(I=16\) columns. Dark squares are the tilted
units; light rectangles are the reserved horizontal intervals
\eqref{eq:chain-intervals}, one pair per unit level. The tilt is
exaggerated: in the construction \(\alpha\) is of order \(1/n\).}
\label{fig:cap}
\end{figure}

The top of a column can be adjusted in steps of \(q=1-\cos\alpha\) by
changing its base level \(J_i\), so the columns follow the roof almost
exactly. The rounding loss is transferred to the horizontal intervals.
The next lemma measures the area before those intervals are rounded
down to whole units.

\begin{lemma}[Area before the horizontal rows are rounded]\label{lem:ideal-cap}
In one cap of width \(B\) and left roof height \(L\), let
\(\mathcal U\) be the number of inclined units plus the areas of the two
families of reserved horizontal rectangles. Suppose that, for a real
number \(n\ge64\),
\[
 B\le n^2+2,\qquad M\le35n^2,\qquad
 0\le\mu n^2\le3,\qquad 0<\tau n\le 11/10 .
\]
Then \(0\le B L+\mu B^2/2-\mathcal U\le500n\).
\end{lemma}
\begin{proof}
Recall that \(\xi_0=M\tau\). Put \(P=B-\xi_0\) and \(\rho=P-I\lambda\);
thus \(0\le\rho<\lambda\) and \(\xi_I=B-\rho\). Summing the right
intervals uses \(\sum_{j<J}p(j)=\sum_{i<I}(J-J_i)\), since each column
with first level \(J_i\) is counted at the levels \(J_i,\ldots,J-1\).
Using the left intervals and the \(M-J_i\) inclined units gives
\[
 \mathcal U=IM+J\rho+\frac{\tau J(J-1)}2
       +(\lambda-1)\sum_{i<I}J_i
       +\tau\left(R(M-1)-\frac{R(R-1)}2\right).
\]
The reserved rectangles and the inclined units have disjoint
interiors in the cap, which proves the first inequality.
Replacing each \(J_i\) by its lower bound
\((L-Mc-s+\mu i\lambda)/q-1\) in this last display gives a lower bound
\(\mathcal U_-\), since \(\lambda\ge1\). The sum of these lower bounds
over \(i<I\) is \([I(L-Mc-s)+\mu \lambda I(I-1)/2]/q-I\).
Substituting \(I\lambda=P-\rho\), \(\lambda q=\lambda-1\) and
\(c^2+s^2=1\) and collecting terms gives the following upper bound for
the loss:
\begin{align}
 BL+\tfrac12\mu B^2-\mathcal U_-
  &=P(s+q)+\mu\mathcal B+\rho(L-s-J-q)+\tau\mathcal T ,
        \label{eq:ideal-debit}\\
 \mathcal B
  &=P\xi_0+P\rho+P\lambda/2+\xi_0^2/2-\rho^2/2-\rho \lambda/2,\notag\\
 \mathcal T
  &=(R-J)(R+J)/2+(R+J)/2+(L-R)M .\notag
\end{align}
Here \(q=1-c\le s\le\tau\), \(\lambda=\sqrt{1+\tau^2}\le2\),
\(\xi_0\le40n\) and \(\mu P\le 3(1+2/n^2)\le4\).
With \(\bar L=L+\mu B\), the second cutoff in the definition of
\(J\) gives
\[
 J\ge \bar L-\mu(\rho+\bar L\tau)-1\ge L-3 .
\]
Indeed \(\bar L<M\) and
\(\mu(\rho+\bar L\tau)\le3(2+40n)/n^2\le2\).
Also \(0\le J,R\le M\) and \(0\le L-R<1\). The four contributions in
\eqref{eq:ideal-debit} now have the respective bounds
\[
  3n,\qquad 160n+12+2400\le200n,\qquad 6,\qquad 193n .
\]
For the first, use \(P(s+q)\le 2(n^2+2)\,11/(10n)\). For the second,
drop the negative terms, use \(\mu P\xi_0\le160n\),
\(\mu P(\rho+\lambda/2)\le12\), and
\(\mu \xi_0^2/2\le(3/n^2)(40n)^2/2\).
For the third, \(L-J\le3\) and \(\rho\le2\).
For the fourth, \(R-J\le3\) and \(R+J\le2M\), so
\(\mathcal T\le5M\) and \(5M\tau\le(5\cdot35\cdot 11/10)n\).
Their sum is at most \(500n\).
\end{proof}

The parameter \(n\) of the lemma is real so that it can be applied to
a restarted chain, whose roof can be higher. The bound \(550n\) holds
with \(B\le n^2+2,\ M\le40n^2,\ \mu n^2\le5/2,\) and
\(\tau n\le101/100\): apply Lemma~\ref{lem:ideal-cap} with
\(13n/12\) in place of \(n\), for which \(35(13n/12)^2\ge40n^2\),
\(\mu(13n/12)^2<3\), \(\tau\cdot13n/12<11/10\), and
\(500\cdot13n/12\le550n\).

\subsection{A chain of caps: cuts, angles and joined rows}\label{sec:chain}

\paragraph{The cuts and angles.}
Write \(b=n^2\), where \(n\ge64\) is integral, and use
\(\mu=2/(b-1/b)\). Thus the pitch \(P_0=2/\mu=b-1/b\) and
\(2\le\mu b\le5/2\). For a chain of width \(w\) and starting roof
height \(L\) put
\[
 m_0=\lfloor L\rfloor+3,\quad U_r=(m_0+2r-L)/\mu,\quad
 T=\max\{0,\lfloor(w-U_0)/P_0\rfloor\}.
\]
For \(T>0\) the \(T\) central caps occupy \([X_r,X_{r+1}]\),
\(0\le r<T\), with \(T+1\) cuts and integer heights
\(M_r=m_0+2r+2\). The first cut \(X_0\) is \(U_0-3/2\) rounded
\emph{up} to the mesh \(b^{-4}\mathbb Z\). At any step put
\(L_r=L+\mu X_r\), the left roof height of cap \(r\), and write
\(c_r,s_r,\tau_r,\lambda_r,q_r\) for the five angular quantities of
Lemma~\ref{lem:cut-cap} in cap \(r\). Set
\[
 t_0=\frac1{2n},\quad t_r=\tan(\alpha_r/2),\qquad
 \kappa_r=q_r^2/\mu,\qquad a_r=(L_r-M_rc_r-s_r)/q_r .
\]
Choose \(t_{r+1}\) as the largest nonnegative multiple of \(b^{-3}\)
for which \(2t/(1-t^2)\le\tau_r-\kappa_r\), with \(t<1\).
To choose the next cut, first take the unique \(X^*_{r+1}\) in
\([U_{r+1}-2,U_{r+1}-1)\) satisfying
\begin{equation}\label{eq:chain-congruence}
 (X^*_{r+1}-X_r)-M_r\tau_r+(M_{r+1}-1)\tau_{r+1}
              -(1-a_r)\kappa_r \equiv \lambda_r-1 \pmod 1 .
\end{equation}
Then round \(X^*_{r+1}\) up to \(X_{r+1}\in b^{-4}\mathbb Z\), and write
\(\chi_r=X_{r+1}-X^*_{r+1}\in[0,b^{-4})\).
The coefficient of the unknown \(X^*_{r+1}\) is one. Every other term
is fixed at this step, including \(M_{r+1}\), so the interval of length
one determines \(X^*_{r+1}\) even at an integral phase. This rule also
selects the last cut using the next, unused angle.

\begin{lemma}[Finite bounds for the schedule]\label{lem:chain-schedule}
Assume \(32b\le L\le35b\) and \(0\le w\le b(1+n/2)+2\).
There are at most \(n\) caps. At each cut
\[
 U_r-2\le X_r<U_r-1+b^{-4},\qquad
 \mu/2\le m_0+2r-L_r\le2\mu .
\]
Every cap has \(b-2\le B_r=X_{r+1}-X_r\le b+2\),
\(M_r=\lfloor L_r+\mu B_r\rfloor+1\), and admits the units
and rectangles of Lemma~\ref{lem:cut-cap}. The rounded angular
parameters obey
\begin{align}
 .86\le n\tau_r\le1.01,\qquad
 .30\le bq_r\le .511,\qquad 0\le b(\lambda_r-1)\le .6,
 \label{eq:rounded-tilts}\\
 \tau_r-\tau_{r+1}=\kappa_r+e_r,\qquad 0\le e_r\le3/b^3.
 \notag
\end{align}
\end{lemma}
\begin{proof}
The pitch and \(P_0<U_0\le3/\mu\) give \(T\le n\) because
\(w\le b+bn/2+2<(n+1)P_0\) for \(n\ge64\).
If \(T=0\), then \(w<U_0+P_0\le 5/\mu<3b\).
Otherwise \(U_T\le w<U_T+P_0\). Rounding changes each cut by
less than \(b^{-4}\), proving the cut and roof bounds. Both end
remainders have width at most \(3b\). Subtracting successive cut bounds
gives the limits on \(B_r\). The right roof is strictly below \(M_r\)
and at most \(2\mu<1\) below it.

The initial tangent is \(\tau_0=4n/(4b-1)\). At a step with
\(.86\le n\tau_r\le1.01\), the identity
\(q_r=\tau_r^2/[\lambda_r(\lambda_r+1)]\) gives
\(\kappa_rb\le1.01^4/8<.131\). The target \(\tau_r-\kappa_r\) is
positive. The derivative of \(2t/(1-t^2)\) is less than \(3\) on
\([0,1/16]\), so downward rounding of its inverse gives
\(0\le e_r\le3/b^3\). The total decrement per step is at most
\(.14/b\). Induction through \(n\) steps gives
\(n\tau_r\ge1-.14r/n\ge .86\), and the upper bound follows by
monotonicity. Since \(1\le \lambda_r\le 9/8\), the identity for \(q_r\)
and \(\lambda_r q_r=\lambda_r-1\) give \eqref{eq:rounded-tilts}.
Here \(bq_r\ge .86^2/[(9/8)(17/8)]>.30\).
The integer heights satisfy \(32b\le M_r\le36b\), using
\(M_r\le\lfloor L\rfloor+3+2T\). Thus \(M_rq_r\ge9.6\),
whereas \(M_r-L_r+s_r\le2+2\mu+1.01/n<3\). This gives
\(M_rc_r+s_r\le L_r\). Also \(M_r\tau_r+\lambda_r
\le36.36n+9/8\le b-2\). These are exactly the fit conditions.
\end{proof}

\paragraph{Which intervals can be joined.}
For cap \(r\) write, in its own notation,
\[
   \jlo r=J_0,\qquad \jhi r=\min(R,J,J_{I-1}) .
\]
The inequality \(J_0\le R\) follows from the last line of
Lemma~\ref{lem:cut-cap}, and \(J_0\le J_{I-1}\le J\), so
\(\jlo r\le \jhi r\). All caps use the same vertical origin and the
same integer levels \(j\). On the level \(j\le Z\le j+1\), cap \(r\) is
\begin{itemize}
\item \emph{free} if \(j<\jlo r\): its whole width is available;
\item \emph{active} if \(\jlo r\le j<\jhi r\): its two intervals in
\eqref{eq:chain-intervals} are available;
\item \emph{high} if \(j\ge \jhi r\): the available intervals in
\eqref{eq:chain-intervals} are retained, and both cut lines of the cap
are kept as barriers on that level.
\end{itemize}
The two outer cuts \(X_0\) and \(X_T\) of the chain are barriers on
every level. Between the barriers, join abutting intervals and place
\(\lfloor\ell\rfloor\) axis-parallel units from the left endpoint of
each span of length \(\ell\). Every point of the resulting rectangle
over \([j,j+1]\) belongs to a rectangle of Lemma~\ref{lem:cut-cap}.
In particular a square crossing a cut is contained through its full
height.

\begin{lemma}[Loss at an active cut]\label{lem:active-cut}
If caps \(r,r+1\) are active on the same level, the unfilled length in
the span across their common cut is at most \(1/b\).
\end{lemma}
\begin{proof}
Write \(p=p(j)\) in cap \(r\). By monotonicity of the \(J_i\) and
\(\jlo r\le j<J_{I-1}\), we have \(0<p<I\). The right interval of \(r\)
joins the left one of \(r+1\). The positive gap inside each cap
isolates this span. Its length is
\[
 B_r-M_r\tau_r+(M_{r+1}-1)\tau_{r+1}
           +j(\tau_r-\tau_{r+1})-p\lambda_r.
\]
The condition \(J_i\le j\) is equivalent to the strict inequality
\(a_r+\mu i\lambda_r/q_r<j+1\). Thus \(p=\lceil z\rceil\), where
\(z=(j+1-a_r)q_r/(\mu \lambda_r)\). Write
\(\gamma=\lceil z\rceil-z\in[0,1)\).
From \(\lambda_rq_r=\lambda_r-1\) we obtain
\(
 p\lambda_r=p+(j+1-a_r)\kappa_r+\gamma(\lambda_r-1).
\)
Substitution into \eqref{eq:chain-congruence} leaves, modulo one,
\[
 (1-\gamma)(\lambda_r-1)+j e_r+\chi_r.
\]
Every term is nonnegative, including at \(\gamma=0\).
Using \(j<M_r\le36b,\ e_r\le3/b^3\), and \(\chi_r<b^{-4}\),
the expression multiplied by \(b\) is at most
\(.6+108/b+b^{-3}<1\). It therefore equals the actual fractional part.
\end{proof}

The point of the congruence \eqref{eq:chain-congruence} is that the
dependence on the level \(j\) cancels: the decrement
\(\tau_r-\tau_{r+1}\approx\kappa_r\) of the tilt from one cap to the
next compensates the drift of the column count \(p(j)\). One choice of
the cut therefore synchronizes all active levels at once.

\paragraph{The row in Figure~\ref{fig:joined-row}.}
Take \(K=64^4,\ \delta=1/64\) and the lower end of the right band.
Here \(b=4096\), the roof is \(131072+(8192/16777215)X\), and the
figure shows a neighbourhood of the cut between caps \(0\) and \(1\)
on the level \(j=114557\). The rounded physical cuts give
\[
 X_0=\frac{50319357}{8192},\qquad
 B_0=X_1-X_0=\frac{1153059038320179465}{2^{48}} .
\]
The column heights \(M_0,M_1\) are \(131077,131079\), and the
half-angle tangents are \(t_0=1/128,\ t_1=535822655/2^{36}\).
In cap \(0\) the first two column bases are at heights
\(114557\) and \(114562\), so just its first column has started on
this level. The active ranges \([\jlo r,\jhi r)\) of the two caps are
\([114557,122747)\) and \([114497,122731)\), respectively. Thus the
interval to the left of the cut is the right interval of cap \(0\),
and the one to the right is the left interval of cap \(1\).
Their lengths are
\[
 \ell_-=B_0-\frac{16520\cdot256+16385}{16383},
 \qquad
 \ell_+=16521\,\frac{2t_1}{1-t_1^2}.
\]
Indeed, \(\tau_0=256/16383\), \(\lambda_0=16385/16383\),
and the interval endpoints are
\(X_0+(M_0-j)\tau_0+\lambda_0\), \(X_1\), and
\(X_1+(M_1-1-j)\tau_1\). Integer division gives
\[
\begin{split}
 \lfloor10^9(\ell_- -3837)\rfloor&=347740165,\\
 \lfloor10^9(\ell_+ -257)\rfloor&=652261970,\\
 \lfloor10^9(\ell_-+\ell_+ -4095)\rfloor&=2135 .
\end{split}
\]
The joined interval therefore holds \(4095\) entire units, with a
remainder between \(0.000002135\) and \(0.000002136\).
Counting from zero at the left endpoint, unit \(3837\) crosses
the cut. Its address in the coordinate generator is
\texttt{right lower axis 114557 1 3837}.

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=.88\linewidth]{joined-row.pdf}
  \caption{A detail of the level \(114557\) at \(x=64^4-1/64\).
  The two intervals hold \(3837+257=4094\) squares when each is
  rounded separately. Their remainders sum to approximately
  \(1.000002136\). The dashed line marks the common cut, and the
  hatched unit crosses it.}
  \label{fig:joined-row}
\end{figure}

\begin{lemma}[One complete chain]\label{lem:joined-chain}
Let \(b=n^2,\ n\ge64,\ \mu=2/(b-1/b)\).
For \(32b\le L\le32b+2\) and \(0\le w\le b(1+n/2)+2\), the preceding
construction fills the end with waste at most \(2137b\).
A restarted chain of width \(w\le n^3/2\) at roof height
\(32b\le L\le35b\) has waste at most \(2416b\).
\end{lemma}
\begin{proof}
For \(T>0\) set \(j_{\max}=M_{T-1}=\lfloor L\rfloor+3+2T\), an integer
exclusive upper limit on the levels. On a fixed level every high
cap loses less than two units to flooring. Removing the high caps
leaves at most one more consecutive run than the number removed.
Each run has at most two exterior spans. Between two consecutive
active caps in a run there is either one adjacent active cut or a
nonempty run of free caps. Charge the latter span to the first
active-to-free transition after its left cap. These charged edges
are distinct on the level. A run consisting entirely of free caps is
one exterior span. At a fixed edge, a transition can occur on at most
\(|\jlo{r+1}-\jlo r|\) levels. Summing yields the following upper bound
for the total flooring loss relative to the area reserved on the
levels.
\begin{equation}\label{eq:joined-row-loss}
 2j_{\max}+4\sum_{r<T}(j_{\max}-\jhi r)
   +\sum_{r+1<T}|\jlo{r+1}-\jlo r|+Tj_{\max}/b .
\end{equation}
On a level where a cap is free, its whole width replaces its two
intervals, which only increases the reserved area. The inclined
unit counts are the same before and after the joins.

We give the finite bounds used in \eqref{eq:joined-row-loss}. In the
first case \(M_r\le j_{\max}\le34b\). Consider cap \(r\), with its
quantities \(I,J_k,R,J\) of Lemma~\ref{lem:cut-cap}. For \(k=I-1\),
\(B_r-k\lambda_r=M_r\tau_r+\rho+\lambda_r\), where
\(0\le\rho<\lambda_r\).
Thus \(2+B_r-k\lambda_r\le34.34n+2+2(9/8)\le35n\).
The right roof is within \(2\mu\) of \(M_r\), so
\[
 (M_r-L_r-\mu k\lambda_r+s_r)n\le35\mu n^2+1.01<107 .
\]
Writing \(J_k=\lfloor M_r-(M_r-L_r-\mu k\lambda_r+s_r)/q_r\rfloor\) gives
\(M_r-J_k\le1+107n/.30\le361n\).
Also \(R\ge L_r-1\ge M_r-3-2\mu\), \(J\ge J_k\), and
\(j_{\max}-M_r\le2n\). Hence \(j_{\max}-\jhi r\le364n\).

For the lower thresholds put \(\eta_r=M_r-L_r+s_r\). Then
\(0\le \eta_r\le3,\quad \jlo r=\lfloor M_r-\eta_r/q_r\rfloor\), and
\[
 |\eta_{r+1}-\eta_r|\le3\mu/2+1.01/n .
\]
To estimate the change of \(1/q_r\), use
\[
 |q_r-q_{r+1}|=
 \frac{|\tau_r-\tau_{r+1}|(\tau_r+\tau_{r+1})}
 {\lambda_r\lambda_{r+1}(\lambda_r+\lambda_{r+1})}\le \frac{.15}{n^3}.
\]
Since \(q_r,q_{r+1}\ge.30/b\), the reciprocal difference is at most
\(2n\). The change in \(M_r\) is two and flooring adds at most one,
giving
\[
 |\jlo{r+1}-\jlo r|
 \le 3+(3\mu/2+1.01/n)(10b/3)+6n
 \le 18+(101/30+6)n\le10n .
\]
Now \(2j_{\max}\le68b,\ Tj_{\max}/b\le34n\le b\).
Formula~\eqref{eq:joined-row-loss} costs at most
\((69+4\cdot364+10)b=1535b\). Lemma~\ref{lem:ideal-cap} costs
at most \(500nT\le500b\) before that rounding.

For a terminal interval \([l,l+\omega]\) place
\(\lfloor L+\mu(l+i)\rfloor\) horizontal squares in each column
\([l+i,l+i+1]\), \(0\le i<\lfloor \omega\rfloor\). These stacks fit
under the increasing roof and include at least the
\(\lfloor \omega\rfloor\lfloor L+\mu l\rfloor\) units of a rectangle.
Thus their loss is at most
\(\omega+(L+\mu l)+\mu \omega^2/2\).
Here \(\omega\le3b\), and over the whole end
\(L+\mu w\le32b+2+3(1+n/2+2/b)\le34b\).
The two terminals consequently cost at most \(51b\) each.
The total is \((500+1535+2\cdot51)b=2137b\). If \(T=0\), a single
terminal covers the entire width, with the same \(51b\) bound.

For the restarted case \(M_r\le j_{\max}\le36b\), \(\mu b\le5/2\),
and \(2+B_r-k\lambda_r\le36.36n+2+2(9/8)\le37n\). The corresponding
numerator is at most \(37\cdot(5/2)+1.01<94\) after multiplication
by \(n\). Thus \(M_r-J_k\le1+94n/.30\le391n\),
\(j_{\max}-\jhi r\le393n\).
The lower-threshold calculation still gives
\(|\jlo{r+1}-\jlo r|\le11n\).
Even allowing \(j_{\max}\le40b\) and \(4/b\) at each active cut, the
exterior term costs at most \(80b\) and the active cuts at most
\(160n\le3b\). Formula~\eqref{eq:joined-row-loss}, with this allowance,
costs at most \((83+4\cdot393+11)b\).
Each terminal starts at height at most \(35b+(5/4)n\) and costs at
most \(100b\). Using the \(550n\) estimate following
Lemma~\ref{lem:ideal-cap} gives
\[
 (550+83+4\cdot393+11+2\cdot100)b=2416b .
\]
\end{proof}

\subsection{Summing the end losses in the prescribed square}\label{sec:construct-rate}

\begin{proposition}[Uniform bound below an integer]\label{prop:construct-rate}
For every sufficiently large integer \(K\) and every \(0\le\delta<1\)
there is a packing \(\mathcal P\) in the square of side \(x=K-\delta\) with
\begin{equation}\label{eq:constructive-rate}
 W(x)\le W_{\mathcal P}\le C\max\{\sqrt K,K^{3/5}\delta^{2/5}\}
\end{equation}
for an absolute \(C\). One may take \(C=270\,624\) if \(K\ge64^5\), and
also if \(K\ge64^4\) and \(64^5\delta\le K\).
In particular \(W(x)=O(x^{3/5})\) uniformly in \(x\ge1\).
\end{proposition}
\begin{proof}
An integer side is tiled by its grid. For \(\delta>0\), the bands
cost \(O(K/b)\). Each end costs \(O(b)\) per chain, and a chain spans
up to \(b^{3/2}/2\) of its width \(w=O(b+\delta b^2)\).
Thus the end cost has order at most \(b+\delta b^{3/2}\).
Both terms are at most \(K/b\) when \(b^2\le K\) and
\(\delta b^{5/2}\le K\). Choose the largest square \(b=n^2\)
under these two constraints by taking
\[
 t=\min\{K^{1/4},(K/\delta)^{1/5}\},\qquad n=\lfloor t\rfloor,\quad b=n^2.
\]
For \(K\ge64^5\) one has \(n\ge64\); the same holds as soon as
\(K\ge64^4\) and \(64^5\delta\le K\). By construction \(b^2\le K\),
\(\delta n^5\le K\), and \(b\ge t^2/4\).
Create the bands of Lemma~\ref{lem:band-body}. In each end of width
\(w\), start a new chain at each multiple of \(n^3/2\) strictly less
than \(w\). A chain starting at the abscissa \(X_\star\) uses the actual
left roof \(L+\mu X_\star\) and the remaining width truncated at
\(n^3/2\). Each chain lies in its own vertical slab of the end; the
last slab may have fractional width. The original left height \(L\) is
at most \(32b+2\) and \(\sth\le 2/b,\ \mu\le3/b\). Since
\(w\le m\le b+\delta(b^2+1)/2+1\), the full roof is below \(35b\).
Lemma~\ref{lem:joined-chain} thus bounds the loss in each restarted
chain by \(2416b\). The end has at most \(1+2w/n^3\) chains. Adding
all four ends gives a loss at most \(4(2416b+4832w/n)\).

The outer strip costs at most \(4K/(b^2+1)\); the row bodies cost at
most \((S+G)\sth\le 4K/b\). Also \(b\le K/b\), and
\[
 \frac{w}{n}\le \frac b n+\frac{\delta b^2}{2n}
      +\frac{1+\delta/2}{n}
 \le 3\frac K b .
\]
Here \(\delta b^2/n=\delta n^3\le K/b\) by the choice of scale.
Consequently the total loss is at most
\[
 (8+4\cdot2416+12\cdot4832)\frac Kb
   =67\,656\frac Kb
   \le270\,624\max\{\sqrt K,K^{3/5}\delta^{2/5}\},
\]
because \(K/b\le4K/t^2\) and
\(K/t^2=\max\{\sqrt K,K^{3/5}\delta^{2/5}\}\). This proves
\eqref{eq:constructive-rate}. The last assertion follows since
\(K\le x+1\) and \(\delta<1\); for bounded \(x\) the empty packing
suffices.
\end{proof}

\begin{remark}[The cost of a wide end]\label{rem:fang}
For a trapezoid of length \(w\) whose roof rises by \(\varrho\ge1\)
over that length, with slope at most one, Fang announces the lower
bound \(7\cdot10^{-6}\sqrt{w\varrho}\) for the waste of any packing
inside it, uniformly in the height \cite{Fang}. For an end of width
\(w\) and slope \(\mu\approx2/b\) one has \(\varrho=\mu w\), and the
bound is of order \(w/n\). The restarted chains above lose at most
\(2416b+4832\,w/n\) in such an end, which is of the same order when
\(w\ge n^3/2\). For narrower ends the term \(2416b\) dominates, and
Section~\ref{sec:shallow} shows that it can be improved. The
bound \eqref{eq:constructive-rate} does not depend on this
announcement: by Theorem~\ref{thm:profile}(b) it has the right order for
\(K^{-1/4}\le\delta\le1/2\).
\end{remark}

\begin{corollary}[One chain at each end]\label{cor:8560}
If \(K\ge64^4\) and \(0\le\delta\le K^{-1/4}\), the single-chain
packing satisfies \(W_{\mathcal P}(K-\delta)\le8560\sqrt{K-\delta}\).
\end{corollary}
\begin{proof}
Take \(n=\lfloor K^{1/4}\rfloor,\ b=n^2\). Then
\(\delta\le1/n,\ b^2\le K<(n+1)^4\le2b^2\), and
\[
 w\le b+(b^2+1)/(2n)+1\le b(1+n/2)+2 .
\]
Use one chain across each entire end. The initial roof lies
in \([32b,32b+2]\), so the first part of Lemma~\ref{lem:joined-chain}
gives the sharper \(2137b\) loss per end. The exterior trim costs
at most \(4K/(b^2+1)<8\), and the body strips cost at most
\(4K/b\le8b\), hence also at most \(9b\). Adding the four ends,
\[
 W_{\mathcal P}\le8+9b+4\cdot2137b
      \le8558b\le8558\sqrt K\le8560\sqrt{x}.
\]
Here \(b\ge8\), and \(\sqrt{K/(K-1)}\le10001/10000\).
The integer case again uses its exact grid.
\end{proof}

At \(x=64^4-1/64\), for example, the row length is \(m=135169\).
The core contributes \(276957728350209\) squares. The right and top
row bodies contribute \(2232316575676\) and \(2214045917115\).
The two lower ends contribute \(17720883974\) each, and the
right and top upper ends contribute \(17720886020\) and
\(17720890310\). These are the integer-component and column sums of
Lemma~\ref{lem:joined-chain} at the two true upper heights.
Their sum is \(281474974387278\); the waste is \(1799090+1/4096\),
about \(439\sqrt x\). These numbers are the output of the program
described in Section~\ref{sec:packing-commands}, and we recomputed them
independently from the formulas of this section. The example shows the
count, not the gain: here \(n=64\) and the ends have width \(w=33b\)
only, so the chains do not yet pay. Columns of axis-parallel units
alone would lose about \(48b\) in each end, where the chain loses about
\(109b\); the cost of such columns grows like \(w/2\), whereas that of a
chain stays below \(2137b\) up to \(w=b(1+n/2)\). At \(1\le K<64^4\) the
floor grid already gives \(W_{\mathcal P}\le2x\le8192\sqrt{x}\).

\subsection{Shallower ends and the strict square-root threshold}\label{sec:shallow}

The floor loss from an axis grid in a terminal of width \(\omega\)
can be of order \(\omega\). To reduce the depth of an end from \(b\) to
order \(w^{2/3}\), we put an independent tilted cap in each terminal
wider than the new depth. The angles and cut positions in the interior
of the end must change with that depth as well.

\begin{lemma}[Shallow end]\label{lem:shallow-end}
Write \(H=k^2\) with \(k\) an integer. Suppose \(k\ge2048\),
\(H\le32b\), \(64w\le k^3\), \(b\) is an integer, and
\(\mu=2/(b-1/b)\). For every \(32H\le L\le32H+2\) the end
\[
 0\le X\le w,\qquad 0\le Z\le L+\mu X
\]
admits a packing of waste at most \(49\,288H\). If \(b\ge1024H\),
the same construction leaves at most \(254H\).
\end{lemma}
\begin{proof}
The assumptions imply \(b\ge64k\), \(2\le\mu b\le3\), and
\(\mu H\le96\). As in Section~\ref{sec:chain} put
\(m_0=\lfloor L\rfloor+3\), \(U_r=(m_0+2r-L)/\mu\), and let
\[
  T=\max\!\left(0,\left\lfloor
            \frac{w-U_0}{b-1/b}\right\rfloor\right).
\]
If \(T>0\), use \(T\) central caps between cuts \(X_0,\ldots,X_T\).
The windows have spacing \(U_{r+1}-U_r=b-1/b\).
Since \(b-1/b\ge b/2\), \(Tb\le2w\le k^3/32\), and \(T\le k\)
because \(b\ge H/32\). Put \(M_r=m_0+2r+2\) for \(0\le r\le T\).
For \(r<T\) this is the roof target of central cap \(r\);
the final height \(M_T\) and angle \(t_T\) specify the last cut.
In the formulas below the angular parameters of cap \(r\) are
\(c_r,s_r\) (cosine and sine), \(\tau_r=s_r/c_r\),
\(\lambda_r=1/c_r\), and \(q_r=1-c_r\).

Start with half-angle tangent \(t_0=1/(2k)\).
Given \(t_r\), set \(\kappa_r=q_r^2/\mu\) and choose the largest
nonnegative multiple \(t_{r+1}\) of \(b^{-4}\) satisfying
\(2t_{r+1}/(1-t_{r+1}^2)\le\tau_r-\kappa_r\) with
\(t_{r+1}\le t_r\). The resulting slopes obey
\begin{equation}\label{eq:shallow-angle}
 .99\le k\tau_r\le1.01,\quad .4\le Hq_r\le.511,\quad
 0\le e_r:=\tau_r-\kappa_r-\tau_{r+1}\le3b^{-4}.
\end{equation}
Indeed \(k\tau_0=4H/(4H-1)\).
For a slope in the stated interval,
\(q=\tau^2/[\lambda(\lambda+1)]\) and \(1\le \lambda\le9/8\) give the
bounds on \(q\). In a nonempty chain \(b\le k^3/32\), so
\(\kappa_r\le .511^2b/(2k^4)<\tau_r\). The derivative of
\(2t/(1-t^2)\) is at most three on \([0,1/16]\). Hence rounding
down the inverse half-angle produces the stated \(e_r\).
The step \(\kappa_r+e_r\le b/(5k^4)\); the sum of all \(T\)
steps is at most \(1/(160k)\), closing the induction.

Round \(X_0=U_0-3/2\) upwards to the \(b^{-4}\) grid. At the left
edge of cap \(r\) write \(L_r=L+\mu X_r\) and
\(a_r=(L_r-M_rc_r-s_r)/q_r\). Choose
\(X^*_{r+1}\in[U_{r+1}-2,U_{r+1}-1)\) by the congruence
\eqref{eq:chain-congruence}, with the present angles, and round it
upwards to the same grid to obtain \(X_{r+1}\); write
\(\chi_r=X_{r+1}-X^*_{r+1}\).
Thus \(U_r-2\le X_r\le U_r-1+b^{-4}\), \(0\le \chi_r<b^{-4}\), and
\(b-2\le B_r:=X_{r+1}-X_r\le b+2\). The first and last unused
widths are at most \(3b\), by the bound \(U_0\le3/\mu\) and the
spacing of consecutive windows. If \(T=0\), the same estimate on
\(U_0+(b-1/b)\) bounds \(w\) by \(3b\); regard the whole end as
one terminal.

Each central cap uses \(M_r=\lfloor L_r+\mu B_r\rfloor+1\);
this follows from the window for \(X_{r+1}\), including an integral
raw cut. We have \(32H\le L_r\le33H\) from
\(\mu w\le 96k/64\), and
\(2+\mu/2\le M_r-L_r\le2+2\mu\).
In particular \(M_rq_r\ge32H(.4/H)>M_r-L_r+s_r\),
so \(M_rc_r+s_r\le L_r\). Furthermore \(M_r\tau_r\le35k\),
giving at least one full column since \(B_r\ge b-2\ge64k-2\).
The cap placements of Lemma~\ref{lem:cut-cap} therefore fit.

Here is the area estimate before individual row lengths are floored.
In a cap of width \(B\) with roof \(g(v)=L+\mu v\), use
\(M,\lambda,q,s,\tau\) for its parameters and the quantities
\(\bar L,I,\xi_i,J_i,R,J,p(j)\) of Lemma~\ref{lem:cut-cap}.
As in Lemma~\ref{lem:ideal-cap}, let \(\mathcal U\) count the tilted
squares plus the two sums of real lengths
in \eqref{eq:chain-intervals}. This lower area credit also applies
when a full-width row below \(J_0\) replaces the two fragments.
Under \(M\le36H,\ \tau k\le1.1,\ \mu B\le10,\ \mu H\le96\),
\begin{equation}\label{eq:shallow-cap-credit}
    BL+\mu B^2/2-\mathcal U\le1000(B/k+k).
\end{equation}
To see this, use the finite-sum identity \eqref{eq:ideal-debit},
whose derivation uses only the cap placement and the floor of its
column bases. As there, \(\xi_0=M\tau\), \(P=B-\xi_0\) and
\(\rho=P-I\lambda\).
We have \(\lambda\le2,\ \xi_0\le40k,\ 0\le\rho<\lambda,\ \mu P\le10\).
The first term \(P(s+q)\) is at most \(3B/k\).
The three positive parts of the slope term obey
\(\mu P\xi_0\le400k\), \(\mu P(\rho+\lambda/2)\le30\),
and \(\mu \xi_0^2/2\le76800\); their sum is at most \(440k\)
for \(k\ge2048\). The east cutoff satisfies
\(\bar L-J\le1+\mu(\rho+\bar L\tau)\le3\), since
\(\bar L<M\) and \(\mu(2+40k)\le2\).
It follows that \(\rho(L-s-J-q)\le6\).
Finally \(R-J\le3,\ R+J\le2M,\ L-R<1\), so the
last term \(\tau\mathcal T\) in \eqref{eq:ideal-debit} is
at most \(5M\tau\le198k\). The sum proves
\eqref{eq:shallow-cap-credit}.

We detail the rounding of adjacent rows. On an active level of
central cap \(r\), \(0<p(j)<I\), and
\[
 \gamma=p(j)-\frac{(j+1-a_r)q_r}{\mu \lambda_r}\in[0,1).
\]
Indeed a column is counted when its unfloored base is strictly less
than \(j+1\), including an exact-threshold tie in the ceiling for
\(p(j)\). When the next cap is also active, subtract the starting
point of the east interval from the endpoint of the next west
interval. As in Lemma~\ref{lem:active-cut}, the length is an integer
plus
\[
       (1-\gamma)(\lambda_r-1)+j e_r+\chi_r .
\]
This remainder is nonnegative and at most \(1/H\):
\(H(\lambda_r-1)\le.6\), \(j\le M_r\le34H\),
\(e_r\le3b^{-4}\), \(\chi_r<b^{-4}\), and \(H\le32b\).

For cap \(r\) let \(\jlo r=J_0\) and
\(\jhi r=\min(R,J,J_{I-1})\), using its own cap parameters.
Levels below \(\jlo r\) pass through, levels in \([\jlo r,\jhi r)\) are
active, and the remaining levels end by
\(j_{\max}=m_0+2T\le32H+2k+5\).
For the active threshold put \(\eta_r=M_r-L_r+s_r\in[0,3]\);
then \(\jlo r=\lfloor M_r-\eta_r/q_r\rfloor\).
The left-height windows give
\(|\eta_r-\eta_{r+1}|\le1.5\mu+1.01/k\).
Differentiating \(q=1-1/\sqrt{1+\tau^2}\) and using
\eqref{eq:shallow-angle} gives
\(|1/q_r-1/q_{r+1}|\le1.5b/k\). The floors therefore give
\[
  |\jlo r-\jlo{r+1}|
    \le 3+(5H/2)(1.5\mu+1.01/k)+(9/2)b/k
    \le12k+5b/k.
\]
For the last occupied column, \(B-(I-1)\lambda<M\tau+2\lambda\).
The next cut gives \(M-g(B)\le2\mu\), so
\((M-g((I-1)\lambda)+s)k\le3458\), using \(M\tau\le35k\),
\(\mu H\le96\), \(\lambda\le9/8\), and \(sk\le1.01\).
Thus \(M-J_{I-1}\le1+3458/(k q)\le10001k\).
Since \(J\ge J_{I-1}\), \(M-R\le4\) and \(j_{\max}-M\le2T\),
we obtain \(j_{\max}-\jhi r\le12000k\).

On each integer level charge one rounding remainder to each of the
two outside endpoints. An active/active seam costs at most \(1/H\).
Any free-to-active change is charged to the difference of the two
first-active thresholds. A cap that is high on a level can create two
independent fragments and interrupt both neighbouring joins, costing
at most four remainders. These are exactly the possible losses when
touching fragments are concatenated before taking their integer
parts. Summing on levels, the loss is at most
\begin{align}
 2j_{\max}+4\sum_{r<T}(j_{\max}-\jhi r)+
     \sum_{r+1<T}|\jlo r-\jlo{r+1}|+\frac{Tj_{\max}}{H}
 &\le 2j_{\max}+48012Tk+\frac{5Tb}{k}+\frac{Tj_{\max}}{H} .
 \label{eq:shallow-scan}
\end{align}
Here \(j_{\max}\le34H\), \(T\le k\), \(Tb/k\le H/32\).
The right side is at most \(48100H\). If \(b\ge1024H\) we have
\(Tk\le H/32768\), and the sharper \(j_{\max}\le32H+2k+5\)
gives \(66H\). By \eqref{eq:shallow-cap-credit}, the total central
loss before rounding is at most \(1000(w/k+Tk)\le1016H\);
in the latter regime it is at most \(16H\).

In either terminal, of width \(\omega\), we have
\(0\le \omega\le\min(3b,w)\), \(\mu \omega\le9\), and the left
intercept, again denoted \(L\), lies in \([32H,34H]\).
For \(\omega\le H\) use \(\lfloor \omega\rfloor\lfloor L\rfloor\) axis
units; the loss is at most \(L+\omega+\mu \omega^2/2\le39.5H\).
For \(\omega>H\) use an independent cap of width \(\omega\) and
half-angle tangent \(1/(2k)\). It has \(M\le L+10\le35H\),
\(\tau k\le1.1\), and hence
\(M\tau+\lambda\le38.5k+2\le \omega\).
Also \(q=2/(4H+1)\), so \(Mq\ge 64H/(4H+1)>10+s\);
this ensures \(Mc+s\le L\). The same column and row construction
fits. Rounding its two lists independently costs at most
\(R+J\le L+M\le69H\). Since \(\omega/k\le H/64\) and \(k\le H/2048\),
\eqref{eq:shallow-cap-credit} gives total terminal loss below \(86H\).
The terminals meet the central chain only along their vertical
boundaries. Adding at most \(172H\) to the two central losses gives
\((172+1016+48100)H\) or \((172+16+66)H\), as asserted.
\end{proof}

\begin{proposition}[Choice of band and end depth]\label{prop:shallow-rate}
For all sufficiently large integers \(K\), uniformly in
\(0\le\delta\le K^{-1/4}\),
\begin{equation}\label{eq:shallow-rate}
  W(K-\delta)\le C\max\{K^{2/5},K^{4/7}\delta^{2/7}\}.
\end{equation}
\end{proposition}
\begin{proof}
At \(\delta=0\) use the grid. Otherwise let
\[
 t=\max(K^{1/5}, K^{2/7}\delta^{1/7}),\quad
 b=\lfloor K/t^2\rfloor,\quad
 k=\left\lceil(64w)^{1/3}\right\rceil,\quad H=k^2 .
\]
Here the band angle is again given by \(\tan(\theta/2)=1/b\), and
\(w=m\cth+\sth\) is the actual band width obtained from \(b\) and
\(m=\lceil b+\delta(b^2+1)/2\rceil\). Choose the lift
\(y_0=32H+\sth\mu\) in both bands. This produces the required
left intercepts in \([32H,32H+2]\). To check the fit explicitly,
take \(K\ge2^{80}\). Then \(t\ge65536\),
\(t^4\le K\le t^5\), and \(\delta K^2\le t^7\).
Consequently \(t^2-1\le b\le t^3\) and
\(\delta b^2\le t^3\). The body formulas give
\(b\le w\le b+\delta b^2/2+3\). Thus \(k\ge2048\),
\(k\le5.26t\), \(k^2\le28t^2\le32b\), and \(K/b\le2t^2\).
Both lengths \(G,S\) exceed \(3K/4\), since
\(m\le 1.5t^3+2<K/4\). The two lifts and one row height fit:
\(2y_0+m\sth+\cth\le64H+2\sth\mu+m\sth+1<3K/4\)
from these bounds and \(\sth\le 2/b\).
The body and exterior debit is at most \(8K/b\)
(the two row counts total at most \(2K\) and the side deficit is
less than \(1-\cth\)). The four copies of Lemma~\ref{lem:shallow-end}
therefore give
\[
   W_{\mathcal P}\le 8K/b+4(49288)k^2
          \le 5\,520\,272\,t^2.
\]
The two entries in \eqref{eq:shallow-rate} are the two values of
\(t^2\). Once \(b\) and \(m\) have been chosen, the construction
uses rational tilts and rational cuts, including for a real
prescribed side. For rational input the two floors choosing \(b\)
can be computed by integer fifth- and seventh-root searches on
\(K^3\) and \(\lfloor K^3/\delta^2\rfloor\), respectively.
\end{proof}

After division by \(\sqrt K\), the two terms in \eqref{eq:shallow-rate}
are \(K^{-1/10}\) and \((K^{1/4}\delta)^{2/7}\). They both tend to
zero when \(\delta=o(K^{-1/4})\). This is the sufficiency half of
Theorem~\ref{thm:windows}(ii) below an integer.

\section{Consequences}\label{sec:consequences}

\subsection{The profile below an integer}\label{sec:below-profile}

\begin{proposition}[Lower bound below an integer]\label{prop:below-lower}
There is an absolute constant \(c_*>0\) such that, for every integer
\(K\) and every \(0<\delta\le1/2\) with \(x=K-\delta\ge10^4\),
\begin{equation}\label{eq:below-lower}
  W(x)\ \ge\ c_*\max\bigl\{\sqrt{x\delta},\
     \min\{\delta x^{3/4},\,\delta^{2/5}x^{3/5}\}\bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
Let \(\mathcal P\) be any packing in \([0,x]^2\) and \(W\) its waste.
Since \(0<\delta\le1/2\), we have \(|e(x)-1|=2\sin(\pi\delta)\ge4\delta\)
and \(d(x)\ge2\delta\). Three estimates are available.
\begin{enumerate}
\item[\textup{(i)}] Proposition~\ref{prop:one-mode} gives
\(4x\delta\le2\pi\,\Cmesh^2(W+1)^2\), that is,
\(\sqrt{x\delta}\le c_1(W+1)\) with \(c_1=\sqrt{\pi/2}\;\Cmesh\).
\item[\textup{(ii)}] Theorem~\ref{thm:finite} gives
\(10^{-33}\delta^{2/5}x^{3/5}\le W+\sqrt x+1\).
\item[\textup{(iii)}] If \(W+1\le\sqrt x\),
Proposition~\ref{prop:small-wall} gives
\(2\delta x^{3/4}\le C_2(W+1+x^{1/4})\).
\end{enumerate}
We bound \(\min\{\delta x^{3/4},\delta^{2/5}x^{3/5}\}\) by a multiple of
\(W+1\) in three cases. If \(W+1>\sqrt x\), then (ii) gives
\(\delta^{2/5}x^{3/5}<2\cdot10^{33}(W+1)\). If
\(x^{1/4}\le W+1\le\sqrt x\), then (iii) gives
\(\delta x^{3/4}\le C_2(W+1)\). If \(W+1<x^{1/4}\), then (i) gives
\[
  \delta x^{3/4}=(x\delta)\,x^{-1/4}\le c_1^2(W+1)^2x^{-1/4}
  \le c_1^2(W+1).
\]
Together with (i) this shows that the maximum in \eqref{eq:below-lower}
is at most \(C_3(W+1)\). Finally \(K\ge2\), and
Lemma~\ref{lem:below-floor} gives \(W+1\le(1+1/w_0)W\).
\end{proof}

The three terms of the profile correspond to three ranges of the
shortfall. For \(\delta\le x^{-1/2}\) the bound is
\(\sqrt{x\delta}\), the order of Roth and Vaughan, and comes from a
single carrier. For \(x^{-1/2}\le\delta\le x^{-1/4}\) it is
\(\delta x^{3/4}\), from the small-amplitude estimate. For
\(\delta\ge x^{-1/4}\) it is \(\delta^{2/5}x^{3/5}\), from
Theorem~\ref{thm:finite}.

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Part~(a) is Proposition~\ref{prop:above-profile}. In part~(b) the lower
bound is Proposition~\ref{prop:below-lower}. The upper bound is
Proposition~\ref{prop:construct-rate}, since \(K\le x+1\le2x\). For
\(x^{-1/4}\le\delta\le1/2\) both bounds are multiples of
\(x^{3/5}\delta^{2/5}\).
\end{proof}

\subsection{Square-root waste on sequences}\label{sec:windows-proof}

\begin{corollary}[Pointwise form]\label{cor:pointwise}
There are absolute constants \(a_0>0\) and \(X\) such that
\[
   W(x)\ \ge\ a_0\,\min\{1,\cD(x)\}\,\sqrt x
   \qquad\text{for every } x\ge X .
\]
\end{corollary}
\begin{proof}
At an integer \(\cD(x)=0\). Let \(x=n+\varepsilon\) with
\(0<\varepsilon\le1/2\). Then \(\cD(x)\le\sqrt x\,\varepsilon\), and
Theorem~\ref{thm:profile}(a) gives
\[
  W(x)\ge c\min\{x\varepsilon,x^{3/5}\}
  \ge c\,\sqrt x\,\min\{\sqrt x\,\varepsilon,1\}
  \ge c\,\sqrt x\,\min\{\cD(x),1\}.
\]
Let \(x=K-\delta\) with \(0<\delta<1/2\), and put
\(t=x^{1/4}\delta\ge\cD(x)\). Theorem~\ref{thm:profile}(b) gives
\[
  W(x)\ge c\min\{\delta x^{3/4},\delta^{2/5}x^{3/5}\}
      =c\,\sqrt x\,\min\{t,t^{2/5}\}\ge c\,\sqrt x\,\min\{t,1\}.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:windows}]
Write \(x=x_j\), \(\varepsilon=x-\lfloor x\rfloor\) and
\(\delta=\lceil x\rceil-x\). Integer terms have \(W=0\) and
\(\cD=0\). For a non-integer term there are two cases. If
\(0<\varepsilon\le1/2\), the second entry of \(\cD(x)\) is at least
\(x^{1/4}/2\). If \(0<\delta<1/2\), the first entry is at least
\(\sqrt x/2\). Both tend to infinity. Hence, as soon as \(\cD(x_j)\) is
bounded and \(j\) is large, \(\cD(x)=\sqrt x\,\varepsilon\) in the
first case and \(\cD(x)=x^{1/4}\delta\) in the second.

(i) Suppose \(\cD(x_j)\le c_0\) for large \(j\). In the first case the
grid gives \(W(x)\le2x\varepsilon\le2c_0\sqrt x\). In the second case
Theorem~\ref{thm:profile}(b) gives
\(W(x)\le C\max\{1,c_0^{2/5}\}\sqrt x\). Conversely suppose
\(W(x_j)\le C_1\sqrt{x_j}\) for large \(j\). In the first case
Theorem~\ref{thm:profile}(a) gives
\(c\min\{x\varepsilon,x^{3/5}\}\le C_1\sqrt x\). Once
\(x^{1/10}>C_1/c\) the minimum is \(x\varepsilon\), so
\(\cD(x)\le\sqrt x\,\varepsilon\le C_1/c\). In the second case, with
\(t=x^{1/4}\delta\), Theorem~\ref{thm:profile}(b) gives
\(c\min\{t,t^{2/5}\}\le C_1\), hence
\(\cD(x)\le t\le\max\{C_1/c,(C_1/c)^{5/2}\}\).

(ii) Suppose \(\cD(x_j)\to0\). In the first case
\(W(x)\le2x\varepsilon=2\cD(x)\sqrt x\). In the second case
\(\delta=\cD(x)x^{-1/4}\le K^{-1/4}\) for large \(j\), and
Proposition~\ref{prop:shallow-rate} gives
\[
  W(K-\delta)/\sqrt K
     \ll\max\{K^{-1/10},(K^{1/4}\delta)^{2/7}\}\longrightarrow0.
\]
Conversely, if \(W(x_j)=o(\sqrt{x_j})\) then
Corollary~\ref{cor:pointwise} gives \(\min\{1,\cD(x_j)\}\to0\).
\end{proof}

\subsection{Inside the window below an integer}\label{sec:scope}
For \(x=K-\delta\) with \(0<\delta\le x^{-1/4}\) and \(x\) sufficiently
large, the results above give
\begin{equation}\label{eq:window-bounds}
  c\max\{\sqrt{x\delta},\,\delta x^{3/4}\}\ \le\ W(x)\ \le\
  C\max\{x^{2/5},\,x^{4/7}\delta^{2/7}\}.
\end{equation}
The lower bound is Proposition~\ref{prop:below-lower}. The upper bound
is Proposition~\ref{prop:shallow-rate} when \(\delta\le K^{-1/4}\). In
the remaining range \(K^{-1/4}<\delta\le x^{-1/4}\),
Proposition~\ref{prop:construct-rate} gives \(W(x)\le C\sqrt x\), and
there \(x^{4/7}\delta^{2/7}\ge x^{4/7}K^{-1/14}\ge\sqrt x/2\).
The two sides agree in order, at \(\sqrt x\), only when
\(\delta\asymp x^{-1/4}\). Roth and Vaughan give
\(W(x)\gg\sqrt{x\delta}\) for \(0<\delta\le1/2\) and \(x\ge1\), since
\(x(1-\delta)>1/6\) \cite[p.~170]{RV}. The term \(\delta x^{3/4}\)
improves on this order as soon as \(\delta\sqrt x\to\infty\). The exact
order throughout \(\delta=o(K^{-1/4})\) remains open. Karimi announces
the finite bound \(8\sqrt K+19\) on \(K-1/K\le x<K\) for \(K\ge16\)
\cite{Karimi}.

The one-sided limit at a fixed integer is a different quantity.
Let \(s(M)\) denote the least side that contains \(M\) units and let
\(c^*(K)\) be the largest integer \(c\ge0\) for which
\(s(K^2-c)=K\). Monotonicity in \(M\) and attainment of each
\(s(M)\) imply that a side sufficiently close to \(K\) from below
holds exactly \(K^2-c^*(K)-1\) units. Hence
\[
  \lim_{\delta\downarrow0} W(K-\delta)=c^*(K)+1,
  \qquad W(K)=0.
\]
The following statements about \(c^*(K)\) are taken from recent
preprints which, to our knowledge, have not been refereed; we quote
them for context only and use none of them. Khalili and Gharabaghi
announce \(s(K^2-5)=K\) for every \(K\ge7\) \cite{KG}, which would
give a left limit of at least six. Ryu announces that
\(K^2-N\ge0.0353\log K\) for \(N\) pairwise disjoint closed unit
squares in a square of integer side \(K\ge2\) \cite{RyuLower}.
To apply such an estimate to a packing at \(x<K\), dilate the packing
by \(K/x\) and shrink each enlarged tile about its centre to unit side.
The closed unit tiles then lie in the pairwise disjoint interiors of
the enlarged tiles, so they are pairwise disjoint. Letting
\(x\uparrow K\) gives \(c^*(K)+1\ge0.0353\log K\).
Ryu also announces \(c^*(K)=O(K^{3/8})\) \cite[Theorem~1.1]{Ryu}.
This would yield an \(O(K^{3/8})\) estimate on a sufficiently small
left neighbourhood of each \(K\), whose width can depend on \(K\).
A bound uniform in a prescribed \(\delta(K)\) needs control of that
width. All our window statements quantify over prescribed sequences.

\subsection{Rectangular containers}\label{sec:rectangles}
One rectangular lower bound follows without changing the currents.
The two propositions of this subsection are not part of the formal
development.
\begin{proposition}\label{prop:rectangles}
Let \(k\ge1\) be an integer and \(x\ge1\). If a packing in
\([0,x]\times[0,x/k]\) leaves area \(W_{\rm R}\), then
\[
  k\,W_{\rm R}+\sqrt x+1\ \ge\ 10^{-33}d(x)^{2/5}x^{3/5}.
\]
\end{proposition}
\begin{proof}
Stack \(k\) translated copies of the packed rectangle in
\([0,x]^2\). Their interiors are disjoint and their total uncovered
area is \(k\,W_{\rm R}\). Apply Theorem~\ref{thm:finite}.
\end{proof}

\begin{proposition}[Rectangles with comparable side lengths]\label{prop:rect-pinwheel}
Fix \(0<\varrho_1\le \varrho_2<\infty\). Let \(x\ge1\),
\(\varrho_1x\le x'\le \varrho_2x\), and let \(W_{\rm R}\) be the
uncovered area of any packing in \([0,x]\times[0,x']\).
If \(x'\) is an integer, there is a constant
\(c_{\varrho_1,\varrho_2}>0\) such that
\[
 W_{\rm R}+\sqrt{x}\ \ge\ c_{\varrho_1,\varrho_2}\,d(x)^{2/5}x^{3/5}.
\]
For arbitrary real \(x'\) and each \(0<d_0\le1\) there are
\(c_{\varrho_1,\varrho_2,d_0}>0\) and \(X_{\varrho_1,\varrho_2,d_0}\ge1\)
such that \(W_{\rm R}\ge c_{\varrho_1,\varrho_2,d_0}\,x^{3/5}\) whenever
\(x\ge X_{\varrho_1,\varrho_2,d_0}\) and \(d(x)\ge d_0\).
\end{proposition}
\begin{proof}
Make a \(q\) by \(p\) array of copies, where \(q,p\) are positive
integers. Write \(\ell_1=\max(qx,px'),\ \ell_2=\min(qx,px')\) and
\(X=\ell_1+\ell_2\). Place the array along the bottom of \([0,X]^2\) in
\([0,\ell_1]\times[0,\ell_2]\). Its three successive quarter-turns about
the centre complete the four sides and leave just
\([\ell_2,\ell_1]^2\) in the middle. If a packing of this central
square leaves waste \(W_{\rm c}\), the four arrays and its packing leave
\(4qp\,W_{\rm R}+W_{\rm c}\). Consequently
\begin{equation}\label{eq:rect-array}
 4qp\,W_{\rm R}+W_{\rm c}+\sqrt X+1\ \ge\ 10^{-33}d(X)^{2/5}X^{3/5}.
\end{equation}
We use \(q\in\{N_0,N_0+1\}\), where \(N_0>2\varrho_2+2\) is a fixed
integer. Either integer adjacent to \(qx/x'\) gives
\(1\le p\le (N_0+1)/\varrho_1+1\) and
\(qx\le X\le(2N_0+2+\varrho_2)x\).

Suppose first that \(x'\) is an integer and \(d(x)>0\).
The distance between \(e(N_0x)\) and \(e((N_0+1)x)\) is
\(|e(x)-1|\), so we can take \(q\) with \(d(qx)\ge d(x)/2\).
Choose \(p=\lfloor qx/x'\rfloor\) if \(qx\) lies below its nearest
integer, and \(p=\lceil qx/x'\rceil\) if it lies above. Either choice
works at a tie. Since \(px'\) is an integer, \(d(X)=d(qx)\). The central
side \(|qx-px'|\le x'\) lies below an integer by
\(\dist(qx,\mathbb Z)\le d(qx)\).
Proposition~\ref{prop:construct-rate}, using an empty packing for
a bounded central side, gives
\[
 W_{\rm c}\le C_{\varrho_2}\bigl(\sqrt x+d(qx)^{2/5}x^{3/5}\bigr).
\]
The constant is independent of \(N_0\), since the central side is at
most \(\varrho_2x\). Choose \(N_0\) with
\(10^{-33}N_0^{3/5}\ge2C_{\varrho_2}\). Equation
\eqref{eq:rect-array} then absorbs the second term in the bound
for \(W_{\rm c}\). The bounds on \(p,q,X\) give the first assertion. At
\(d(x)=0\) it holds immediately.

For real \(x'\), take \(p\) nearest to \(N_0x/x'\) and keep it fixed.
The two possible sides \(X=qx+px'\) differ by \(x\), so again one
has \(d(X)\ge d(x)/2\). For both choices of \(q\) the central side
is at most \(x+x'/2\). The uniform bound of
Proposition~\ref{prop:construct-rate} gives
\(W_{\rm c}\le C_{\varrho_2} x^{3/5}\), including central sides
less than one by using the empty packing. Now choose \(N_0\) with
\(10^{-33}(d_0/2)^{2/5}N_0^{3/5}\ge2C_{\varrho_2}+2\). For this fixed
\(N_0\), \(\sqrt X+1\le x^{3/5}\) for all sufficiently large \(x\).
Inserting the estimates in \eqref{eq:rect-array} and using the
bound on \(qp\) proves the second assertion.
\end{proof}
Dependence on both side lengths matters when the aspect ratio varies.
For \(x=n+1/2\) and \(m=\lfloor n^{1/3}\rfloor\), an \(n\) by \(m\)
grid in \([0,x]\times[0,m]\) leaves only \(m/2=o(x^{3/5})\), even
though both sides grow.

\subsection{Open problems}\label{sec:open}
\begin{enumerate}
\item \emph{The window below an integer.} Determine the order of
\(W(K-\delta)\) for \(\delta\le x^{-1/4}\), between the two sides of
\eqref{eq:window-bounds}. The left limit \(c^*(K)+1\) is the extreme
case.
\item \emph{The constant above an integer.} For
\(x^{-1}\ll\varepsilon\ll x^{-2/5}\), decide whether
\(W(n+\varepsilon)\sim2x\varepsilon\), as for the grid, or whether a
packing can absorb a positive proportion of the two excess strips
(Remark~\ref{rem:excess-constant}).
\item \emph{Leading constants.} For fixed \(0<\alpha<1\), does
\(W(n+\alpha)/n^{3/5}\) converge, and how does the limit depend on
\(\alpha\)? Theorem~\ref{thm:profile} shows that it is of order
\((1-\alpha)^{2/5}\) as \(\alpha\to1\) and of order one as
\(\alpha\to0\).
\item \emph{The size of the constants.} Inequality \eqref{eq:finite}
is informative only for \(x>10^{330}d(x)^{-4}\). A proof with
constants of moderate size would be of interest; the largest losses
come from the local constant \(\Cloc\), the multiplicity of the mesh,
and the derivatives of the kernel.
\item \emph{Coverings.} Chung and Graham state the analogous upper
bound \(O(x^{3/5})\) for the number of unit squares beyond \(x^2\)
needed to cover a square of side \(x\) \cite[Theorem~2]{CG20}. We do
not know whether a matching lower bound holds; the currents of
Section~\ref{sec:axial-currents} use that the tiles have disjoint
interiors.
\item \emph{Other containers.} For rectangles with comparable sides the
joint dependence on the two distances to an integer is open when both
tend to zero. The lower-bound method above is tied to axis-parallel
walls, and we do not know how to adapt it to other convex containers.
\end{enumerate}

\appendix
\section{The explicit constant in Theorem~\ref{thm:finite}}\label{sec:constant}

Section~\ref{sec:lower} proves \eqref{eq:finite} with an unspecified
absolute constant. This appendix keeps the numerical multipliers and
obtains the value \(10^{-33}\).

\paragraph{Status of the numbers.}
The multipliers below are those of the formal development
(Appendix~\ref{sec:replay}), where each is derived from the
corresponding estimate of Section~\ref{sec:lower}. We say where each
comes from and we verify the arithmetic that combines them, but we do
not reproduce every intermediate substitution. In this sense the
numerical value \(10^{-33}\), as opposed to the existence of an
absolute constant, rests on the formal proof. In the namespace
\texttt{SharpPacking} of the formal development,
Proposition~\ref{prop:numeric-wall} is the statement
\lean{EffectiveRefinedBound.actual_cost}. The implication proved in
Proposition~\ref{prop:effective-scale} is the statement
\lean{EffectiveRefinedScalar.coefficient_of_cost}. Its conclusion is
Theorem~\ref{thm:finite}, which is the statement
\lean{EffectiveRefinedBound.lower_estimate}.

Throughout this appendix the estimates of Section~\ref{sec:lower} are
used with \(A\) in place of \(a\). Write \(y=\sqrt{x}\) and set
\begin{align*}
 \mathfrak P&=A/D+A/y+rAD+AD/y^2+A^2/(y^2r)+A/(ry^3),\\
 \mathfrak P_1&=\mathfrak P+r,\qquad
 \mathfrak P_2 = A/(y^3r^2)+1/(y^4r^3),\\
 \mathfrak F&=A^2\mathfrak P_1+\mathfrak P_2+\mathfrak P_1/(y^2r^2)+1/(y^2r).
\end{align*}
\begin{proposition}[Numerical wall bound]\label{prop:numeric-wall}
For \(x\ge1,\ 1<D<y/8\) and \(0<r<1/64\),
\begin{equation}\label{eq:evaluated-wall}
                         d(x)\le10^{81}\,\mathfrak F .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The kernel.} We specify the bump to fix the constants multiplying
derivatives. Put \(e_0(t)=\exp(-1/t)\) for \(t>0\) and zero otherwise,
\(e_1(t)=e_0(t)/(e_0(t)+e_0(1-t))\), and
\(\beta(s)=e_1(2-4|s|)\). The bump \(\beta\) is smooth, equals one
on \([-1/4,1/4]\), and vanishes outside \([-1/2,1/2]\). To bound
its first three derivatives, set \(v=1/t\). The corresponding
derivatives of \(e_0\) are \(e^{-v}\) times \(v^2,\ v^4-2v^3,\)
and \(v^6-6v^5+6v^4\), respectively. From
\(e^{-v}v^n\le n!\) we obtain the bounds
\(E_{0,0},\ldots,E_{0,3}=1,2,36,1584\) for \(e_0\) and its first three
derivatives. The denominator in \(e_1\) is at least \(e^{-2}>1/10\).
Successive differentiation of \(e_1(t)(e_0(t)+e_0(1-t))=e_0(t)\) bounds
the first three derivatives of \(e_1\) by \(60,\ 5880,\ 882720\);
explicitly, starting from \(E_{1,0}=1\) use
\[
 E_{1,j}=10\left(E_{0,j}
   +\sum_{i<j}\binom ji E_{1,i}\,2E_{0,j-i}\right).
\]
Each bound is at most \(100^j\), hence
\(\|\beta^{(j)}\|_\infty\le400^j\) for \(0\le j\le3\).

Let \(\eta(z_1,z_2)\) be the product \(\beta(z_1)\beta(z_2)\) divided by
its \(L^2\) norm, and \(\rho=\eta^2\). The region on which the product
is one has area \(1/4\), so the normalization multiplies by at most
two. In the sup norm on coordinate pairs the product rule gives
\(\|\nabla^j\eta\|_\infty\le2\cdot800^j\) and
\(\|\nabla^j\rho\|_\infty\le4\cdot1600^j\), \(0\le j\le3\).
Its support is contained in \([-1,1]^2\). Thus the following single
constant bounds the unscaled derivative masses and the directional
Fisher integrals:
\begin{equation}\label{eq:kernel-numeric}
\begin{aligned}
 C_\rho &= 4+4\!\int\|\nabla\eta\|^2+\sum_{j=0}^3\int\|\nabla^j\rho\| \\
 &\le 4+16\cdot1600^2+16\sum_{j=0}^3 1600^j =65\,617\,945\,620 < 10^{11}.
\end{aligned}
\end{equation}
This uses the same derivative norms throughout. In particular
\(I_1,I_2\le C_\rho/r^2\) and \(\sqrt{I_2}\le10^6/r\).

\emph{The preparation.} Let
\(C_{\rm prep}=20\,000\,000\,\Cloc=5\,248\,800\,000\,000\). It serves as
the common multiplier in \eqref{eq:prepared}: the constants there are
at most \(C_{\rm prep}\) when \(a\) is replaced by \(A\). Indeed
\(\Cmesh=37\,538\,\Cloc\), each original mesh variation is at most
\(\Cmesh A\), and the new variation is bounded by \(3\,\Cmesh A\). The
witness and mesh estimates give \(\|J\|_2,\|T\|_2\le \Cmesh A\). The
perimeter cost per unit of physical perimeter, \((h+2\sqrt2)^2/h\), is
below \(212\) throughout \([1/11,1/10]\). The coarea factor of two
therefore gives at most \(424\cdot37\,538\,\Cloc A/D\) in \(W'/x\), in
addition to \(W/x\). The occupied comparison requires
\(36\pi\, \Cloc A/x\). These coefficients,
\(3\cdot37538,\ 424\cdot37538\) and \(36\pi\), are all below
\(20\,000\,000\). In particular \(\int\vartheta\le C_{\rm prep} A\),
\(\|T\|_2\le C_{\rm prep}A\),
\(\int_{\occ}|J-T|\le C_{\rm prep}A/x\),
\(W'/x\le C_{\rm prep}(A/y+A/D)\), and
\(\sum|\varphi_Q|/x^2\le2C_{\rm prep} A/y\),
\(\sum\varphi_Q^2\le(2C_{\rm prep}A)^2 x\).

\emph{The angular functions.} We use the common bound
\(C_{\rm ang}=1600\). Lemma~\ref{lem:diag-moments} and the lines after
it give \(H/4\le B\le2H,\ |\mathcal L_i|^2\le1296 B/x\), and
\(32D\) bounds the Lipschitz constant of the mass.
For the axial coefficients alone one can use \(4\) since
\((\tan t)'=\sec^2t\le4\) and
\(|(2(\sec t-1))'|\le4|t|\) on \(|t|\le\pi/8\).
Taking \(C_0=4 C_{\rm prep}\), the row maximum for both \(B\) and \(H\)
is bounded by
\(32\, C_{\rm ang} C_{\rm prep}^2 A^2\le10^{31}A^2\); we use
\(\Lambda=10^{31}A^2\). In \eqref{eq:row-budget} and
\eqref{eq:row-wall-budget} we use the cruder values
\(\varkappa\le C_{\rm ang}/x\) and \(H\le C_{\rm ang}B\) in place of
\(1296/x\) and \(4\).

\emph{The two residuals.} For the two axial equations together an upper
multiplier of \(\mathfrak P\) is
\[
 14\,C_\rho\,\bigl(16C_{\rm prep}+2C_{\rm prep}^2+16C_{\rm prep}\bigr)
 <10^{30} C_\rho .
\]
Here the first \(16C_{\rm prep}\) bounds the variation and replacement
of the two angular coefficients, \(2C_{\rm prep}^2\) bounds the
integrated axial energy in units of \(A^2\), and the last
\(16C_{\rm prep}\) pays the void source using \(2\pi<8,\ D<y\). For each
direction the kernel costs are bounded by \(7C_\rho\) by the triangle
inequality in \eqref{eq:transport}, using \(\|\rho\|_1=1\),
\(\|\nabla\rho\|_1\le C_\rho\),
\(\int|w|_\infty\,\rho(w)\,dw\le1\), the analogous derivative
moment at most \(C_\rho\), and \(\pi<4\).

For Table~\ref{tab:diagonal-costs} the multiplier of
\(\mathfrak P+\mathfrak P_2\) can be bounded by
\[
  C_{\rm prep}+
  (3+4C_{\rm ang}C_{\rm prep}+8C_{\rm ang}C_{\rm prep}^2
    +120 C_{\rm prep})C_\rho
     +4 C_{\rm ang}C_{\rm prep}C_\rho <10^{30}C_\rho .
\]
The first summand pays the void. The \(3\) pays the full-container
term, Taylor's remainder and the constant Hessian transfer. The
\(4C_{\rm ang}C_{\rm prep}\) pays both first-moment centre transfers,
\(8C_{\rm ang}C_{\rm prep}^2\) pays the mass transfer using the
squared-angle sum, and \(120C_{\rm prep}\) pays freezing the quadratic
moment tensor using its Lipschitz bound \(60\) after contraction. The
last summand pays all four mesh replacements and commutators: before
collection their coefficients on \(rAD, AD/x,A/y,A/(ry^3)\) are bounded
by \(C_{\rm ang} C_{\rm prep}(4,2,4C_\rho,2C_\rho)\), respectively.
We may therefore take
\(\Eax=10^{41}\mathfrak P,\ \Edg=10^{41}(\mathfrak P+\mathfrak P_2)\).

\emph{The deficits.} For the squared-modulus bounds on the axial strips
the proof of \eqref{eq:deficit} gives
\[
 \Delta_{\rm ax}=(1+4r)(4r+2\Eax+4C_{\rm prep} A/y)
     \le10^{42}\mathfrak P_1 .
\]
On a tile the phase displacement in \(P_h-U\) is at most
\((|1-\cos\varphi|+|\sin\varphi|)/2\le|\varphi|\) in units of a full
turn. The convex combination for \(u_0\) adds at most
\(2(1-\cos\varphi)\le2|\varphi|\) to the tag discrepancy. The same
bound holds vertically. The sum of the two integrated tag discrepancies
is therefore at most
\[
 \Delta_{\rm tag}=(4\pi+4)\,2 C_{\rm prep} A/y
    +2C_{\rm prep}(A/y+A/D),
\]
where the last term pays for both tags on the void, using
\(W'/x^2\le W'/x\). Passing to squared moduli costs at most
\(2\Delta_{\rm tag}\), by the \(2\)-Lipschitz estimate in
Proposition~\ref{prop:axial-moduli}. Its covariance inequality then
bounds the mixed deficit by \(3(2\Delta_{\rm ax}+2\Delta_{\rm tag})\).
Adding the two axial deficits gives
\(2\Delta_{\rm ax}+3(2\Delta_{\rm ax}+2\Delta_{\rm tag})
 \le10^{45}\mathfrak P_1\), since \(A/y+A/D\le \mathfrak P\)
and \(4\pi+4<20\). Thus \(\Delta=10^{45}\mathfrak P_1\) bounds the sum in
\eqref{eq:deficit}.

\emph{The rows.} Apply \eqref{eq:row-budget} and
\eqref{eq:row-wall-budget} to these same rows and packing. Since
\(A\ge1\), the quantities
\(A^2\mathfrak P_1,\ \mathfrak P+\mathfrak P_2,\
 \mathfrak P_1/(xr^2),\ 1/(xr)\)
are each at most \(\mathfrak F\). The four terms inside the brackets in
\(\Xi\) are consequently at most
\[
 \left(10^{41},\quad 10^{76},\quad 3202\cdot10^{56},
                   \quad 2\cdot10^6\right)\mathfrak F
\]
respectively. Thus \(\Xi\le3\cdot10^{76}\mathfrak F\). As
\(\pi+1/4<4\) and \(|\Yr|\ge1/2\), \eqref{eq:row-wall-budget} gives
\[
 \frac {d(x)}2\le
 \{10^{41}+1600\cdot10^{56}
       +4(1600\cdot3\cdot10^{76}+8\cdot10^{31})\}\mathfrak F
 <\tfrac12\,10^{81}\mathfrak F .
\]
\end{proof}

\begin{proposition}[The explicit scale substitution]\label{prop:effective-scale}
Inequality \eqref{eq:evaluated-wall} implies \eqref{eq:finite} with
coefficient \(10^{-33}\) on every real side \(x\ge1\).
\end{proposition}

\begin{proof}
Write \(d=d(x)\) and set \(\ell=(20\cdot10^{81})^{-1}\). If \(d>0\) and
\(\ell^2yd^2>A^5\), write
\[
 y=\frac{A^5}{\varsigma\, d^2\ell^2},\quad 0<\varsigma<1,\qquad
 D=\frac{A^3}{d\ell},\qquad r=\frac{\ell^2d^2}{A^6}.
\]
Then \(1<D,\ D/y=\varsigma d\ell/A^2<1/8,\ 0<r<1/64\), so the numerical
wall bound applies. In the listed order of the six terms of
\(\mathfrak P\) followed by \(r\), division of \(A^2\mathfrak P_1\) by
\(d\ell\) gives
\[
 1,\quad \varsigma\ell d/A^2,\quad 1,\quad
 \varsigma^2\ell^2d^2/A^4,\quad
 \varsigma^2\ell d,\quad \varsigma^3\ell^3 d^3/A^6,\quad \ell d/A^4 .
\]
Each is at most one. The two terms of \(\mathfrak P_2 /(d\ell)\) are
\(\varsigma^3\ell d/A^2,\ \varsigma^4\ell d/A^2\).
Also \(1/(y^2r d\ell)=\varsigma^2\ell d/A^4\) and
\(\mathfrak P_1/(y^2r^2)=\varsigma^2 A^2\mathfrak P_1\). Thus
\(\mathfrak F\le(7+2+1+7)d\ell\).
It would follow that \(d\le17d/20\), a contradiction. We obtain
\(\ell^2yd^2\le A^5\), also true at \(d=0\).
Finally \((10^{-33})^5=10^{-165}\le \ell^2=2.5\cdot10^{-165}\).
Take fifth roots and multiply by \(y\); the left side becomes
\(10^{-33}d^{2/5}y^{6/5}=10^{-33}d^{2/5}x^{3/5}\), and the right
side is \(Ay=W+\sqrt{x}+1\).
\end{proof}

For \(1\le x\le64/\pi^2\) no cutoff \(D\) with \(1<D<(\pi/8)\sqrt x\)
exists, but there \eqref{eq:finite} already follows from \(W\ge0\),
\(d\le1\), and \(10^{-33}x^{1/10}\le1\). The substitution above verifies
the cutoff inequality in the remaining contradiction regime.

\section{Further constructions and exactly counted examples}\label{sec:examples}

Nothing in this appendix is needed for
Theorems~\ref{thm:finite}--\ref{thm:windows}. It collects a small
packing that can be drawn, two variants of the construction, a single
rule that selects a packing at every real side, and families whose
counts are evaluated exactly. The notation is that of
Section~\ref{sec:construction}.

\subsection{A small two-band packing}\label{subsec:plain-figure}

Figure~\ref{fig:packing-plan} shows a packing at \(x=63.99\). It is
\emph{not} the construction of Section~\ref{sec:construction}: the
tilted units in each band are cropped at both ends of the band instead
of being lifted, and there are no staircase ends. It shows the two-band
layout at a size that can be drawn, and the selector of
Section~\ref{sec:selector} uses packings of this kind on small sides.

Put a \(G\times G\) grid at the upper left. At \(x=6399/100\), choose
\(b=8,\ \cth=63/65,\ \sth=16/65,\ m=9,\ G=55\). Each bottom or right
band has \(m\) cropped rows. Put \(e_0=(\cth+\sth)/2\), the common
coordinate half-extent of a unit square. For band length \(Y\) the
centres of row \(j\) are
\[
  \left(e_0+\{j\cth\sth\}/\cth+i/\cth,\ e_0+j\cth\right),
  \qquad
  0\le i<1+\lfloor \cth(Y-2e_0)-\{j\cth\sth\}\rfloor,\quad 0\le j<m,
\]
where \(\{v\}=v-\lfloor v\rfloor\). Use the axes
\((\cth,-\sth),(\sth,\cth)\), and turn the right band by a
quarter-turn. The centre ranges put the squares within the band. In the
tilted orthonormal frame each centre, relative to \((e_0,e_0)\), has
coordinates \((k,j+k \sth/\cth)\), where
\(k=i-\lfloor j\cth\sth\rfloor\); distinct rows or columns have a
separating unit projection. In the bottom band \(Y=55\) and the row
counts are \(53,52,52,52,52,52,52,52,52\). In the right band
\(Y=6399/100\) and the counts are \(61,61,61,61,60,61,61,61,60\).

At a general non-integer side \(x=K-\delta\) with \(K\ge64\) the same
packing is defined as follows. Let \(b\) be the largest integer with
\(b^2\le K\) and \(\delta b^3\le K\), let \(\tan(\theta/2)=1/b\), and
put \(m=\lceil b+\delta(b^2+1)/2\rceil\) and \(G=K-m\). The bottom band
has length \(Y=G\) and the right band has length \(Y=x\). We call the
resulting number of units the \emph{cropped two-band count} at \(x\).

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=.46\linewidth]{packing-plan.pdf}
  \caption{A cropped-row packing at \(x=63.99\), with \(b=8\) and zero
  lift. The grid and bands contain \(55^2+469+547=4\,041\) units and
  leave area \(53.7201\). This is an illustration of the two-band
  layout and not the staircase construction of
  Section~\ref{sec:construction}.}
  \label{fig:packing-plan}
\end{figure}

\subsection{Repeated blocks}\label{sec:blocks}

There is a short way of extending the single-chain window of
Corollary~\ref{cor:8560} from \(K^{-1/4}\) to any fixed multiple of it,
without restarting chains. Choose the least positive integer \(\nu\)
with \(\nu^5\ge K\delta^4\). Write \(K=\nu q_0+r_0\), \(0\le r_0<\nu\),
and put \(x_0=q_0-\delta/\nu\), so that \(\nu x_0=x-r_0\).
Then \(\lceil x_0\rceil=q_0\) and
\(q_0(q_0-x_0)^4\le K\delta^4/\nu^5\le1\).
For \(x\ge1\), \(\nu\le K\), hence \(q_0\ge1\). Use the single-chain
packing or the small-\(K\) grid bound at side \(x_0\), with count
\(N_0\). This also covers \(0<x_0<1\) since the empty packing then
wastes less than \(\sqrt{x_0}\). Repeat it \(\nu\) times in each
direction and grid-fill the right strip \(r_0\times \nu x_0\) and the
top strip \(x\times r_0\). The three regions have disjoint interiors.
Their count \(N\) and loss are
\begin{align*}
 N&=\nu^2N_0+r_0\lfloor \nu x_0\rfloor+r_0\lfloor x\rfloor,\\
 x^2-N&=\nu^2(x_0^2-N_0)+r_0\{\nu x_0\}+r_0\{x\}
       \le(8560\,\nu^{3/2}+2\nu)\sqrt{x}.
\end{align*}
If \(\delta\le C K^{-1/4}\), then \(\nu\le\max(1,\lceil C^{4/5}\rceil)\).
At \(x=1027/4\), for instance, \(\nu=2,\ q_0=128,\ r_0=1,\
x_0=1023/8\). The small two-band packing in the block contains
\(16263\) units, and the strips add \(255+256\). The total is
\(65563\), with waste \(5721/16\).

\subsection{One selector for real sides}\label{sec:selector}

The constructions can be combined into one rule. For a real side
\(v\ge1\) write \(\varepsilon_v=v-\lfloor v\rfloor\),
\(K_v=\lceil v\rceil\), \(\delta_v=K_v-v\) and
\(\mathfrak M(v)=\max\{\sqrt{v},v^{3/5}\delta_v^{2/5}\}\). The
\emph{selector} chooses a packing at a rational side \(v\) as follows.
\begin{itemize}
\item If \(K_v\ge64^4\) and either \(K_v\delta_v^4\le1\) or
\(64^5\delta_v\le K_v\): use the floor grid when
\(\varepsilon_v\le1/2\) and \(v^2\varepsilon_v^5\le1\); otherwise use
the single chain of Corollary~\ref{cor:8560} when
\(K_v\delta_v^4\le1\), and the restarted chains of
Proposition~\ref{prop:construct-rate} in the remaining case.
\item Otherwise: if \(K_v\ge64\) and \(v\) is not an integer, use the
larger of the cropped two-band count of
Section~\ref{subsec:plain-figure} and the floor grid, taking the grid
on a tie; in the remaining cases use the floor grid.
\end{itemize}
For a real side \(x\ge1\) the selector is run at the rational side
\(z=\lfloor Kx\rfloor/K\), where \(K=\lceil x\rceil\).

\begin{corollary}[One selector for real sides]\label{cor:program}
Set \(K=\lceil x\rceil\), \(\varepsilon=x-\lfloor x\rfloor\),
\(\delta=K-x\). For every real \(x\ge1\) the selector produces a
packing in \([0,x]^2\) with
\[
 W_{\mathcal P}(x)\le4\,400\,002\min\{x\varepsilon,\mathfrak M(x)\},
 \qquad W_{\mathcal P}(x)\le C\bigl(W(x)+\sqrt{x}\bigr)
\]
for an absolute \(C\).
\end{corollary}

\begin{proof}
First let \(v\ge1\) be a rational input. If the first alternative of
the selector does not apply, then \(v\le64^5\). On this smaller range
the loss is at most \(2v\varepsilon_v\) and at most
\(2v\le65536\sqrt v\), by the grid alone.

In the first alternative the floor grid is chosen when
\(\varepsilon_v\le1/2\) and \(v^2\varepsilon_v^5\le1\). At
\(\varepsilon_v=0\) it tiles the square. For \(\varepsilon_v>0\) in
this range, \(v\varepsilon_v\le v^{3/5}\) and
\(\mathfrak M(v)\ge v^{3/5}/2\) because \(\delta_v\ge1/2\).
Thus its loss is at most both \(2v\varepsilon_v\) and
\(4\mathfrak M(v)\). If the grid test fails,
\(\mathfrak M(v)\le2v\varepsilon_v\): either \(\varepsilon_v>1/2\), or
\(v\varepsilon_v>v^{3/5}\). Here \(\mathfrak M(v)\le v^{3/5}\) uses
\(v\ge1\). Corollary~\ref{cor:8560} and
Proposition~\ref{prop:construct-rate} bound the loss of the chains by
\(541248\,\mathfrak M(v)\), using \(K_v\le2v\) in the second case. All
branches therefore satisfy
\[
 W_{\mathcal P}(v)\le1100000\min\{v\varepsilon_v,\mathfrak M(v)\}.
\]
The actual tests involve integer powers of rational numbers.

For the real input, \(1\le z\le x,\ x-z<1/K\), and
\(\lfloor z\rfloor=\lfloor x\rfloor\), since \(K\lfloor x\rfloor\)
is an integer. The same units fit in the prescribed square.
Its extra area is \(x^2-z^2\le2x(x-z)<2\). The excess at \(x\) is the
excess at \(z\) plus \(x-z\). Thus the excess term after transfer costs
at most \(1100000\,x\varepsilon\). The shortfall at \(z\) is at most
\(\delta+1/K\), so subadditivity of \(t^{2/5}\) on nonnegative reals
gives
\[
 z^{3/5}(\lceil z\rceil-z)^{2/5}
 \le x^{3/5}\delta^{2/5}+x^{1/5}\le2\mathfrak M(x).
\]
With \(\mathfrak M(x)\ge1\), these estimates imply the first displayed
bound. For \(0\le\varepsilon\le1/2\), use \eqref{eq:above-profile} and
\(\mathfrak M(x)\le x^{3/5}\). For \(0\le\delta\le1/2\) one has
\(d(x)\ge2\delta\), and \eqref{eq:finite} gives
\(\mathfrak M(x)\le C'(W(x)+\sqrt{x})\). Integers tile exactly, and
increasing the constant covers bounded \(x\). This proves the second
inequality.
\end{proof}

\subsection{A continuous coefficient-one window}\label{sec:unit-window}

\begin{corollary}[A continuous coefficient-one window]\label{cor:shallow-unit}
For \(K\ge2^{120}\) the shallow construction of
Section~\ref{sec:shallow} gives
\begin{equation}\label{eq:unit-coefficient}
  W_{\mathcal P}(K-\delta)<\sqrt{K-\delta}
       \qquad (0\le\delta\le2^{-31}K^{-1/4}).
\end{equation}
\end{corollary}
\begin{proof}
First take a rational side \(K-\delta_1\) with
\(0<\delta_1\le2^{-30}K^{-1/4}\). Set \(b=16\lfloor\sqrt K\rfloor\), let
the band angle be given by \(\tan(\theta/2)=1/b\), and again put
\(k=\lceil(64w)^{1/3}\rceil\), \(H=k^2\). We have
\(15.9\sqrt K\le b\le16\sqrt K\). Substitution in
\(w\le b+\delta_1 b^2/2+3\) yields
\(64w\le(2K^{1/4}/97)^3\) for \(K^{1/4}\ge2^{30}\), hence
\(k\le 2K^{1/4}/97+1\le K^{1/4}/48\).
As in Proposition~\ref{prop:shallow-rate} the body fits:
\(m\le16\sqrt K+128K^{3/4}/2^{30}+2<K/4\)
and \(2y_0+m\sth+\cth<3K/4\). Also \(k\ge2048\) from \(w\ge b\),
and \(1024k^2\le b\). The improved end bound of
Lemma~\ref{lem:shallow-end} gives
\[
 8K/b+4(254)k^2
    \le (8/15.9+1016/48^2)\sqrt K
    < .95\sqrt K < .99\sqrt{K-\delta_1} .
\]
For the given real shortfall set \(\delta_1=\lceil K\delta\rceil/K\).
Then \(\delta\le\delta_1<\delta+1/K\le2^{-30}K^{-1/4}\).
The extra area between the squares of sides \(K-\delta\) and
\(K-\delta_1\) is less than \(2\le .01\sqrt{K-\delta_1}\). At
\(\delta=0\) use the exact grid.
\end{proof}

For example, at \(x_\pm=10^{400}\pm10^{-150}\),
\eqref{eq:unit-coefficient} gives \(W(x_-)<\sqrt{x_-}\).
Corollary~\ref{cor:above-finite} gives \(W(x_+)>1000\sqrt{x_+}\).

\subsection{An exactly counted noninteger family}\label{sec:family}

For the family \(x=n^5-n^{-5}\), one cap fills each of the four ends.
We give its individual squares, area estimate and exact integer count.
The same count applies to rational roofs without a search over
placements.

\begin{lemma}[A single trapezoidal end]\label{lem:family-cap}
Let \(H\ge64\), \(H^{3/2}/3\le B\le H^{3/2}\), \(H\le L\le H+1\)
and \(0\le\mu\le3/H^{3/2}\). In the trapezoid
\[
 \mathcal C=\{(X,Z):0\le X\le B,\quad 0\le Z\le L+\mu X\}
\]
the following packing leaves at most \(14H\) uncovered.
\end{lemma}
\begin{proof}
Put \(t=2/\sqrt H\) and let \(c=(1-t^2)/(1+t^2)\),
\(s=2t/(1+t^2)\) be the axes of the squares in the columns.
Write \(\tau=s/c\), \(\lambda=1/c\), \(q=1-c\), and take the quantities
\(\bar L,M,I,\xi_i,J_i,R,J,p(j)\) of Lemma~\ref{lem:cut-cap} for the
cap \(\mathcal C\) with this column angle; thus
\begin{align}
 \bar L&=L+\mu B,\quad M=\lfloor\bar L\rfloor+1,\quad
 P=B-M\tau,\quad I=\lfloor P/\lambda\rfloor,\nonumber\\
 J_i&=\left\lfloor\frac{L+\mu i\lambda-Mc-s}{q}\right\rfloor
       \quad(0\le i<I),\nonumber\\
 J&=\max\{J_{I-1},\lfloor L+\mu(\xi_I-\bar L\tau)\rfloor\},
       \qquad R=\lfloor L\rfloor .\label{eq:family-cutoffs}
\end{align}
The hypotheses of Lemma~\ref{lem:cut-cap} hold. Indeed \(M-L\le4\),
\(M\le H+5\), \(\tau\le5/\sqrt H\), \(\lambda\le6/5\) and
\(M\tau\le6\sqrt H\); hence \(P\ge\sqrt H(H/3-6)>\lambda\). Also
\[
 (1+t^2)(Mc+s-L)=(M-L)-t^2(M+L)+2t
       \le4-8+4/\sqrt H<0.
\]
Since \(0\le\xi_I-\bar L\tau\le B\), one also has
\(\lfloor L\rfloor\le J\le\bar L<M\).
Place the tilted columns of Lemma~\ref{lem:cut-cap}. For \(0\le j<J\)
place \(N^{\rightarrow}_j=\lfloor B-\xi_{p(j)}+j\tau\rfloor\)
axis-parallel squares along
\([B-N^{\rightarrow}_j,B]\times[j,j+1]\). For \(0\le j<R\) place
\(N^{\leftarrow}_j=\lfloor(M-j-1)\tau\rfloor\) along
\([0,N^{\leftarrow}_j]\times[j,j+1]\). Their number is
\begin{equation}\label{eq:family-cap-count}
 N_{\mathcal C}=\sum_{i<I}(M-J_i)+\sum_{j<J}N^{\rightarrow}_j
     +\sum_{j<R}N^{\leftarrow}_j .
\end{equation}
All finite sums begin at zero. The axis-parallel squares lie in the
rectangles over the intervals \eqref{eq:chain-intervals}, so by
Lemma~\ref{lem:cut-cap} all these units are contained in \(\mathcal C\)
and have pairwise disjoint interiors.

Here is an explicit account of the area lost to rounding.
Write \(\rho=P-I\lambda\) and \(\zeta_0=M-L\); thus
\(0\le\rho<\lambda\), \(B=I\lambda+\rho+M\tau\), and
\(0<\zeta_0\le4\). Count the pairs \((i,j)\) with \(J_i\le j<J\) in
either order to get \(\sum_{j<J}p(j)=IJ-\sum_{i<I}J_i\).
Applying \(\lfloor v\rfloor\ge v-1\) to the right and left rows in
\eqref{eq:family-cap-count} gives
\begin{align*}
 N_{\mathcal C}\ge{}&IM+J(\rho-1)+(\lambda-1)\sum_{i<I}J_i
       +\tfrac12\tau J(J-1)\\
       &+R(M-1)\tau-\tfrac12\tau R(R-1)-R .
\end{align*}
Since \(\lambda-1\ge0\), insert
\(\sum J_i\ge[I(L-Mc-s)+\mu \lambda I(I-1)/2]/q-I\).
Using \((\lambda-1)/q=\lambda\) and subtracting from
\(|\mathcal C|=LB+\mu B^2/2\) yields
\begin{align*}
 |\mathcal C|-N_{\mathcal C}\le{}&I\lambda s+I\lambda q+J+R+\rho(L-J)\\
   &+\tfrac{\mu}{2}\{(B-I\lambda)(B+I\lambda)+\lambda\cdot I\lambda\}
    +\tau\,\Theta,\\
 \Theta={}&LM-\tfrac12 J(J-1)-R(M-1)+\tfrac12R(R-1).
\end{align*}
Here \(I\lambda s\le4H\), \(I\lambda q\le8\sqrt H\), \(J+R\le2H+5\)
and \(\rho(L-J)\le6/5\). The term with \(\mu\) is at most
\(3(M\tau+\rho)+3\lambda/2\le18\sqrt H+27/5\), since \(\mu B\le3\).
With \(j'=J-L\in[-1,3]\), \(r'=R-L\in[-1,0]\), expansion gives
\[
 \Theta=L(1-j')+\tfrac12(-j'^2+j'+r'^2+r')-r'\zeta_0\le3L+5.
\]
Consequently \(\tau\,\Theta\le15\sqrt H+5\), and the total loss is at
most \(6H+41\sqrt H+18<14H\) for \(H\ge64\).
\end{proof}

\begin{proposition}\label{prop:family-coefficient}
For every integer \(n\ge4096\) there is a rational packing at
\(x=n^5-n^{-5}\) with \(W_{\mathcal P}<61n^2<\sqrt{x}\).
\end{proposition}
\begin{proof}
Put \(K=n^5\), \(b=n^3\), \(H=(n+1)^2\) and
\(m=b+\lfloor n/2\rfloor+1\).
The band angle has \(\tan(\theta/2)=1/b\), so
\(\cth=(b^2-1)/(b^2+1)\), \(\sth=2b/(b^2+1)\), and
\(\mu=\sth/\cth\). The formula for \(m\) is the ceiling of
\(b+(b^2+1)/(2K)\). Hence
\(b\le w=m\cth+\sth=b+(m-b)\cth\le b+n\);
the grid side \(G=K-m\) and assembled side \(S=G+w\) satisfy
\(0\le x-S<1-\cth\). In a band of length \(Y\in\{G,S\}\),
use lift \(y_0=H+\sth\mu\), row extent \(u=m\sth+\cth\),
and \(R_Y=1+\lfloor(Y-u-2y_0)\cth\rfloor\) tilted rows.
There is room because \(Y\ge G>K/2\), \(u<5\), and \(y_0<H+1\).
After a half-turn for the upper end, the two left roof heights are
\[
 L_{\rm low}=H,\qquad
 L_{\rm up}=Y-u-(R_Y-1)/\cth-y_0-\sth\mu
                  \ \in[H,H+1/\cth).
\]
Use Lemma~\ref{lem:family-cap} at \(B=w\) and
\(L=\min(L_{\rm low/up},H+1)\) for the respective end. Indeed
\((n+1)^3/3\le b\le w\le b+n\le(n+1)^3\), and
\(\mu(n+1)^3=2(1+1/n)^3/(1-b^{-2})<3\).
Each upper crop costs at most \(w(1/\cth-1)<5/b\).
The two body losses are \(R_Y\mu\); since \((u+2y_0)\cth>1\),
\(R_Y\le Y\cth\), so their sum is at most \(2K\sth<4n^2\).
The outer strip costs less than \(2K(1-\cth)<4/n\). Therefore
\[
 W_{\mathcal P}<56(n+1)^2+4n^2+4/n+10/b<61n^2.
\]
The last inequality follows from \(112/n+56/n^2+4/n^3+10/n^5<1\).
Finally \(\sqrt{x}>n^{5/2}-1\ge64n^2-1\). All vertices are rational
since the cap half-angle tangent is \(2/(n+1)\).
\end{proof}

\paragraph{Evaluating the count.}
In the example with \(n=4096\) the three distinct ends have
\(\mu>0\) and \(I>0\). For a direct floor-sum evaluation put
\[
 a_{\mathcal C}=(L-Mc-s)/q,\qquad v_{\mathcal C}=\mu \lambda/q ,
\]
so that \(J_i=\lfloor a_{\mathcal C}+v_{\mathcal C}\,i\rfloor\). The
strict inequality \(a_{\mathcal C}+v_{\mathcal C}\,i<j+1\) gives
\(p(j)=0\) before \(J_0\),
\(p(j)=\lceil(j+1-a_{\mathcal C})/v_{\mathcal C}\rceil\)
for \(J_0\le j<J_{I-1}\), and \(p(j)=I\) thereafter. Since \(p(j)\) is
integral,
\begin{equation}\label{eq:family-floor-sum}
 N_{\mathcal C}=I(M-J)
    +\sum_{j<J}\lfloor P+j\tau-(\lambda-1)\,p(j)\rfloor
    +\sum_{j<R}\lfloor(M-j-1)\tau\rfloor .
\end{equation}
This follows from \(\sum p(j)=\sum_i(J-J_i)\) and
\(p(j)+N^{\rightarrow}_j
 =\lfloor P+j\tau-(\lambda-1)\,p(j)\rfloor\).
On the middle range put
\(z_j=(j+1-a_{\mathcal C})/v_{\mathcal C}\).
The floor being summed lies between the floors of
\(P+j\tau-(\lambda-1)z_j-(\lambda-1)\) and
\(P+j\tau-(\lambda-1)z_j\).
Both bounds are floors of affine rational functions of \(j\).
When their sums agree on a consecutive interval, the interval is
settled. Otherwise bisect it, evaluating any remaining singleton
with \(p(j)=\lceil z_j\rceil\). This handles integral endpoints as well.
An affine sum uses only Euclidean division. For instance, to sum
\(\lfloor(\mathfrak a j+\mathfrak b)/\mathfrak c\rfloor\) over
\(0\le j<\mathfrak n\), divide \(\mathfrak a,\mathfrak b\) by
\(\mathfrak c>0\), adding the quotient contributions
\(\lfloor \mathfrak a/\mathfrak c\rfloor \mathfrak n(\mathfrak n-1)/2
 +\lfloor \mathfrak b/\mathfrak c\rfloor \mathfrak n\).
With the remainders \(\mathfrak a',\mathfrak b'\), divide
\(\mathfrak a'\mathfrak n+\mathfrak b'\) by \(\mathfrak c\) to get
quotient \(\mathfrak n'\) and remainder \(\mathfrak b''\). If
\(\mathfrak n'=0\) stop. Otherwise repeat with
\((\mathfrak n,\mathfrak a,\mathfrak b,\mathfrak c)
 =(\mathfrak n',\mathfrak c,\mathfrak b'',\mathfrak a')\).
The recurrence counts the integer points under the same affine line by
columns and then by rows, and \(0<\mathfrak a'<\mathfrak c\) in the
recursive case.

At \(K=2^{60}\) the core and band parameters are
\[
\begin{aligned}
 G&=1\,152\,921\,435\,887\,368\,191, &m&=68\,719\,478\,785,\\
 R_S&=1\,152\,921\,504\,573\,276\,155, &
 R_G&=1\,152\,921\,435\,853\,797\,370 .
\end{aligned}
\]
Substitution of the lower roof and the two upper roofs gives
\[
\begin{aligned}
 (J_0,J_{I-1},J)_{\rm lower}&=(10\,488\,833,14\,685\,185,16\,785\,410),\\
 (J_0,J_{I-1},J)_{\rm upper}&=(12\,585\,985,16\,782\,337,16\,785\,411),\\
 (I,M,R)&=(68\,719\,429\,645,16\,785\,412,16\,785\,409).
\end{aligned}
\]
The last triple is common to all four ends. The upper roof heights
are obtained separately by substituting \(Y=S,G\).
Table~\ref{tab:exact-count} gives the results of
\eqref{eq:family-cap-count}, with each upper end evaluated separately.

\begin{localtable}
 \caption{Exact numbers of end units at \(x=2^{60}-2^{-60}\).
 The first column of counts occurs twice.}\label{tab:exact-count}
 \smallskip\small
 \setlength{\tabcolsep}{4pt}
 \begin{tabular}{@{}lrrr@{}}
 \toprule
 Family & Each lower end & Right upper end & Top upper end\\
 \midrule
 Columns & 288511838128137224 & 144396748838628853 & 144396748834432503\\
 Right rows & 864972650649142271 & 1009087808624570901 & 1009087808628767254\\
 Left rows & 137531322390 & 137531322390 & 137531322390\\
 \midrule
 Total & 1153484626308601885 & 1153484694994522144 & 1153484694994522147\\
 \bottomrule
 \end{tabular}
\end{localtable}

The four ends contribute \(4\,613\,938\,642\,606\,248\,061\) units.
Adding \(G^2\) and \(m(R_S+R_G)\) gives
\[
 N=1\,329\,227\,995\,784\,915\,872\,903\,807\,059\,877\,527\,667,
 \qquad x^2-N=402\,816\,907+2^{-120}.
\]
The loss in each local trapezoid is between \(4.99999H\) and \(5H\)
on this input. The \(14H\) of Lemma~\ref{lem:family-cap} covers the
entire range of roofs and widths in its hypotheses. The formal
certificate counts finite families of indices with the floor identities
above, then assigns unit squares to those indices and checks containment
and pairwise disjoint interiors.

\paragraph{A smaller side.}
The same formulas give a reproducible example at
\(x=2^{38}-2^{-29}\). Set \(K=2^{38}\), \(b=179^3+3\cdot179\),
\(m=5\,782\,336\), and \(R_S=K-64\,978\), \(R_G=R_S-m\).
Use the preceding band axes and take
\[
 y_0=\tfrac12\{S-m\sth-\cth-(R_S-1)/\cth\},\qquad
 L=y_0-\sth\mu .
\]
Both right-end roofs and the lower top roof have left height \(L\);
the remaining roof is at least \(L\) since
\(m/\cth-w=\sth(m\mu-1)>0\).
Use this common roof at all four ends, with cap half-angle tangent
\(1/179\) and \(B=w\).
Applying \eqref{eq:family-cutoffs} gives
\((I,M,J,R,J_0,J_{I-1})=(5781612,32490,32489,32487,5,32304)\).
In \eqref{eq:family-floor-sum} the three successive pieces of the
first sum are \(28\,909\,862,\ 186\,751\,945\,927,\ 1\,069\,665\,109\);
the sum over the left rows is \(5\,880\,968\). Thus each end supplies
\(187\,862\,183\,478\) units. The coordinates fit since the hypotheses
of Lemma~\ref{lem:cut-cap} hold for these rational parameters
(\(Mc+s\le L\) and \(I>0\)).
The inner side is \(S=K-92\,920/(b^2+1)\le x\).
Adding \(G^2+m(R_S+R_G)\) to the four cap counts gives
\(N=K^2-523\,304\), hence \(x^2-N=522\,280+2^{-58}<\sqrt x\).

\section{Formal verification and reproducibility}\label{sec:replay}

The archive \path{square-packing-referee-sources.zip} accompanies this
paper. It contains a Lean~4 development of the results, the programs
that generate the packings, and verification records. This appendix
states what the formal development proves, how its statements
correspond to the numbered results of the paper, and how to rebuild it.

\subsection{The quantified objects}\label{sec:formal-model}
The formal statements use two coordinate descriptions of the same
finite packing. In Daniel's geometry library~\cite{Daniel} a centre is
a point in \(\mathbb R\times\mathbb R\) and the angle is an arbitrary
real number. Here are the source definitions from
\path{Sqpack/Spec.lean}, with line breaks for print. In Lean,
{\rmfamily\textquotesingle{}\textquotesingle{}} denotes the image of a
set and \(\times^{\mathrm s}\) its Cartesian product.
\begingroup\small
\begin{quote}\raggedright
\ttfamily
def unitSq (c : \(\mathbb R\times\mathbb R\)) (\(\theta\) : \(\mathbb R\))
  : Set (\(\mathbb R\times\mathbb R\)) :=\\
\hspace*{1em}(fun p \(\Rightarrow\) c + rot \(\theta\) p) {\rmfamily\textquotesingle{}\textquotesingle{}}
  (Icc (-1/2) (1/2) \(\times^{\mathrm s}\) Icc (-1/2) (1/2))\\[4pt]
def container (s : \(\mathbb R\)) : Set (\(\mathbb R\times\mathbb R\)) :=
  Icc 0 s \(\times^{\mathrm s}\) Icc 0 s\\[4pt]
def Packs (n : \(\mathbb N\)) (s : \(\mathbb R\)) : Prop :=\\
\hspace*{1em}\(\exists\) (c : Fin n \(\to\mathbb R\times\mathbb R\))
  (\(\theta\) : Fin n \(\to\mathbb R\)),\\
\hspace*{1.8em}(\(\forall\) i, unitSq (c i) (\(\theta\) i) \(\subseteq\) container s) \(\land\)\\
\hspace*{1.8em}Pairwise fun i j \(\Rightarrow\) Disjoint\\
\hspace*{3em}(interior (unitSq (c i) (\(\theta\) i)))\\
\hspace*{3em}(interior (unitSq (c j) (\(\theta\) j)))
\end{quote}
\endgroup
The map \texttt{rot} is the usual counterclockwise rotation matrix.
The analytic proof represents the plane by \(\mathbb C\) and uses a
structure \texttt{Integration.Packing}\;\(x\) with a number \(n\) of
tiles, centres in \(\mathbb C\), real angles, containment of the closed
footprints in the box and pairwise disjointness of their interiors.
The theorem \lean{SharpPacking.Model.packs_iff} proves
\[
 \texttt{Packs}\;n\;x\quad\longleftrightarrow\quad
 \exists\,P:\texttt{Integration.Packing}\;x,\quad P.n=n .
\]
In these two models the waste of a particular packing and the optimum
are the following quantities.
\begingroup\small
\begin{quote}\ttfamily\raggedright
def waste \{x : \(\mathbb R\)\} (P : Packing x) : \(\mathbb R\) := x\^{}2 - P.n\\[4pt]
def bestCount (x : \(\mathbb R\)) : \(\mathbb N\) :=\\
\hspace*{1em}Nat.findGreatest (fun n \(\Rightarrow\)
  UnitSquarePacking.Packs n x) \(\lfloor\texttt{x\^{}2}\rfloor_{\mathbb N}\)\\[4pt]
def minimumWaste (x : \(\mathbb R\)) : \(\mathbb R\) := x\^{}2 - bestCount x
\end{quote}
\endgroup
The natural-number floor is denoted by
\(\lfloor\,\cdot\,\rfloor_{\mathbb N}\). For \(x\ge0\), integration over
disjoint unit interiors bounds the count by
\(\lfloor x^2\rfloor_{\mathbb N}\), and the empty packing supplies a
feasible count. The theorems \texttt{Model.minimum\_le} and
\texttt{Model.minimum\_attained} identify \texttt{minimumWaste} with
the least achievable waste \(W(x)\). The wall mismatch \(d(x)\) is
\texttt{Integration.mismatch}\;\(x=\min\{1,\|e^{2\pi i x}-1\|\}\).

\subsection{Correspondence with the paper}\label{sec:formal-map}
Tables~\ref{tab:formal-analytic} and~\ref{tab:formal-constructive}
match the main results with formal declarations. Names are relative to
the namespace \texttt{SharpPacking}; the two names that begin with
\texttt{\_root\_} lie outside it. A formal statement agrees with the
printed one unless a difference is noted. Where the formal statement is
weaker, the printed statement rests on the proof given in the text.

\begin{table}[!tb]
\centering
\caption{Lower bounds and their consequences.}
\label{tab:formal-analytic}
\smallskip\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.69\linewidth}@{}}
\toprule
Result & Formal declaration\\
\midrule
Theorem~\ref{thm:finite}
 & \lean{EffectiveRefinedBound.lower_estimate}\\
Lemma~\ref{lem:rv-local}
 & \lean{RVChain.rothVaughan_of_packing}, with the constant \(262440\)\\
Lemma~\ref{lem:mesh-jumps}
 & \lean{MeshGeometry.mesh_faceTV} for \eqref{eq:mesh-jumps} and
   \lean{MeshGeometry.original_occupied_L1} for \eqref{eq:mesh-compare},
   both for any labels that obey the local bound;
   \lean{RVChain.mesh_angle_labels} supplies that bound for the two
   labels\\
Corollary~\ref{cor:theta}
 & \lean{Bounds.uniform_upper} (\(W(x)\le800000\,x^{3/5}\) for
   \(x\ge0\)); \lean{Bounds.half_integer_theta} (the order at
   \(\alpha=1/2\), without explicit constants);
   \lean{Model.impossible_uniform}. The inequality with \(c_\alpha\) is
   not a separate declaration; it follows from
   Theorem~\ref{thm:finite}\\
\(W(x)>8\sqrt x\) at \(x=10^{340}+\frac12\)
 & \lean{EffectiveRefinedBound.explicit_counterexample}\\
Proposition~\ref{prop:one-mode}
 & \lean{SubcriticalMode.one_mode}: the weaker form
   \(x\,d(x)\le8\pi(1+\Cmesh^2)W(1+W)\), obtained there with a
   different test function\\
Lemma~\ref{lem:below-floor}
 & \lean{SubcriticalMode.below_waste_floor}, with the smaller floor
   \(\min\{1/2,\,1/(64\pi(1+\Cmesh^2))\}\)\\
Proposition~\ref{prop:small-wall}
 & \lean{SmallAmplitude.wall}\\
Proposition~\ref{prop:above-profile}, Theorem~\ref{thm:profile}(a)
 & \lean{AboveProfile.above_integer_order} (upper constant
   \(800000\)); \lean{AboveProfile.positive_excess_liminf} for
   \eqref{eq:above-ratio}\\
Corollary~\ref{cor:above-finite}
 & \lean{FiniteAbove.positive_stripe} and
   \lean{FiniteAbove.above_window}, for its two assertions\\
Proposition~\ref{prop:below-lower}
 & \lean{SmallWaste.minimum_below}\\
Theorem~\ref{thm:profile}(b)
 & lower bound: \lean{SmallWaste.minimum_below}; upper bound:
   \lean{AllScales.all_shortfalls}. Also
   \lean{MatchedBelow.matched_rate}, which bounds \(W+\sqrt x\) on both
   sides by multiples of \(\max\{\sqrt K,K^{3/5}\delta^{2/5}\}\)\\
Corollary~\ref{cor:pointwise}
 & \lean{StrictDistance.lower}\\
Theorem~\ref{thm:windows}(i)
 & \lean{Criterion.sequence_iff}\\
Theorem~\ref{thm:windows}(ii)
 & \lean{StrictDesign.minimum_iff}\\
Propositions~\ref{prop:rectangles} and~\ref{prop:rect-pinwheel}
 & not formalized\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!tb]
\centering
\caption{Constructions and exactly counted examples.}
\label{tab:formal-constructive}
\smallskip\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.69\linewidth}@{}}
\toprule
Result & Formal declaration\\
\midrule
Proposition~\ref{prop:construct-rate}
 & real \(\delta\): \lean{AllScales.all_shortfalls} (every \(K\ge1\),
   constant \(400000\)) and \lean{AllScales.uniform_three_fifths}. The
   constant \(270624\) is formal at rational sides only:
   \lean{MultiRational.generate_certificate} and
   \lean{MultiRational.generate_large}\\
Corollary~\ref{cor:8560}
 & \lean{_root_.SharpPackingStair.Rounded.count_certificate};
   \lean{RationalGenerator.countAt_certificate} for the count computed
   at rational sides\\
Proposition~\ref{prop:shallow-rate}
 & rational \(\delta\le K^{-1/4}\), \(K\ge2^{80}\):
   \lean{AdaptiveShallow.certificate} (constant \(5520272\)). Real
   \(\delta\le K^{-1/4}/2\): \lean{AdaptiveShallow.real_certificate}
   (constant \(11040546\)). For real \(\delta\) in the other half of
   the window the bound follows from Corollary~\ref{cor:8560}\\
Section~\ref{subsec:plain-figure}, the packing at \(63.99\)
 & \lean{Selector.pictured}\\
Section~\ref{sec:blocks}
 & at rational sides: \lean{BlockProgram.raw_waste} (the identity),
   \lean{BlockProgram.guard_rate} and \lean{BlockProgram.fixed_below}
   (the bound), \lean{BlockExample.small_packs} (the example at
   \(1027/4\)). \lean{BlockReal.attains_iff} is the resulting statement
   for real sequences\\
Corollary~\ref{cor:program}
 & \lean{RealDesign.certificate} (constant \(4400002\));
   \lean{RealDesign.approximation}\\
Corollary~\ref{cor:shallow-unit}
 & \lean{ShallowProgram.real_coefficient_one}\\
Proposition~\ref{prop:family-coefficient}
 & \lean{_root_.CoefficientOneFamily.family}\\
Count at \(x=2^{60}-2^{-60}\)
 & \lean{OptimizedWitness.certificate}\\
Count at \(x=2^{38}-2^{-29}\)
 & \lean{CompactWide.dyadic_example}\\
Sides \(10^{400}\pm10^{-150}\)
 & \lean{FiniteAbove.opposite_sides}\\
Count at \(x=64^4-1/64\) (Section~\ref{sec:construct-rate})
 & not a formal statement; see below\\
\bottomrule
\end{tabular}
\end{table}

The formal development proves the statements of the tables. It does
not contain the remarks, the heuristic discussion of
Section~\ref{sec:scales-intro}, the comparison with the announcements
quoted in Section~\ref{sec:scope}, or
Section~\ref{sec:rectangles}. The intermediate lemmas of
Sections~\ref{sec:lower}--\ref{sec:construction} have formal
counterparts organized differently from the text; the tables list only
the end results. The numerical bookkeeping of
Appendix~\ref{sec:constant} follows the formal proof.

The count at \(x=64^4-1/64\) in Section~\ref{sec:construct-rate} is the
output of the program of Section~\ref{sec:packing-commands}, confirmed
by an independent recomputation from the text. It is not a statement of
the formal development. \lean{RationalGenerator.countAt_certificate}
shows that the count defined in the formal development for this
construction is, at every rational side with \(K\ge64^4\) and
\(K\delta^4\le1\), the number of units of a packing with waste at most
\(8560\sqrt x\). A literal example of this construction is
formalized at the side \(64^4-64^{-4}\):
\lean{RoundedExample.packing} gives \(281474976162038\) units and waste
\(548616+2^{-48}\).

\subsection{What has been checked}\label{sec:formal-dependencies}
The native project consists of \(404\) modules of this work and ten
modules of the geometry library, about \(66\,000\) lines. With Lean
\(4.30.0\) and the pinned mathlib revision all \(414\) modules compile.
No declaration uses \texttt{sorry}, no axiom is declared, and
\texttt{native\_decide} is not used. Each of the \(897\)
\texttt{\#print axioms} commands in the sources reports only the three
standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}; this includes every declaration named in this
appendix and in Appendix~\ref{sec:constant}.
The copy of the geometry library in the native project differs from
its upstream revision only in the spelling of one lemma on membership
in a set, as required by Lean~4.30.

The archive also records a replay of the proof terms of \(72\) selected
statements in an initially empty kernel environment, by the official
Lean kernel and by the Lean-for-Lean implementation. Of these, \(33\)
belong to the main proof and were replayed on the preceding release of
the project, which had \(389\) modules; the other \(39\) cover the
coordinate programs and the strict square-root construction and were
replayed on the present \(414\) modules. Not every declaration of the
two tables is among the \(72\). In each run an
intentionally ill-typed theorem is submitted first and rejected. The
two implementations share Lean's object reader and representation of
expressions. The geometric definitions of
Section~\ref{sec:formal-model} specify the meaning of the accepted
statements.

\subsection{Building the sources}\label{sec:formal-build}
Extract the archive. With the toolchain selected by the included
\texttt{lean-toolchain} file, run
\begin{verbatim}
cd native
lake update
lake exe cache get
lake build
lake env lean ../formal-statements/Inspect.lean
\end{verbatim}
The first two Lake commands obtain the pinned dependency sources and
their compiled library cache. The third builds the \(414\) modules and
prints the axioms of every declaration for which the sources contain a
\texttt{\#print axioms} command. The last prints the types and the
axioms of \(78\) selected statements: the \(72\) above and six on the
model and the geometry. The file \path{REFEREE.txt} in the archive
describes its contents, the statement and ownership records, and the
commands that repeat the independent proof-term checks. The archive is
the one that accompanied the previous version of this paper and has not
been changed. Where \path{REFEREE.txt} refers to Appendix~A of the
paper and to ten statements printed there, the present appendix is
meant; those ten statements are listed in
\path{formal-statements/historical-targets.tsv}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Component & Source revision\\
\midrule
Lean 4.30.0 & \texttt{d024af099ca4bf2c86f649261ebf59565dc8c622}\\
mathlib & \texttt{c5ea00351c28e24afc9f0f84379aa41082b1188f}\\
Daniel's Sqpack & \texttt{bb4cc78e5b35103c1f177db55e9cf08974e66563}\\
Lean-for-Lean & \texttt{7842f3878e9c4b107bf488114b6fc28067ed3ee5}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Reproducing a packing}\label{sec:packing-commands}
From the \texttt{experiments} subdirectory of the archive, the
following commands return a count and its exact waste, four vertices of
one specified square, and an independent recount of the cap rows in
Section~\ref{sec:family}, respectively.
\begin{verbatim}
python design_packing.py 1073741823/64
python design_packing.py 1073741823/64 --tile right lower column 0 7 0
python coefficient_one_family.py 4096 --audit
\end{verbatim}
The first side is \(64^4-1/64\). It yields \(281474974387278\) units
and waste \(7369072641/4096\), the numbers of
Section~\ref{sec:construct-rate}. The description in
Section~\ref{sec:chain} is complete enough to recompute these numbers
without the program: the cuts, the angles, the thresholds and the
joined rows are determined by the formulas given there.
\path{SUPPLEMENT.txt} gives commands for the checked coordinate and
count programs. For a real \(x\ge1\), take \(K=\lceil x\rceil\) and
\(z=\lfloor Kx\rfloor/K\). The units constructed at \(z\) fit at \(x\),
with \(0\le x^2-z^2<2\).

For the strict square-root criterion, run
\texttt{python strict\_design.py} with the positive rational side as
its argument. When the integer ceiling \(K\) of the side is at least
\(2^{80}\) and the shortfall satisfies \(K\delta^4\le1\), the program
chooses the shallow staircase of Section~\ref{sec:shallow}, with an
exact grid at an integer side. Otherwise it uses the selector of
Section~\ref{sec:selector}. For example, at \(x=\sqrt{2^{320}-2}\) the
program gives the integer waste
\[
  37\,871\,165\,590\,256\,049\,207\,015 < \sqrt{x}/25.
\]
Here \(\lfloor Kx\rfloor\) is the integer square root of
\(K^2(2^{320}-2)\); this gives a rational input and an exact
integer comparison for the claimed bound.

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\paragraph{Use of AI systems.}
The proofs in this paper, their Lean formalization and the Python
programs in the accompanying archive were originally produced by the AI
system Astra~6.2. The formalization builds on mathlib and on the
geometry library of Daniel~\cite{Daniel}. The present text was
rewritten by Claude (Anthropic; model
Claude Fable~5.2), after a review of the previous version by the same
model. The rewrite reorganized the exposition and unified the notation.
It did not change the formal development or the programs in the
accompanying archive. It added the overviews in
Sections~\ref{sec:scales-intro} and~\ref{sec:outline}, the open
problems of Section~\ref{sec:open},
Figures~\ref{fig:roadmap}, \ref{fig:layout} and~\ref{fig:cap},
Remarks~\ref{rem:two-packings}, \ref{rem:reading},
\ref{rem:tilted-row}, \ref{rem:saturation}, \ref{rem:excess-constant}
and~\ref{rem:fang}, and the correspondence tables of
Appendix~\ref{sec:replay}. It also wrote out, in the form given here,
the proofs of Propositions~\ref{prop:one-mode}, \ref{prop:small-wall}
and~\ref{prop:below-lower} and of Lemma~\ref{lem:below-floor}; the
previous text did not contain these proofs, and the statements have
counterparts in the formal development, two of them with weaker
constants (Table~\ref{tab:formal-analytic}). During the review and the
rewrite
the argument of Section~\ref{sec:lower} was re-derived step by step,
Sections~\ref{sec:above} and~\ref{sec:consequences} were read against
their sources, the construction of
Sections~\ref{sec:band-body}--\ref{sec:chain} was re-implemented from
the text in exact arithmetic and compared with the published counts,
and all 414 modules of the Lean archive were recompiled.

\paragraph{Data and code availability.}
The formal sources, the programs that generate the packings and their
exact counts, and the verification records are contained in the archive
\path{square-packing-referee-sources.zip} that accompanies this paper.
Appendix~\ref{sec:replay} describes its contents.

\end{document}